\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Products and integral indices}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ch}{\operatorname{Hom}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Products and integral indices]{Complementary factors, integral indices and uniform denominators for cycle classes}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}

\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}

\begin{document}
\begin{abstract}
Under specified symplectic hypotheses we isolate the contribution of a complementary factor. A rational surface encodes ground-field extensions for integral Tate tests. We also analyze products with K3 surfaces and mirrors under explicit group hypotheses. Over finite fields, assuming rational Tate for abelian varieties, we give a uniform finite set of exceptional primes for products from a fixed list of curves and abelian varieties.
Using all intersections gives a Smith exponent in place of a determinant. For varieties of finite normalized Frobenius order in even degrees, adjoining a K3 surface with permutation-summand divisor lattice preserves integral surjectivity under the stated divisor hypothesis.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{s:intro}
A product can introduce new invariants, but it can also isolate the precise obstruction contributed by one of its factors. We examine projection to a complementary factor, descent using a rational surface, and propagation of integral indices from finitely many products. The hypotheses on monodromy and on already available algebraic classes are part of the statements.

For the two realizations the coefficient field $D$ is
$\mathbb Q$ in Betti cohomology and $\mathbb Q_\ell$ in
\'etale cohomology. A potential Tate class is fixed over
some finite extension. The symplectic hypothesis below means
that the connected group on the indicated factor is the full
product of the specified symplectic similitude groups with
common multiplier.

For a product $Y$ write $\mathcal D^i(Y)$ for the degree-$i$
part of the algebra generated by geometric divisor classes, graded
by codimension. Write $\mathcal E^i(Y)$ for the space of rational
Hodge classes, or potential rational Tate classes in the arithmetic
setting, modulo the span of geometric algebraic classes in that
codimension. We take these spaces to be zero outside the range
$0\le i\le\dim Y$.

\subsection{Main results}
The complementary factor accounts for the classes left after division by the algebraic ones. We first compute its contribution over a splitting field and then track descent.

For the Betti statement take complex abelian varieties, with
the Mumford--Tate group acting on first cohomology. For the
arithmetic statement use abelian varieties over a number field,
with the identity component of the Zariski closure of the
Galois image acting on geometric first cohomology. In the
symplectic condition the summands over an algebraic closure
of $D$ are standard symplectic representations, each tensored
with a trivial multiplicity space. The common multiplier is
the character on the inverse Tate twist $D(-1)$.

\begin{introtheorem}[The contribution of a complementary factor]\label{AN}
Let $X,B$ be abelian varieties with no geometric homomorphisms
from $X$ to $B$. Assume \eqref{eq:SpT8} on $X$ in the realization
under consideration. In codimension $r$ on $X^m\times B^n$,
$m,n\ge1$, the quotient of rational Hodge classes or potential
rational Tate classes by algebraic classes is
\[
 \bigoplus_i \mathcal D^i(X^m)\otimes_D\mathcal E^{r-i}(B^n).
\]
In the arithmetic case take fixed
vectors for the quotient over each intermediate number field, using
the transported action for forms. On any abelian variety over a
number field the potential Tate quotient contains the Hodge quotient
after scalar extension, with equality under Mumford--Tate at $\ell$.
\prooflink{s:baseT8}
\end{introtheorem}

The finite action can change the fixed vectors. It is therefore
useful to ask when an abstract extension of the connected group
actually occurs. The multiplier is part of the prescribed data.

A marked extension here has the connected symplectic
similitude group with common multiplier just described as its
kernel, and a given finite group as its quotient. The extension
carries a character extending the multiplier. Equivalence fixes
both kernel and quotient and preserves that character. The
orbits in the degree bound refer to the action of the quotient
on the indices of the symplectic factors.

\begin{introtheorem}[Realization of symplectic extensions]\label{AO}
Every marked extension of Proposition~\ref{p:signext8} occurs
over some number field. For solvable component group one may
prescribe the ground field if the component field is free. With
component field and model hypotheses as in
Theorem~\ref{t:realforms8}, local Brauer conditions are necessary
and sufficient. A disjoint extension of degree the least power
of two strictly greater than the largest orbit size always
suffices, and this uniform degree is sharp.
\prooflink{s:localforms8}
\end{introtheorem}

Rational descent uses division by a degree. To retain torsion one
must arrange for such divisions to take place only at units.
The surface in the following theorem records the required fields
in its exceptional divisors.

\begin{introtheorem}[One surface for every product]\label{AP}
Fix a finite list of smooth projective geometrically connected
varieties over a number field $K$. There is a smooth $K$-rational
projective surface $S$ such that for every product $Y$ from the
list, with arbitrary repetitions, and every prime $\ell$, integral
Tate surjectivity in all codimensions over $K$ for $Y\times S$
is equivalent to the same assertion for $Y$ over every finite
extension. Torsion is included. The integral Hodge conjecture for
the complex product is equivalent to that for $Y$.
\prooflink{s:surfaceI8}
\end{introtheorem}

Finally some products allow the removal of entire factors. The
rationality of the maps in this argument matters. In particular
a decomposition over an algebraic closure of the coefficients
alone would not produce the cycle maps that we use.

For this assertion $X$ is the symplectic abelian factor in
the Betti realization, $B$ is an auxiliary abelian variety
and $Y$ a product of projective K3 surfaces. Let $T$ denote
the orthogonal complement of rational divisors in degree two
of such a surface. When all standard symplectic blocks of $X$
have dimension at least four, one may take $Y_0$ to be the
product after deleting the positions with $\dim T=5$.
Alternatively, allowing blocks of dimension two, assume
that $Y$ has no position with $\dim T=4$ and imaginary
quadratic Hodge endomorphism field. Then
obtain $Y_0$ by deleting all positions with $\dim T=3,4,5$
and Hodge endomorphism field $\mathbb Q$. In either choice
the empty product is a point.

\begin{introtheorem}[Products with surfaces and threefolds]\label{AQ}
For $X,B,Y,Y_0$ in either case of Section~\ref{s:k3bridge8},
rational Hodge and generalized Hodge on $X\times B\times Y$
are respectively equivalent to the corresponding assertions on
$B\times Y_0$. The same holds for rational Tate over all finite
extensions under Mumford--Tate for $X$. For $B$ a point one
may further adjoin the indicated powers of Dwork quintics and
mirrors for ordinary Hodge and Tate under the correspondence
and group hypotheses of Theorem~\ref{t:daybridge8}. For
generalized Hodge the additional tests are those of
Corollary~\ref{c:supportbridge8}.
\prooflink{s:mixbridge8}
\end{introtheorem}

A cycle over the algebraic closure can have a nontrivial index
of descent. For a surface this can already occur in top degree.
We can track its effect across all the codimensions of a much
larger product.

\begin{introtheorem}[A K3 surface and any number of mirrors]\label{AR}
Let $S$ be a projective K3 surface over a number field $F$,
and let $M$ be a product of split rational mirrors as in
Section~\ref{s:exponent8}, of dimension $d$, with full joint
derived group at $\ell$. In each codimension $2\le r\le d+2$
the integral Tate cokernel over $F$ on $M\times S$ has exponent
$\ell^{v_\ell(I_F)}$, where $I_F$ is the index of $S$, the greatest common divisor of
the degrees of its closed points over $F$.
Surjectivity in all codimensions is equivalent to
$\ell\nmid I_F$. Under joint Hodge fullness integral Hodge
holds regardless of the index. Section~\ref{s:witness8}
supplies a test at $17$ for thirteen congruence classes.
\prooflink{s:exponent8}
\end{introtheorem}

We end with a uniformity question over finite fields. The number of factors in the product can grow even when the list of varieties is fixed.

In the finite-field statements let $k$ be a finite field
of characteristic $p$, let $k_d/k$ be its extension of degree
$d$, and let $\ell\ne p$ be a prime. For a smooth projective
variety $Y$ over a finite extension $L/k$ put
\[
 D_\ell^c(Y/L)=\operatorname{coker}\left(
 \mathrm{CH}^c(Y)\otimes\mathbb Z_\ell\longrightarrow
 H^{2c}(Y_{\bar k},\mathbb Z_\ell(c))^{\operatorname{Gal}(\bar k/L)}
 \right).
\]
Here $\mathrm{CH}^c$ denotes cycles of codimension $c$ modulo
rational equivalence. The integer $B$ in the following statement
is a multiplier and is unrelated to the complementary abelian
variety used earlier.

\begin{introtheorem}[One integer for arbitrary products]\label{uniform25:main}
Fix a finite list of abelian varieties and smooth projective
geometrically connected curves over $k$. Assume rational Tate
for abelian varieties over finite fields as in
\cite{OAICMT8,fer22:mil}. There exists an integer $B>0$ depending
only on the list such that for every product $X$ from the list
with repetitions, every $d\ge1$, every $0\le c\le\dim X$ and
every $\ell\ne p$,
\[
        B^{\min(c,\dim X-c)}D_\ell^c(X_{k_d}/k_d)=0.
\]
In particular one finite exceptional set suffices for integral
surjectivity. A finite list of integer intersection matrices
suffices to certify such a $B$. For an abelian variety with
an integral Frobenius eigenbasis after extension of coefficients
there is also an exact test at the given prime using a finite
list of signed relations, independently of rational Tate.
\prooflink{uniform25:sec}
\end{introtheorem}

One may keep track of the field of definition by using orbits
of divisors. A permutation lattice is a finite free module with a
basis permuted by the Galois group. A direct summand here means
a summand with an equivariant retraction.
\begin{introtheorem}[A single K3 factor]\label{introIX30}
Let $Y$ be a smooth projective variety over a finite field
with free geometric $\mathbb Z_\ell$-cohomology, $\ell$ invertible,
and finite order Frobenius on each $H^{2i}(i)$. Let $X$ be
a K3 surface satisfying rational Tate for divisors over all
finite extensions. Assume its geometric divisor lattice over
$\mathbb Z_\ell$ is a direct summand of a permutation lattice.
Writing $\mathcal S$ for integral cycle surjectivity to
geometric invariants in every even degree over all finite extensions,
\[
                       \mathcal S(Y\times X)\iff \mathcal S(Y).
\]
\prooflink{k3t30sec}
\end{introtheorem}

\section{Proof strategy and dependencies}\label{s:dep}

Each row gives a route to a main result. The left column names the input, the middle column records the operation, and the shaded boxes link to the corresponding statements. The hypotheses of each row are those of the linked result.
\begin{center}
\begin{tikzpicture}[box/.style={rectangle,draw,rounded corners=2pt,align=center,minimum height=8mm,text width=41mm,font=\small},link/.style={-Stealth,thin}]
\node[box,draw=citeblue,dashed] (a0) at (0,-0.0){Symplectic blocks};
\node[box] (b0) at (5.15,-0.0){Invariant quotients};
\node[box,thick,text width=28mm,fill=black!6] (c0) at (9.7,-0.0){Theorem~\ref{AN}};
\draw[link] (a0) -- (b0);\draw[link] (b0) -- (c0);
\node[box,draw=citeblue,dashed] (a1) at (0,-1.15){Finite descent};
\node[box] (b1) at (5.15,-1.15){Exceptional divisors};
\node[box,thick,text width=28mm,fill=black!6] (c1) at (9.7,-1.15){Theorem~\ref{AP}};
\draw[link] (a1) -- (b1);\draw[link] (b1) -- (c1);
\node[box,draw=citeblue,dashed] (a2) at (0,-2.3){Rational Tate input};
\node[box] (b2) at (5.15,-2.3){Integral minors};
\node[box,thick,text width=28mm,fill=black!6] (c2) at (9.7,-2.3){Theorem~\ref{uniform25:main}};
\draw[link] (a2) -- (b2);\draw[link] (b2) -- (c2);
\end{tikzpicture}
\end{center}

\par\smallskip
The following routes indicate the additional dependencies.
The arrows indicate inputs to an argument, with the final
step in a shaded box.
\begin{center}
\begin{tikzpicture}[stepbox/.style={draw,rounded corners=2pt,align=center,text width=38mm,minimum height=10mm,font=\small}]
\node[stepbox] (N00) at (0,-0.0){Atom test\\\ref{uniform25:sec}};
\node[stepbox] (N01) at (5,-0.0){Intersection indices\\\ref{uniform25:prop}};
\node[stepbox,very thick,fill=black!6] (N02) at (10,-0.0){Smith exponents\\\ref{smith30}};
\draw[-Stealth] (N00)--(N01); \draw[-Stealth] (N01)--(N02);
\node[stepbox] (N10) at (0,-1.4){Divisor hypothesis\\\ref{introIX30}};
\node[stepbox] (N11) at (5,-1.4){Orbit transfers\\\ref{k3t30sec}};
\node[stepbox,very thick,fill=black!6] (N12) at (10,-1.4){K3 factor\\\ref{k3t30}};
\draw[-Stealth] (N10)--(N11); \draw[-Stealth] (N11)--(N12);
\end{tikzpicture}
\end{center}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Rational classes and monodromy}}
{\centering\small\scshape Rational classes and monodromy\par}\nopagebreak
\section{Separating a symplectic factor from an arbitrary abelian variety}\label{s:separateT8}
The comparison in Theorem~13.2~\cite{series5} uses planes to treat
four realizations at once. For rational Hodge classes and rational
Tate classes there is a way to remove the bound on the size of the
symplectic blocks and to allow an arbitrary complementary abelian
variety. The input on the symplectic factor must then be stated
explicitly. The conclusion will distinguish the classes furnished
by divisors, the classes still to be explained on the complement,
and the effect of passage to the ground field.

\subsection{The two representations}
Let $K\subset\C$ be a number field, $\bar K$ its algebraic closure
in $\C$ and $\Gamma_K=\operatorname{Gal}(\bar K/K)$. We use one
of the following conventions at a time. Write $V_Y$ for degree-one
cohomology of an abelian variety $Y$, $D$ for the coefficient field
and $J(Y)$ for the indicated group.
\begin{enumerate}
\item In the Betti case use rational cohomology, $D=\Q$, and the
Mumford--Tate group, including homotheties. For this convention in
the present section we also allow arbitrary complex abelian varieties
and compute geometric homomorphisms over $\C$.
\item In the \'etale case fix a prime $\ell$, use geometric
cohomology with $D=\Q_\ell$, and take the identity component of
the Zariski closure of the Galois image.
\end{enumerate}
A variety or a geometric isogeny defined only over $\bar K$ may be
handled after a finite extension. The connected group in the second
case does not change, by the finite-index argument of
Lemma~9.1~\cite{series5}. Fix polarizations. The multiplier $\nu$ on
degree one is the character of $D(-1)$, so $D(j)$ has character
$\nu^{-j}$. For a positive-dimensional variety this multiplier is
surjective, by the Hodge cocharacter or the infinite image of the
cyclotomic character. All these groups are connected reductive.
In the \'etale case use Faltings \cite{FaltingsFive} over a field
of connected monodromy.

The only condition we impose on a positive-dimensional factor $X$
in the selected realization is the following equality over an
algebraic closure $\bar D$ of the coefficients.
\begin{equation}\label{eq:SpT8}
\begin{aligned}
 V_X\otimes_D\bar D &=\bigoplus_{a\in I} W_a\otimes M_a ,
 &\dim W_a&=2h_a\ge 2,\\
 J(X)_{\bar D}&=
 \left\{(g_a)\in\prod_{a\in I}\operatorname{GSp}(W_a,\psi_a)
                    \ \middle|\ \nu(g_a)=\nu(g_b)\ \forall a,b\right\}.
\end{aligned}
\end{equation}
Here each $M_a$ is nonzero, with trivial action. The polarization
is an orthogonal sum of $\psi_a\otimes q_a$ with $\psi_a$ alternating
and $q_a$ symmetric, both nondegenerate. We place no such condition
on the complement $B$. We require
$\ch_{\bar K}(X,B)=0$. This condition refers to homomorphisms of
abelian varieties. Equivalently the two varieties have no common
geometric simple isogeny factor.

The Hodge separation argument has a direct antecedent in
Moonen and Zarhin \cite[Lemmas~3.3 and 3.4]{MZT8}. Their proof
analyzes the action of the complex structure on multiplicity spaces.
For product criteria see also Hazama \cite{HazamaProdT8},
Lombardo \cite[Theorem~4.1]{LombGalSeven} and Hindry and Ratazzi
\cite[Theorem~10.10]{HRT8}. We use the two weights of a cocharacter
to give one argument for both realizations. In particular, for
the \'etale comparison we need no Mumford--Tate assumption on $B$.

\begin{lem}[A shared simple ideal forces an intertwiner]\label{l:sharedT8}
Let $J$ be a connected reductive subgroup over an algebraically
closed field of characteristic zero of the product of the group
in \eqref{eq:SpT8} with a similitude group on a space $V_B$,
with equal multipliers. Suppose it projects onto the first group,
and is generated as an algebraic group by cocharacters having
weights in $\{0,1\}$ on $V_X\oplus V_B$.
For each $a$, the derived Lie algebra of $J$ has a unique
simple ideal projecting onto $\mathfrak{sp}(W_a)$. If one of these
ideals acts nontrivially on $V_B$, then
$\ch_J(V_X,V_B)\ne0$.
\end{lem}
\begin{proof}
The map on derived Lie algebras is onto the full direct sum
$\bigoplus_a\mathfrak{sp}(W_a)$. The image of a simple ideal in
a factor is an ideal there, hence either zero or the whole factor.
A nonzero map is injective. Two distinct ideals cannot surject
onto the same factor because they commute. Nor can one ideal
supply two factors, since the resulting projection to those two
would be a graph, contradicting surjectivity to their direct sum.
Denote the ideal corresponding to $a$ by $\mathfrak s$ and identify
it with $\mathfrak{sp}(W_a)$.

Choose one of the generating cocharacters $\mu$ whose projection
to the adjoint group on $W_a$ is nontrivial. Otherwise the
projection of $J$ there would be trivial. Both weights $0,1$
occur on $W_a$. The polarization pairs weight $i$ with weight
$c-i$, where $\nu\mu(t)=t^c$. Thus $c=1$ and the two weight
spaces are complementary Lagrangians. The component of $d\mu(1)$
in $\mathfrak s$ is conjugate, in a symplectic basis, to
\[
       H=\tfrac12\operatorname{diag}
             (\underbrace{1,\ldots,1}_{h_a},
              \underbrace{-1,\ldots,-1}_{h_a}).
\]
Here $d\mu(1)$ denotes evaluation of the differential on the unit
in the Lie algebra of $\mathbb G_m$. Indeed the remaining component
commutes with $\mathfrak s$ and acts on $W_a$ by a scalar, which
must be the average of the two weights.

Let $U$ be an irreducible $\mathfrak s$-constituent in $V_B$ on
which $\mathfrak s$ acts nontrivially. On its isotypic component
$U\otimes N$, the rest of $d\mu(1)$ acts on $N$ alone. It is
semisimple, being the difference of commuting semisimple operators.
In the standard coordinates for type $C_{h_a}$ the highest weight
of $U$ has integral entries $b_1\ge\cdots\ge b_{h_a}\ge0$.
Both this weight and its negative occur since the Weyl group
contains simultaneous sign reversal \cite{HumphreysVI}. Therefore
on $U$ the spread of the eigenvalues of $H$ is at least
$\sum_i b_i$. Restricting to any one eigenline of the remaining
operator on $N$ gives the same lower bound for the spread on
$V_B$. It cannot exceed one. Nontriviality forces
$(b_1,\ldots,b_{h_a})=(1,0,\ldots,0)$, the highest weight of the
standard representation. This includes $h_a=1$.

Consequently $N'=\ch_{\mathfrak s}(W_a,V_B)$ is nonzero.
It is a $J$-module under conjugation of maps, since connectedness
prevents permutation of the finitely many simple ideals and
$W_a$ is a $J$-module by projection. Evaluation embeds
$W_a\otimes N'$ into $V_B$ by complete reducibility and Schur's
lemma. For \emph{every} generating cocharacter with $c=1$, the
weights on $W_a$ are $0,1$ by nondegeneracy. Hence a weight $b$
on $N'$ gives both $b$ and $b+1$ on $V_B$, forcing $b=0$.
The only other possibilities are $c=0$ and $c=2$. The same
pairing rule on both polarized spaces then forces all their
weights to equal $c/2$, again giving $b=0$. Thus the generators
act trivially on $N'$. Each nonzero element of $N'$ is a
$J$-intertwiner. Composing with a nonzero projection
$W_a\otimes M_a\to W_a$ gives the assertion.
\end{proof}

The first step separates the two factors in the connected realization group.

\begin{thm}[Separation for each realization]\label{t:separateT8}
Under \eqref{eq:SpT8}, if $\ch_{\bar K}(X,B)=0$ and $B$ is a
positive-dimensional abelian variety, then
\[
                J(X\times B)=J(X)\times_{\mathbb G_m}J(B).
\]
The assertion holds separately in the two conventions. In particular
a product of powers of pairwise geometrically nonisogenous simple
factors satisfying \eqref{eq:SpT8} in the chosen convention satisfies
the same condition with the union of the lists of blocks.
\end{thm}
\begin{proof}
The joint group projects onto each marginal group. For Hodge
structures this follows from the defining minimality of the
Mumford--Tate group. For Galois representations first take the
full Zariski closure and then use that the image of the identity
component under a surjection of algebraic groups is the identity
component. The inclusion in the fiber product follows from the
common Tate line.

Work over $\bar D$. On the joint degree-one space the generation
condition of Lemma~\ref{l:sharedT8} is Pink's weak Mumford--Tate
pair property \cite[Definition~4.1, Fact~5.9 and Theorem~5.10]{PinkT8}.
These numbers refer to the author's text. If one uses the dual
representation, invert each generating cocharacter to restore
weights $0,1$. On the Betti side this is the generation by the
conjugates of a Hodge cocharacter and its field conjugates.
On the \'etale side it is important that the cited assertion
applies to the joint variety and to each prime.

An intertwiner from $V_X$ to $V_B$ is impossible. In the Hodge
case a rational intertwiner is induced contravariantly by a
rational homomorphism of abelian varieties by the degree-one
Hodge correspondence. This proves the assertion directly over
$\C$. Homomorphisms do not change on extending
the algebraically closed field from $\bar K$ to $\C$, by rigidity
\cite{MilneKAV}. In the \'etale case use Faltings over a finite
extension with connected monodromy for the product. Either way
the Hom space is zero, since polarizations identify vanishing
in the two directions. This remains so over $\bar D$ because
equivariance is a linear kernel condition commuting with scalar
extension.

It follows that the Lie algebra of the kernel of projection to
$J(B)$ contains all the ideals $\mathfrak{sp}(W_a)$. This kernel
is contained in the product of the symplectic groups by equality
of multipliers. The product is connected, so equality of dimensions
gives equality of groups. For any compatible pair in the fiber
product lift its second coordinate to the joint group and use this
kernel to adjust the first. This proves equality after scalar
extension, hence over $D$. Powers repeat the same representation,
enlarging only its multiplicity spaces. Iterating the result,
using additivity of geometric Hom on products, proves the last
claim.
\end{proof}

In this theorem the complement may carry exceptional tensors. The
point of the group equality is that it rules out tensors obtained
by matching a nontrivial symplectic representation on the first
side with one on the second side. We next compute the effect of
this exclusion on the cycle-class maps themselves.

\section{The remaining Hodge and Tate classes in every codimension}\label{s:defectT8}
It is possible to keep track of the quotient by algebraic classes,
including its finite Galois action. This distinguishes a theorem in
a specified codimension from a reduction of the conjectures on all
powers. The classes throughout this section are rational in the
Betti setting and have $\Q_\ell$ coefficients in the \'etale setting.

\subsection{Cycle spaces and finite descent}
In either convention define the invariant and algebraic subspaces by
\[
 \mathcal I^r(Y)=H^{2r}(Y,D(r))^{J(Y)},\qquad
 \mathcal A^r(Y)=\langle\operatorname{cl}(z):
             z\in\mathrm{CH}^r(Y_{\bar K})\rangle_D .
\]
The quotient measuring failure of surjectivity is
\[
 \mathcal E^r(Y)=\mathcal I^r(Y)/\mathcal A^r(Y).
\]
All cohomology spaces are geometric, using the fixed complex
embedding for Betti cohomology. Write $\mathcal D^r(Y)$ for the
span of products of $r$ divisor classes in this cohomology,
including the unit for $r=0$. Spaces outside the possible range
are zero. We use the subscript $\mathrm H$ or $\ell$ when comparing
the two conventions. The space $\mathcal I^r_{\mathrm H}$ consists of
the Hodge classes. In defining their algebraic subspace we may use
cycles over $\bar K$ in place of cycles over $\C$. Indeed a complex
cycle on a constant variety spreads to a relative cycle over a
smooth connected variety of finite type over $\bar K$, after
shrinking a model of its field of definition and spreading its
components with rational coefficients. After base change to $\C$
the chosen point and a $\bar K$-point have the same cohomology
class on the constant fiber. This follows by restricting the class
on the product along the two fibers, which are homotopic inclusions
since the smooth connected complex base is path connected. One may
take the components flat on the chosen open, so these restrictions
are the classes of the fiber cycles. The point induced by the field
embedding lies above the generic point of this model and survives
the shrinking.

The space $\mathcal I^r_\ell$ consists of the potential Tate classes.
Indeed a class fixed over a finite extension is fixed by the identity
component of the algebraic monodromy group. Conversely the inverse
image of that component in $\Gamma_K$ is open and fixes all these
classes. In particular $\mathcal A^r_\ell\subseteq\mathcal I^r_\ell$.
The same argument works simultaneously on every power since their
cohomology and Tate twists are obtained from the degree-one
representation. For an abelian variety $Y/K$ denote by
$\mathcal E^r_{\ell,F}(Y)$ the quotient of the $\Gamma_F$-fixed
classes by the span of classes of cycles over $F$, for any finite
extension $F/K$ in $\bar K$.

\begin{lem}[Averaging over the correct field]\label{l:descentT8}
For every $F$ as above,
\[
 \mathcal E^r_{\ell,F}(Y)=
             \big(\mathcal E^r_\ell(Y)\big)^{\Gamma_F}.
\]
The right-hand action factors through a finite group. If all
potential classes are generated by geometric products of divisor
classes, the fixed classes are generated by normalized transfers
of such products.
\end{lem}
\begin{proof}
The action on the potential space factors through the component
group, including on the subspace of algebraic classes. Averaging
over the finite image of $\Gamma_F$ gives exactness on invariants,
since the coefficient field has characteristic zero. It remains to
identify the invariant algebraic subspace. Take a linear combination
of classes of geometric cycles representing a fixed vector and
choose a finite Galois extension $L/F$ defining the finitely many
cycles. With $\pi:Y_L\to Y_F$, replace each cycle $z$ by
$[L:F]^{-1}\pi_*z$. Restriction of the resulting class back to
$\bar K$ is the average of the classes of the conjugates because
$L\otimes_F L$ is the product of copies of $L$ indexed by
$\operatorname{Gal}(L/F)$. The sum of these averages with the
original coefficients is the prescribed fixed class. This is
exactly the transferred construction of Kahn
\cite[Definition~4.4]{KahnCL} when the inputs are products of
divisors. The converse follows from functoriality of cycle classes.
\end{proof}

\subsection{Removing a factor by algebraic coefficient extraction}
A factor satisfying \eqref{eq:SpT8} contributes only even-degree
invariants. We give the invariant-theoretic calculation to specify
the role of multiplicities. The divisor criterion is classical,
with results of Ribet, Hazama and Murty
\cite{RibetGalSeven,HazamaT8,MurtyT8}, as discussed in
\cite[\S1.8]{MZT8} and \cite[\S1]{MilneFive}.

\begin{lem}[Divisor bases and their duals]\label{l:dualT8}
Suppose \eqref{eq:SpT8} holds in the chosen realization. For
every $m\ge1$ and every $i$ one has
\[
       \mathcal I^i(X^m)=\mathcal A^i(X^m)=\mathcal D^i(X^m).
\]
The intersection pairing with $\mathcal D^{m\dim X-i}(X^m)$ is
perfect. The invariants of $\ker\nu$ in odd cohomological degree
vanish.
\end{lem}
\begin{proof}
Let $P=\ker(\nu:J(X)\to\mathbb G_m)$. After splitting coefficients,
$P$ is the product of the symplectic groups on $W_a$. On $X^m$,
replace $M_a$ by $M_a^{\oplus m}$. The cohomology ring of an
abelian variety is the exterior algebra on degree one
\cite{MilneKAV}, and $-1$ acting simultaneously in all symplectic
groups acts by $-1$ in odd degree. For degree $2i$ use first the
tensor power, then its alternating quotient. Antisymmetrization
divided by $(2i)!$ splits this quotient equivariantly. In each
tensor summand group the positions belonging to the same $a$.
Taking invariants for each symplectic group in turn leaves the
tensor product of the corresponding invariant spaces, since each
group acts only on its own positions. By the first fundamental
theorem for symplectic groups \cite[\S10]{KraftSharp} each such
space is spanned by pairings of the positions using the invariant
alternating tensor, with arbitrary labels from the multiplicity
spaces. Here we use the multilinear part of the polynomial theorem
and identify the standard representation with its dual by the
form. In the exterior algebra these tensors give sums of products
of degree-two invariants. Each alternating tensor in the standard
space transforms by the multiplier, as is seen in a symplectic
basis by the matrix identity $g\psi^{-1}g^t=\nu(g)\psi^{-1}$.
Thus the $P$-invariants of degree $2i$ are precisely the
$J(X)$-invariants after twisting by $i$. Equivalently one can
check this on scalar homotheties and on $P$.

The invariant subspaces and the image of their multiplication
maps commute with coefficient extension by linear algebra. Hence
the generating assertion descends to $D$. The degree-two
invariants with twist one are spanned by divisors. For Hodge
classes this is the Lefschetz theorem on $(1,1)$ classes. For
potential Tate classes take the connectedness extension and apply
Faltings' endomorphism theorem with a polarization, identifying
divisors with Rosati-symmetric endomorphisms
\cite{HodgeFive,FaltingsFive,MilneKAV}. More explicitly, an
invariant alternating form on the Tate module with values in the
cyclotomic line has the form $\psi(T\,\cdot,\cdot)$ with $T$
commuting with the connected group. Alternation means that $T$
is self-adjoint. Faltings identifies it with a coefficient-linear
combination of rational endomorphisms, and taking their symmetric
parts gives the required divisor classes. This proves the equalities.

Poincar\'e duality identifies the two complementary cohomology
groups with their indicated twists as dual representations. The
induced pairing is perfect on invariants because in a semisimple
representation only the trivial isotypic part contributes to
invariant functionals, and all linear functionals on that part
extend by zero on the other isotypic parts. This supplies the
claimed dual bases by divisor products.
\end{proof}

This separation identifies which classes can contribute to the quotient by algebraic cycles.

\begin{thm}[The quotient by algebraic classes on a product]\label{t:transferT8}
Assume \eqref{eq:SpT8} for $X$ in the selected convention and
$\ch_{\bar K}(X,B)=0$. For $m,n\ge1$, put $Y=X^m\times B^n$,
$x=m\dim X$ and $b=n\dim B$. The factor $B$ may be zero, in
which case $B^n$ is a point. For each $0\le r\le x+b$ and
$\mathcal V=\mathcal I,\mathcal A,\mathcal E$ the exterior product
induces an isomorphism
\begin{equation}\label{eq:quotientT8}
 \bigoplus_{i=\max(0,r-b)}^{\min(x,r)}
       \mathcal D^i(X^m)\otimes_D\mathcal V^{r-i}(B^n)
          \ \xrightarrow{\ \sim\ }\ \mathcal V^r(Y).
\end{equation}
In particular, in this codimension all the prescribed classes on
$Y$ are algebraic if and only if this holds on $B^n$ in exactly
the range
\[
               \max(0,r-x)\le j\le\min(b,r).
\]
The assertion transfers by any geometric isogeny to $Y$. If
$X,B$ are defined over $K$, the \'etale formulas are equivariant
for $\Gamma_K$. For a form over $K$ with a chosen geometric isogeny,
use the transported Galois action on the sum. Taking $\Gamma_F$
invariants in the formula for $\mathcal E_\ell$ gives the quotient
over each finite extension $F/K$. If $B$ too has its classes
generated by divisors in the indicated degrees, the corresponding
fixed Tate classes on the form are spanned by transfers of divisor
products.
\end{thm}
\begin{proof}
For $B=0$ the assertions follow from the two preceding lemmas.
Otherwise apply Theorem~\ref{t:separateT8}. The kernel of projection
of the joint group to $J(B)$ is $P=\ker\nu$ on $X$. In the
K\"unneth decomposition a $P$-invariant class has only even
degree $2i$ on $X^m$ by Lemma~\ref{l:dualT8}. Transfer $i$ units
of the twist to that factor and $r-i$ to the other. The invariant
space in the first factor is now $\mathcal D^i(X^m)$ with trivial
action of the entire joint group. Projection to $J(B)$ is onto,
so taking the remaining invariants gives
\eqref{eq:quotientT8} for $\mathcal I$. The same argument shows
that an invariant in degree $d$ with arbitrary twist $j$ vanishes
unless $d=2j$, by Hodge weight or by purity at a good finite place
after the extension fixing it, as in Theorem~4.2~\cite{series5}.

One inclusion for $\mathcal A$ follows by exterior products of
cycles. To prove the converse let $\alpha$ be algebraic on $Y$
and write its invariant decomposition as
$\sum_{i,k}u_{ik}\times v_{ik}$ using a basis $u_{ik}$ for each
$\mathcal D^i(X^m)$. Take the dual basis $u_{ik}^*$ from
Lemma~\ref{l:dualT8}, and write $p_X,p_B$ for the projections.
Then
\begin{equation}\label{eq:coefficientT8}
                 v_{ik}=(p_B)_*(p_X^*u_{ik}^*\cup\alpha).
\end{equation}
In fact only $X^m$-degree $2x$ survives integration, and the
remaining pairing is the Kronecker delta on the chosen basis.
All operations in this equality are compatible with cycle classes.
Since $u_{ik}^*$ is algebraic, the coefficient $v_{ik}$ is algebraic
as well. This proves the equality for $\mathcal A$. Taking the
quotient of the two direct sums proves it for $\mathcal E$,
without any choice of representatives in that quotient. Each
$\mathcal D^i$ in the displayed range is nonzero, since an ample
class has nonzero top self-intersection and thus nonzero powers
through degree $x$. This proves the equivalence for each $r$.

An isogeny induces an isomorphism on these cohomology rings. Its
inverse there is given by pushforward divided by the degree,
by the projection formula and invertibility on degree one.
Algebraic subspaces therefore correspond, and divisor products
correspond since a quasi-inverse isogeny composed with the original
is multiplication by a nonzero integer, which acts by the square
of that integer in degree two. The isomorphism for varieties over
$K$ is natural in the two factors and is Galois equivariant.
Transport along a geometric isogeny conjugates the action by that
identification. In particular a Galois conjugate of a chosen
isogeny need not be the same isogeny. In either case apply
Lemma~\ref{l:descentT8} to the variety over $K$, which also proves
the last assertion.
\end{proof}

The formula for invariants over $F$ requires the action on the
whole tensor product in each degree. Taking fixed subspaces on
the two factors separately could discard two nontrivial and dual
finite representations whose tensor product contains a trivial
summand. We will give a construction in which precisely this
distinction detects all potential classes.

\subsection{Examples beyond planes}
To use the theorem in both conventions one needs a source of
symplectic groups in the given dimensions. We spell out an
unconditional family. The large-image and product results for
these factors are prior theorems, and the separation above also
applies to a complementary variety outside this family.

\begin{cor}[Products in arbitrary relative dimensions under a group hypothesis]\label{c:largeT8}
Let $X$ be geometrically isogenous to a product of positive powers
of pairwise geometrically nonisogenous simple abelian varieties of
Albert type I or II. For a simple factor of dimension $g$ let $e$
be the degree of the center of its geometric endomorphism algebra
and put $h=g/e$ in type I, $h=g/(2e)$ in type II. Suppose each
factor is fully of Lefschetz type in the sense of Hindry and Ratazzi
\cite[Definition~1.4]{HRT8}. In particular this holds when each
$h$ is odd or equal to two. Then on all powers of $X$ the rational
Hodge and potential Tate classes at every prime are generated by
geometric divisor classes, and the Tate classes over each finite
extension by transfers of their products. The Mumford--Tate
conjecture holds for $X$.

All these conclusions hold also after adjoining a product of
elliptic curves, identifying isogenous factors first. With an
arbitrary geometrically disjoint abelian complement $B$, the
obstructions on the product are those of \eqref{eq:quotientT8}
for the original $X$ and $B$. The Mumford--Tate comparison for
$X\times B$ at any given prime is equivalent to that for $B$.
\end{cor}
\begin{proof}
After a finite extension take the factors, geometric endomorphisms
and isogeny over that field. For an individual factor the
similitude centralizer is of the form \eqref{eq:SpT8}, with a
$2h$-dimensional standard block for each embedding of the center.
Indeed the endomorphism algebra splits into copies of the ground
field in type I and two-by-two matrix algebras in type II. In
the latter case the positive involution is orthogonal on the
multiplicity plane. Its adjoint form is symmetric there and the
form on the commuting standard space is alternating. This is the
description in \cite[\S3, especially Definition~3.6]{HRT8}.
The stipulated equality of the special groups, together with
surjectivity of the multiplier, gives exactly \eqref{eq:SpT8}
in both realizations. For the stated numerical family use
\cite[Theorem~3.7(1)]{HRT8}, with the results of Banaszak, Gajda
and Kraso\'n \cite{BGKT8} and the relative dimension two case
discussed by Lombardo \cite{LombGalSeven}. The groups with
multipliers agree under comparison, since they are described by
the same endomorphisms and polarization.

Apply Theorem~\ref{t:separateT8} successively. This also recovers
the product assertion in \cite[Theorem~10.10]{HRT8} for these
groups. Theorem~\ref{t:transferT8} with point complement gives the
cycle statement. Non-CM elliptic factors are already included.
For the product of the CM elliptic factors use
Proposition~5.1~\cite{series5} and Theorem~13.2~\cite{series5} on
that entire complement, and now apply the same product formula.
For arbitrary $B$ the fiber products of Theorem~\ref{t:separateT8}
coincide under comparison if the groups for $B$ do, and conversely
equality implies equality after projection to $B$. For the general
stability of the Mumford--Tate conjecture under products see
Commelin \cite[Theorems~10.3 and 10.5, Remark~10.4]{CommelinT8}.
\end{proof}

For instance, a simple factor of dimension six with full geometric
endomorphism algebra a real quadratic field has $h=3$. Each
standard symplectic space has dimension six. It can be combined
with a simple factor of dimension two with endomorphism algebra
$\Q$, for which $h=2$, and arbitrary elliptic factors. The
conclusions here are about Hodge, Tate and Mumford--Tate. The
Ogus and de Rham--Betti conclusions of
Theorem~13.2~\cite{series5} have not been extended by this example.

\section{Comparing the two cycle problems over the ground field}\label{s:baseT8}
A comparison of connected groups describes potential invariants.
To see what an assertion over one number field can imply about
Hodge classes, one must retain the finite representation discarded
by that comparison. We first give the comparison in each
codimension and then realize a test for the entire finite
representation by adding one abelian variety.

\subsection{An exact sequence with its finite action}
Write $Y/K$ for any positive-dimensional abelian variety, possibly
a power of one. Use Betti--\'etale comparison to identify the
underlying cohomology after scalar extension. For the following
statement the word Tate refers only to the cycle-class assertion,
with rational $\ell$-adic coefficients.

\begin{prop}[The difference between the two quotients]\label{p:comparisonT8}
The Hodge classes $\mathcal I^r_{\mathrm H}(Y)$ have a natural
rational action of $\Gamma_K$ by transport of absolute Hodge
classes, with stable algebraic subspace. The action factors through
a finite quotient. With
\[
 \mathcal U^r_\ell(Y)=
 \mathcal I^r_\ell(Y)/
      \big(\mathcal I^r_{\mathrm H}(Y)\otimes_\Q\Q_\ell\big)
\]
there is an exact sequence of finite-image representations
\begin{equation}\label{eq:comparisonT8}
 0\longrightarrow \mathcal E^r_{\mathrm H}(Y)\otimes_\Q\Q_\ell
 \longrightarrow \mathcal E^r_\ell(Y)
 \longrightarrow \mathcal U^r_\ell(Y)\longrightarrow 0 .
\end{equation}
For every finite extension $F/K$ the sequence remains exact on
invariants, with middle term $\mathcal E^r_{\ell,F}(Y)$.
If the Mumford--Tate conjecture holds at $\ell$ for $Y$, then
$\mathcal U^r_\ell(Y)=0$ and
\[
 \dim_{\Q_\ell}\mathcal E^r_{\ell,F}(Y)=
          \dim_{\Q}\big(\mathcal E^r_{\mathrm H}(Y)\big)^{\Gamma_F}.
\]
In particular the vanishing of the potential Tate quotient implies
the corresponding rational Hodge assertion without Mumford--Tate.
The converse holds under that comparison.
\end{prop}
\begin{proof}
We use Deligne's theorem on absolute Hodge cycles for abelian
varieties \cite{DeligneFive}. The implications relating the
conjectures are classical, see Milne
\cite[Theorems~1.21, 1.23 and 1.26]{MilneFive}.
For a rational Hodge class and $\sigma\in\Gamma_K$, extend $\sigma$
to an automorphism of $\C$. Absolute Hodgeness gives a rational
Hodge class on the conjugate variety, which is the same variety
since $Y$ is over $K$. Its comparison at every prime is the
$\sigma$-translate of the original \'etale component. In particular
the resulting rational class does not depend on the chosen
extension of $\sigma$, by injectivity of comparison at one prime.
The same injectivity gives the group law. This proves rational
stability, with the action on algebraic classes also obtained by
conjugating cycles over $\bar K$.

To verify finiteness explicitly, fix a prime. The orbit of any
rational class in the $\ell$-adic vector space lies in a countable
set because the Hodge space is finite dimensional over $\Q$.
The stabilizer is closed by continuity. If it were not open, each
of its cosets would be closed with empty interior, contradicting
the Baire property of the compact profinite group covered by
countably many such cosets. Hence each orbit is finite. Intersect
the open stabilizers of a rational basis. In particular the entire
Hodge space after scalar extension lies in $\mathcal I^r_\ell(Y)$.
The comparison identifies the algebraic subspaces exactly since
both are spanned by the same geometric cycles. Dividing the two
nested invariant spaces by this common algebraic subspace gives
\eqref{eq:comparisonT8}.

For the assertion on invariants use Lemma~\ref{l:descentT8} and
finite averaging, which commutes with coefficient extension.
Under Mumford--Tate the two groups fixing the classes agree after
scalar extension. The twisted cohomology is a representation of
these groups via exterior powers and the inverse multiplier.
Invariants commute with scalar extension, so the two spaces
forming $\mathcal U^r_\ell(Y)$ agree. This proves the remaining
statements.
\end{proof}

In particular a Tate assertion over $K$ alone tests the fixed
part of the rational Hodge quotient. A representation of a finite
group can be nonzero and have zero fixed part. This elementary
possibility is why a proof about one base field requires a
separate passage to potential invariants. This observation does
not exhibit a nonalgebraic rational Hodge class.

\subsection{One auxiliary abelian variety for every power and prime}
The regular representation provides a concrete way to recover
all the potential classes using only fixed classes over $K$.
The construction uses the familiar Artin permutation module and
the adjunction for induced representations, realized by coordinate
divisors as in Section~7~\cite{series3}. This time a single auxiliary
factor suffices, independently of the degree, power and prime.

\begin{thm}[A split comparison after raising codimension by one]\label{t:regularT8}
Let $B/K$ be an abelian variety of positive dimension.
There exists an abelian variety $X/K$ geometrically isogenous
to a power of one non-CM elliptic curve, with
$\ch_{\bar K}(X,B)=0$, for which there are split injections of
$\Q_\ell$-vector spaces
\[
  \mathcal E^r_\ell(B^n)
       \ \lhook\joinrel\longrightarrow\
       \mathcal E^{r+1}_{\ell,K}(X\times B^n)
       \qquad (n\ge1,\ 0\le r\le n\dim B)
\]
simultaneously for all primes $\ell$. For each $\ell$ the following
are equivalent.
\begin{enumerate}
\item Potential Tate classes on all powers of $B$ are algebraic.
\item On every $X\times B^n$, the Tate classes over $K$ in
codimensions $1$ through $n\dim B+1$ are spanned by classes of
cycles over $K$.
\item On every power of $X\times B$, all Tate classes over $K$
are spanned by classes of cycles over $K$.
\end{enumerate}
Any one of these assertions implies the rational Hodge conjecture
on all powers of $B$. If the Mumford--Tate comparison holds for
$B$ at this prime, the latter Hodge conjecture also implies all
three assertions.
\end{thm}
\begin{proof}
Let $L/K$ be the connectedness extension of $B$. This is the finite
Galois extension cut out by the component quotient of the Galois
image on degree one. Serre's independence theorem, recalled by
Silverberg and Zarhin \cite[Introduction]{SZGalSeven}, makes this
field independent of $\ell$. Put $\Pi=\operatorname{Gal}(L/K)$.
By the observation before Lemma~\ref{l:descentT8}, the action on
the potential classes on every power factors through $\Pi$.

Choose a non-CM elliptic curve $E/K$ geometrically disjoint from
$B$. Indeed Section~7~\cite{series3} constructs arbitrarily many
distinct geometric isogeny classes with $j=1/p$ for primes $p\ge5$,
whereas $B$ has only finitely many simple isogeny factors. Set
$X=\operatorname{Res}_{L/K}(E_L)$. Over $L$ it is a product of
copies of $E$ indexed by $\Pi$, on which Galois permutes the
labels regularly. Choose labels so that the action is on the left.
Let $u_g$ be the divisor class obtained by pulling the origin back
from the $g$th copy, and set $u_g^*=\prod_{h\ne g}u_h$, with the
empty product equal to one. The identities
$u_h^2=0$ and $\deg\prod_h u_h=1$ give
\[
                         \int_X u_g^*u_h=\delta_{gh}.
\]
Thus the $u_g$ span a copy of the regular representation in
$\mathcal D^1(X)$.

For $v\in\mathcal I_\ell^r(B^n)$ take
\[
             w(v)=\sum_{g\in\Pi}u_g\times gv .
\]
Simultaneous left translation of the two indices fixes the sum,
so this is a class over $K$ in the sense of Galois invariance.
If $v$ is algebraic, each summand is algebraic over $\bar K$.
Lemma~\ref{l:descentT8} then supplies a cycle combination over $K$
with the class $w(v)$. Hence $w$ descends to a linear map on
the indicated quotients. A left inverse takes a fixed class
$\beta$ to $(p_B)_*(p_X^*u_1^*\cup\beta)$, where $1$ is the identity
of $\Pi$. The result is fixed over $L$ because $u_1^*$ is, and
algebraic classes give algebraic classes. The displayed pairing
returns $v$ on $w(v)$, proving split injectivity.

Consequently (2) implies (1). Theorem~\ref{t:transferT8}, applied
with the elliptic power $X$ and arbitrary powers of $B$, proves
that (1) implies (3) by the invariant quotient formula. Finally
$X\times B^n$ is a retract over $K$ of $(X\times B)^n$ by
projecting to one copy of $X$ and inserting origins in the other
copies. Pull back along the projection, represent by cycles and
pull back along the section to deduce (2) from (3). These
pullbacks preserve cycle classes because the varieties are smooth.
Proposition~\ref{p:comparisonT8} applied to each power gives the
last assertions, since the connected comparison on degree one
is unchanged by repetition.
\end{proof}

\subsection{What additional conjectural inputs would change}
The statements above are independent of a general proof of
Mumford--Tate or of the rational Hodge conjecture for CM varieties.
We detail the consequences of two distinct external inputs, in
order to separate them from the unconditional cases just proved.

First, if the general comparison asserted in the OpenAI manuscript
\cite{OAIMTT8} is taken as an input for $B$, the last term of
\eqref{eq:comparisonT8} vanishes for every $B^n$ at every prime.
The potential Tate quotient is then precisely the rational Hodge
quotient after extension of scalars. Vanishing of that rational
quotient would still require algebraic cycles. In particular
Mumford--Tate alone gives no such construction.

Second, when $B$ has complex multiplication the Mumford--Tate
comparison is classical by the theory of complex multiplication
of Shimura and Taniyama, see \cite[\S1]{MilneFive}. If the rational
Hodge assertion of the OpenAI CM manuscript \cite{OAICMT8} is
used for all powers of this $B$, then both quotients vanish on
these powers by Proposition~\ref{p:comparisonT8}. For every
symplectic $X$ as in Corollary~\ref{c:largeT8} geometrically
disjoint from $B$, \eqref{eq:quotientT8} and finite descent give
rational Hodge and Tate over the indicated fields on all powers
of every $K$-form up to isogeny of $X\times B$. In this deduction
the cycles on $B$ need not be products of divisors. This use of
the CM manuscript is separate from the unconditional case of a
product of CM elliptic curves, which uses Kahn's theorem.
Neither deduction addresses integral coefficients, the order of a
pole of an $L$-function, or arbitrary smooth projective varieties.

\begin{proof}[Proof of Theorem~\ref{AN}]
Use Theorem~\ref{t:transferT8} for the quotient and its descent.
The first arrow of \eqref{eq:comparisonT8} and the vanishing of
its last quotient under Mumford--Tate give the comparison, by
Proposition~\ref{p:comparisonT8}.
\end{proof}

\section{Realizing finite extensions of symplectic groups}\label{s:realforms8}
In Section~12~\cite{series5} the abelian variety over the ground
field came first. We now prescribe an algebraic group with its
multiplier before choosing any variety. We solve this inverse
problem for products of symplectic similitude groups with common
multiplier, allowing arbitrary permutations among factors of the
same size. We first let the number field vary. A prescribed
extension of number fields introduces a distinct arithmetic
obstruction, which we compute below.

Our group calculation is the multiplier-preserving case of the
classical description of extensions by outer actions and central
factor sets. See Gaetz and Vogan \cite[Theorems~1.2 and 3.5]{GVForms8}
and Johnston, Mart\'in Duro and Rumynin \cite{JDRForms8}.
For related realization questions with the dimension fixed, see
the genus-two work of Fit\'e, Kedlaya, Rotger and Sutherland
\cite{FKRSForms8} and Fit\'e and Guitart \cite{FGForms8}.
Here the dimension may grow. We prescribe the whole extension
over algebraically closed coefficients, including a character
on every component. We make no assertion of equidistribution.

\subsection{The finite extension left by the multiplier}
Work over an algebraically closed coefficient field of
characteristic zero. Let $I$ be a nonempty finite set, $d_i\ge1$
integers, and $W_i$ standard symplectic spaces of dimension $2d_i$.
Identify standard spaces of the same dimension using their bases.
Write
\[
 H=\left\{(g_i)\in\prod_i\operatorname{GSp}(W_i):
                   \nu(g_i)=\nu(g_j)\text{ for all }i,j\right\},
 \qquad
 H_1=\prod_i\operatorname{Sp}(W_i),\quad N=\{\pm1\}^{I}.
\]
Here $\nu$ is the common multiplier and $N=Z(H_1)$. We consider
extensions $1\to H\to J\to F\to1$ by a finite component group
$F$, equipped with a character $\nu_J$ extending $\nu$.
Equivalence fixes $H,F$ and respects the character. Giving up the
markings would require further identifications.

\begin{prop}[Reduction to signs]\label{p:signext8}
The data classifying these extensions are an action of $F$ on
$I$ preserving $d_i$ and a class $\alpha\in H^2(F,N)$ with
the associated permutation action on $N$. If
$1\to N\to\widetilde F\to F\to1$ represents the class, the
extension and its multiplier are
\begin{equation}\label{eq:signmodel8}
 J=(H\rtimes\widetilde F)/\{(n,n^{-1}):n\in N\},
 \qquad \nu_J([h,s])=\nu(h),
\end{equation}
where $\widetilde F$ acts by the indicated permutations.
\end{prop}
\begin{proof}
The derived group of $H$ is $H_1$, since the latter is perfect
and the quotient is the multiplier torus. The diagonal scalar
torus and $H_1$ generate $H$, by taking a square root of the
multiplier. That torus is the connected center, since a central
element acts by scalars on every $W_i$ and their squares must
agree. Conjugation fixes this torus pointwise, since it preserves
its squaring map to the multiplier and the torus is connected.
On $H_1$ conjugation permutes the simple factors of equal dimension.
All automorphisms of an individual symplectic group are inner,
by the based root datum and the absence of diagram symmetries
in type $C$ (including $A_1$ for $d_i=1$)
\cite[Chapters~23--24]{MilneAG}. Thus in each component we can
multiply a representative on the left by a member of $H_1$
to make conjugation the standard permutation. Multiplying next
by a diagonal scalar makes its multiplier one without changing
conjugation.

All such representatives form a subgroup $\widetilde F$.
Its intersection with $H$ is the center in the multiplier-one
subgroup, exactly $N$. Thus $\widetilde F$ is finite, maps onto
$F$ and acts on $N$ by permutation. The multiplication map from
the semidirect product onto $J$ has the displayed kernel. It
induces an isomorphism on each component, by translation from
$H$. Conversely the graph of inversion in \eqref{eq:signmodel8}
is normal since $N$ centralizes $H$ and the two actions on it
agree. The quotient has the stated kernel and multiplier, and
the distinguished finite subgroup just constructed is the
embedded copy of $\widetilde F$.

Finally choose representatives $s_f$ in this finite group with
$s_1=1$. The elements $c(f,g)=s_fs_gs_{fg}^{-1}\in N$ obey
$c(f,g)c(fg,h)=f(c(g,h))c(f,gh)$ by associativity.
Changing the section by $a_f\in N$ changes $c$ by
$a_f f(a_g)a_{fg}^{-1}$. Conversely the product
$(n,f)(m,g)=(n f(m)c(f,g),fg)$ reconstructs the group from
the normalized cocycle, and such a change gives an equivalent
extension. The distinguished subgroup is preserved by equivalence.
This proves both directions of the classification.
\end{proof}

\subsection{Independent simple factors with prescribed conjugates}
We shall need monodromy for the entire tuple, including all conjugate
factors. The construction below imposes two places of different
residue characteristics at each position so that at least one can
always be used for inertia at a given coefficient prime. We use
Hall's reduction condition \cite{HallForms8}, Zarhin's endomorphism
theorem \cite{ZarJacIX} and the rank-one inertia argument in
\cite[proof of Theorem~4.3]{ZarBigForms8}. We give the product
argument to make the independence of the various positions explicit.

\begin{lem}[An orbit of factors at each prescribed size]\label{l:orbitforms8}
Let $L/K$ be a Galois extension of number fields with group $F$
acting on $(I,d)$ as above. Take one representative $i$ per orbit,
write $F_i$ for its stabilizer and $K_i=L^{F_i}$. There are principally
polarized abelian varieties $B_i/K_i$ of dimension $d_i$ for which
all the conjugates indexed by $F/F_i$, over all orbits, have
geometric endomorphism ring $\Z$ and are pairwise geometrically
nonisogenous. The connected algebraic monodromy of their product
over $L$ is $H$ at every prime. The same assertion holds with
arbitrary positive multiplicities, acting on the repeated copies
diagonally.
\end{lem}
\begin{proof}
For each orbit take two finite places of $K$ splitting completely
in $L$, with all residue characteristics distinct, odd and larger
than $2\max_i d_i+2$. These choices are possible by Chebotarev
\cite{ChebRes}. For each chosen place fix a place of $L$ above it.
For any orbit representative $j$ the embeddings of $K_j$ into $L$
over $K$ index distinct places of $K_j$ under this fixed place.
Indeed reduction here amounts to the projections onto the
$[K_j:K]$ factors in $K_j\otimes_K K_v\simeq K_v^{[K_j:K]}$.

At the two places for orbit $i$, prescribe bad reduction at the
identity embedding of $K_i$ only and good reduction at all other
positions, including every other orbit. For $d_i=1$ choose a
Weierstrass equation $y^2=x^3+a x+b$. At the bad places take
$a\equiv-3,\ b\equiv2+\pi$ modulo $\pi^2$, for a local uniformizer
$\pi$. Then $4a^3+27b^2$ has valuation one and $a$ is a unit,
so the reduction is multiplicative and the $j$-invariant is
nonintegral. The reduced cubic has one node. In particular there is
no complex multiplication by integrality of singular moduli
\cite{SutherlandK}. At good places choose any smooth reduction.

For $d_i>1$ put $n=2d_i+1$ and use the Jacobian of the smooth
projective model of $y^2=f(x)$ with $f$ monic of degree $n$.
At a bad place prescribe modulo $\pi^2$ the polynomial
\[
                     (x^2-\pi)\prod_{a=1}^{n-2}(x-a).
\]
At a good place prescribe squarefree reduction. At three further
large distinct places of $K_i$ prescribe squarefree factorization
types $(n)$, $(n-1,1)$ and $(2,1,\ldots,1)$ respectively. Such
polynomials exist by the existence of finite fields of each
degree and the choice of residue sizes. Chinese remaindering
on the coefficients gives the required equations in both cases.
The Frobenius permutations show that the Galois group of $f$
is transitive, contains a cycle transitive on all but one letter,
and contains a transposition. The stabilizers are transitive
on the remaining letters by conjugating the long cycle. Hence
the group is doubly transitive and the conjugates of the
transposition include every transposition. It is $S_n$.
Zarhin's theorem gives geometric endomorphism ring $\Z$.

The bad reductions are semistable with toric rank one. In the
hyperelliptic case the special fiber has a unique ordinary node
at $x=y=0$, by the nonzero constant term of the residual factor.
At infinity use $1/x$ and $y/x^{d_i+1}$, giving simple branching
there. The normalization at the node has equation obtained by
dividing out $x^2$ and replacing $y$ by $y/x$, and is connected
of genus $d_i-1$. The total surface is regular at the node since
the constant term has valuation one. The connected Picard group
of the nodal fiber is an extension of the Jacobian of the
normalization by a one-dimensional torus, the gluing parameter
at the two preimages of the node. The semistable Jacobian
description identifies this with the connected reduction
\cite[pp.~1--2]{HallForms8}, \cite[\S6]{ZarBigForms8}.
At the other positions smooth reduction gives good reduction.
Conjugating the chosen place of $L$ moves the unique bad position
to any desired member of its orbit.

Fix $\ell$ and a position $i$, now allowing every member of $I$.
At one of its two places the residue characteristic differs from
$\ell$. Inertia fixes the Tate spaces of all other positions.
On $W_i$ the invariant subspace has codimension one and each
inertia element differs from the identity by a square-zero operator.
Indeed the orthogonal complement of the invariants is the Tate
space of the toric part by Grothendieck's semistable reduction
criterion \cite[Expos\'e~IX, Proposition~3.5(iii)--(iv)]{SGAForms8},
as in \cite[proof of Theorem~4.3]{ZarBigForms8}. Some element
therefore acts by $1+U$ with $\rk U=1$ on this position and
$U=0$ elsewhere. All powers $1+mU$ for integral $m$ belong to
the image, so their Zariski closure contains $1+tU$ for every
scalar $t$. This subgroup lies in the connected group. In
particular no two positions can become isogenous over a finite
extension, since the connected group is unchanged and their
representations of this subgroup differ.

Write $J_0$ for the connected group over algebraically closed
coefficients. We have $J_0\subset H$ by the common cyclotomic
multiplier. On $W_i$ its action is irreducible by semisimplicity
and the geometric endomorphism computation, using Faltings over
a finite extension killing the component group
\cite{FaltingsFive}. In the symplectic Lie algebra a rank-one
element is a nonzero scalar multiple of
$T_v:x\mapsto\langle v,x\rangle v$ for some $v\ne0$, since
the associated bilinear form is symmetric of rank one. Conjugation
therefore puts all $T_w$ with $w\in J_0v$ in the Lie algebra,
supported in this position only. The orbit spans by irreducibility,
and the pairs of its members with nonzero pairing are dense in
the product of the orbit with itself, by connectedness and
nondegeneracy. For such pairs the bracket is
\[
 [T_v,T_w](x)=\langle v,w\rangle
        \big(\langle w,x\rangle v+\langle v,x\rangle w\big).
\]
By density the symmetric expression in parentheses belongs to the
Lie algebra for all pairs in the orbit. Bilinearity and spanning
give all of $\operatorname{Sym}^2 W_i\simeq\mathfrak{sp}(W_i)$.
This holds independently in every position, so $H_1\subset J_0$
by connectedness and equality of the intersection Lie algebras.
The cyclotomic character has infinite image on every finite
extension, giving the remaining multiplier torus. Repeating
copies changes only the diagonal representation, as claimed.
\end{proof}

\subsection{The realization theorem}
Let $q:\Gamma_K\to F$ denote the quotient cutting out $L/K$,
where $\Gamma_K=\operatorname{Gal}(\bar K/K)$. We say precisely
which geometric models are allowed in our fixed-field converse.
We require a product decomposition up to geometric isogeny,
indexed by $I$ with the prescribed action through $q$. There is
one simple isogeny class per position, of dimension $d_i$ and
geometric endomorphism ring $\Z$, and the representative for
each orbit admits a model up to isogeny over $K_i$. We require
connected monodromy $H$ on the standard factors with positive
multiplicities. We call these the \emph{model hypotheses} below.
The hypothesis on models distinguishes a descent issue for an
individual simple factor from the multiplicity problem.

\begin{thm}[Realization with a prescribed component field]\label{t:realforms8}
Take the extension with multiplier in
Proposition~\ref{p:signext8} and the quotient $q$ above.
The following are equivalent.
\begin{enumerate}
\item There is an abelian variety $A/K$ under the model hypotheses
whose full algebraic monodromy at one prime is the given marked
extension, with component map $q$.
\item The continuous inflation of $\alpha$ to $H^2(\Gamma_K,N)$
is zero.
\item There is such a variety of dimension
\[
                  |F|\sum_{i\in I/F}d_i ,
\]
where the sum uses one representative per orbit, realizing the
extension simultaneously in the three groups of
Section~12~\cite{series5} over algebraically closed coefficients,
at every prime.
\end{enumerate}
The marking uses the standard modules from the geometric factors
and the multiplier on the Tate module. The construction in (3)
satisfies Mumford--Tate, rational Hodge and rational Tate on all
powers, including Tate over every finite extension of $K$.
\end{thm}
\begin{proof}
The vanishing in (2) is equivalent to a continuous homomorphism
$b:\Gamma_K\to\widetilde F$ lifting $q$. Indeed write a lift as
$a_\sigma s_{q(\sigma)}$ in terms of the section in
Proposition~\ref{p:signext8}. The homomorphism identity says that
the inflated factor set is the inverse coboundary of $a$.
Surjectivity of $b$ is unnecessary.

Suppose (2) holds. For each orbit representative $i$ let
$\widetilde F_i$ be the inverse image of $F_i$ and let
$\chi_i(n)=n_i$ on $N$. Use the rational module
\[
          M_i=\Q[\widetilde F_i]\otimes_{\Q[N]}\Q_{\chi_i}.
\]
It has a basis of coset representatives indexed by $F_i$.
Since $F_i$ fixes $i$, the action of $N$ is scalar by $\chi_i$.
The matrices are signed permutations, with underlying permutations
the left regular action of $F_i$. In particular the action modulo
scalars of $F_i$ is faithful. On inducing further to
$\widetilde F$ we get spaces $M_j$ at each $j\in F i$.
Explicitly choose $s_j\in\widetilde F$ carrying $i$ to $j$,
with $s_i=1$. The block of $s$ from $M_j$ to $M_{sj}$ is the
action of $s_{sj}^{-1}s s_j\in\widetilde F_i$. These blocks
multiply because the two middle representatives cancel.
On the block $j$ an element $n\in N$ acts by $n_j$.

On $\bigoplus_j W_j\otimes M_j$ let $H$ act on the first
factors, and let $P(s)$ permute the standard spaces according
to $s$ and apply the preceding blocks on the second factors.
It preserves the sum of the alternating forms tensored with the
standard dot products. The relation $P(n)=n\in H$ holds. If
$P(s)\in H$, its permutation must be trivial. In every block
its second factor must then be scalar, as is seen by commuting
with the full multiplicity matrix algebra. The regular permutation
action at any one representative forces $s\in N$. It follows
that the operators $hP(s)$ realize exactly
\eqref{eq:signmodel8}. Indeed they implement the permutation
action and the kernel of the product representation is exactly
the indicated graph.

Take the $B_i$ of Lemma~\ref{l:orbitforms8}. On $\Gamma_{K_i}$
use the homomorphism given by $b$ followed by the action on $M_i$
to twist $B_i^{|F_i|}$. The endomorphism algebra is the rational
matrix algebra with trivial Galois action, so this is the descent
of Lemma~12.1~\cite{series5}. In fact the signed permutations
preserve the integral product polarization. Call the resulting
variety $A_i$ and set
\[
                  A=\prod_{i\in I/F}\operatorname{Res}_{K_i/K} A_i.
\]
Its dimension is $\sum_i [F:F_i]d_i|F_i|$ over the orbit
representatives, which is the claimed value.

Here is the action after geometric identification. Choose lifts
$\gamma_j\in\Gamma_K$ carrying $i$ to $j$ and take
$s_j=b(\gamma_j)$ in the preceding formula. Weil restriction
over $\bar K$ is a product over embeddings
\cite[\S13]{WeilSharp}, and on the block from $j$ to
$\sigma j$ the stabilizer element is
$\gamma_{\sigma j}^{-1}\sigma\gamma_j$.
Its multiplicity matrix is therefore exactly the block of
$P(b(\sigma))$. On the first factor the map is the Galois
transport on the conjugate $B_i$'s. In symplectic bases its
multiplier is the common cyclotomic character by functoriality
of the Weil pairing. Thus the entire Galois operator is in
$H P(b(\sigma))$. Over a finite extension killing $b$ the
connected group is $H$ by Lemma~\ref{l:orbitforms8}. Since $q$
is onto and $N$ is absorbed into $H$, the full closure is the
desired union of cosets.

For the other groups, the geometric endomorphism algebra is
$\prod_j\operatorname{End}_\Q(M_j)$. Its centralizer in the
similitudes is $H$, by taking matrix units in each block and
using the product polarization. Thus the geometric Lefschetz
group is $H$ by \cite[(0.1) and Theorem~5]{KahnCL}. The
inclusions of Section~4~\cite{series5}, dualized to homology,
place the Mumford--Tate and geometric numerical groups between
connected monodromy and this group. They all coincide.
The coset argument in Theorem~12.2~\cite{series5}, applied
to $A$ with the identity twist, proves the two remaining
arithmetic group assertions. In particular the field of all
geometric endomorphisms is $L$. By Theorem~\ref{t:transferT8}
with the complementary factor zero, the geometric invariant
classes on each power are spanned by products of divisors.
For an invariant over a finite extension of $K$, take a further
finite Galois field of definition of the contributing divisors
and average their products by normalized transfer. This realizes
the given class over the required base. This proves (3) and its
cycle assertions. The implication (3) to (1) is immediate.

Conversely suppose (1) holds, writing $B_i/K_i$ for the
assumed simple models. At position $j$ use the conjugate $B_j$
and the rational space
\[
          M_j=\operatorname{Hom}^0_{\bar K}(B_j,A).
\]
Evaluation gives the isomorphism
$\bigoplus_j V_\ell(B_j)\otimes_\Q M_j\simeq V_\ell(A)$
because the factors are distinct simple objects with rational
endomorphism algebra $\Q$. The embeddings of $K_i$ give a
coherent Galois transport on the conjugates $B_j$. Conjugating
the homomorphisms accordingly gives a genuine finite-image
action on the collection of $M_j$. Finiteness follows by taking
a finite field of definition for a basis in each space.
Choose polarizations of $B_i$ over $K_i$ and symplectic bases
on all the conjugates. The action on the first factors again
has common multiplier. After removing these first-factor
matrices by an element of $H$, the remaining operators permute
the standard spaces and act on the $M_j$ by the indicated
rational maps. They multiply as a representation. Their multiplier
is one because that of the original Galois operator and the
removed element are the same. Their conjugation on $H$ is the
standard permutation. They therefore lie in the distinguished
finite subgroup of Proposition~\ref{p:signext8} and give a
continuous lift of $q$. This proves (2).
\end{proof}

Varying the field gives more freedom in realizing an extension of the component group.

\begin{cor}[Unrestricted choice of field and solvable components]\label{c:freeforms8}
Every extension with multiplier in Proposition~\ref{p:signext8}
occurs as in Theorem~\ref{t:realforms8} over some number field.
If $F$ is solvable, the ground number field can be prescribed
provided the component field is allowed to vary. In the
realizations with $d_i=1$ for every $i$, the four comparisons
of Theorem~13.2~\cite{series5} hold as well.
\end{cor}
\begin{proof}
Realize $\widetilde F$ over some number field by embedding it
in a symmetric group, realizing that group over $\Q$, and
passing to its subgroup's fixed field as in
\cite[Aside~5.41]{FieldsSharp}. If $F$ is solvable then
$\widetilde F$ is solvable since $N$ is abelian. The theorem
of Shafarevich, for instance in the form of
\cite[Theorem~1.1]{FLForms8} with empty set of places, gives
the same realization over the prescribed field. In either
case compose the resulting quotient with $\widetilde F\to F$
to obtain $q$ with a lift. Apply Theorem~\ref{t:realforms8}.
For $d_i=1$ the geometric factors are elliptic, exactly a case
of Theorem~13.2~\cite{series5}.
\end{proof}

For an arbitrary finite $F$ over a fixed field, even a split
extension still requires $F$ as a Galois quotient. Conversely
such a quotient suffices for the split permutation extension
by taking $\alpha=0$. The general fixed-field existence
problem therefore contains inverse Galois. In addition, the
converse in Theorem~\ref{t:realforms8} uses the models over
the stabilizer fields. An isogeny class fixed by a group of
automorphisms need not come with such a model. Without this
assumption the maps of multiplicity spaces in the last paragraph
can themselves carry a factor set, an issue already present
for elliptic $k$-curves \cite{FGForms8}.

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Integral obstructions and mixed products}}
{\centering\small\scshape Integral obstructions and mixed products\par}\nopagebreak
\section{Local obstructions and the least multiplicity for sign groups}\label{s:localforms8}
Two numerical questions remain after the realization construction.
One asks how far the ground field must be enlarged to keep a
prescribed component field. The other asks how many copies of the
simple factors are really needed. The dimensions in
Theorem~\ref{t:realforms8} come from regular representations,
so they need not be minimal.

\subsection{A simultaneous bound for disjoint base change}
Keep the notation of Theorem~\ref{t:realforms8}. A normalized
factor set $c$ as in Proposition~\ref{p:signext8} gives a sign
factor set $c_i(f,g)=c(f,g)_i$ on $F_i$. Coefficients in this
coordinate have trivial $F_i$-action. Put
\[
 \beta_i=\operatorname{Inf}^{\Gamma_{K_i}}_{F_i}[c_i]
             \in H^2(K_i,\mu_2)=\operatorname{Br}(K_i)[2].
\]
The displayed equality is the Kummer identification, using
Hilbert's Theorem~90 and the square map on $\bar K^\times$.

\begin{thm}[Local test and disjoint realization]\label{t:disjoint8}
The obstruction in Theorem~\ref{t:realforms8}(2) vanishes precisely
when every $\beta_i$ vanishes locally at the real places and the
finite places ramifying in $L/K_i$, one $i$ per orbit.
Whether or not this holds, put $m=\max_i [F:F_i]$ and let $D$
be the least power of two strictly larger than $m$. For every
positive multiple $n$ of $D$ there is a number field $K'/K$ of
degree $n$, linearly disjoint from $L/K$, such that the conclusion
of Theorem~\ref{t:realforms8}(3) holds over $K'$ with component
field $LK'$, the same $F$ and the same marked extension.
\end{thm}
\begin{proof}
The permutation module $N$ is the product over orbits of the
coinduced modules from the stabilizers with values in $\mu_2$.
Under Shapiro's lemma the coordinate on each orbit is restriction
to the stabilizer followed by evaluation at its fixed index.
This applies to both finite and continuous cohomology. For the
latter take the direct limit over normal open subgroups acting
trivially on $I$, since continuous cochains with finite coefficients
factor through finite quotients. Thus the obstruction corresponds
to precisely the tuple of $\beta_i$ above. For the cohomology
and local invariant formulas we use \cite[Chapters~II--IV]{CFTForms8},
in particular Proposition~II.1.11 and Proposition~III.1.8.

The Albert--Brauer--Hasse--Noether theorem detects each class in
all completions \cite[Theorem~VIII.4.2]{CFTForms8}. At a complex
place the Brauer group vanishes.
At an unramified finite place the map of the local Galois group
to $F_i$ factors through the procyclic unramified quotient
$\widehat{\Z}$. Its lift to the central extension defined by
$c_i$ is obtained by choosing any preimage of the image of
Frobenius. Indeed this preimage has finite order and gives a
continuous homomorphism from $\widehat{\Z}$. The local obstruction
therefore vanishes. This proves the claimed finite set of tests.

Concretely, for a remaining place $w$ of $K_i$ choose $u$ over $w$
in $L$ and set $D_u=\operatorname{Gal}(L_u/(K_i)_w)$.
Use the crossed product with basis $(e_f)_{f\in D_u}$ over $L_u$
and multiplication
\[
        (a e_f)(b e_g)=a f(b)c_i(f,g)e_{fg}.
\]
Its Brauer class is the localization by the crossed product
description of $H^2$ \cite[Chapter~IV, \S3]{CFTForms8}.
Testing the split algebra of size $|D_u|$ amounts to solving
the matrix-unit identities in a basis together with nonvanishing
of the determinant of the proposed basis. This gives finitely many tests over local fields. At a real place use real closed field decision,
and at a finite place use the $p$-adic decision procedure as in
Section~\mbox{11~\cite{companion3}} \cite{MacWSeven,PRWSeven,TarskiWSeven}.
For clarity on coefficients, a finite extension of $\Q_p$ is
represented as a finite-dimensional algebra over $\Q_p$.
A primitive polynomial of a number field factors over $\Q_p$
with coefficients algebraic over $\Q$, since its roots are
algebraic over $\Q$. One may specify the chosen factors by
isolating congruences from separable factorization over $\Q_p$.
Equivalently, search the algebraic coefficients and the
factorization identities to match sufficiently accurate Hensel
approximations. Distinct monic factors of a separable polynomial
are a finite set, and the local approximations separate them.
The embeddings and automorphisms are then the given number
field maps in these coordinates. Expanding multiplication and
the matrix-unit equations in a power basis reduces them to
polynomial tests over $\Q_p$ with the indicated algebraic constants.
No assumption of unramifiedness of $(K_i)_w/\Q_p$ is needed.

Fix a positive multiple $n$ of $D$. Take a finite set of finite
places of $K$ containing those under the remaining local tests.
At each place in this set prescribe a monic polynomial of degree
$n$ with irreducible separable reduction.
At a further finite place unramified in $L$ require it to be
Eisenstein. At every real place require that it have no real
root. These are nonempty open local conditions on the coefficients.
For the real condition one may perturb $x^n+1$ since $n$ is even,
using uniform positivity on a compact interval and the leading
term outside it.
Weak approximation supplies one polynomial with all these properties.
It is irreducible by the Eisenstein condition and defines an
extension $K'/K$ totally ramified at the extra place. In any
intermediate field the same place is totally ramified, whereas
every subfield of $L$ is unramified there. Thus $K'\cap L=K$,
which gives linear disjointness since $L/K$ is Galois.

At each selected finite place $v$ the completion of $K'$ is
unramified of degree $n$. If $w\mid v$ in $K_i$ has residue
degree $f_w$, every corresponding local compositum has degree
$n/\gcd(n,f_w)$ over $(K_i)_w$. Indeed the maximal unramified
subextension of $(K_i)_w/K_v$ has degree $f_w$, so its intersection
with the unramified extension of degree $n$ has degree
$\gcd(n,f_w)$ by the cyclicity of unramified extensions.
Since $f_w\le [K_i:K]\le m<D$ and $D$ is a power of two dividing
$n$, we have $v_2(f_w)<v_2(D)\le v_2(n)$. Hence the local degree
is even. Restriction multiplies the Brauer invariant by
the local degree, killing $\beta_i$ there. The real places have
become complex and all other local obstructions were already
zero. The stabilizer fields now equal $K_iK'$ by disjointness,
and their obstructions are the restrictions just computed.
Local-global injectivity and Theorem~\ref{t:realforms8} give
the result.
\end{proof}

The sign of the action gives an obstruction when the component field is fixed.

\begin{ex}[A failure over a prescribed component field]\label{e:signreal8}
Take one position, $F=\Z/2$, $\widetilde F=\Z/4$, and let
$L/\Q$ be imaginary quadratic. Complex conjugation has order
two and maps to the generator of $F$. Both possible lifts in
$\Z/4$ have order four. Thus the prescribed quotient does not
lift over $\Q$. By Theorem~\ref{t:disjoint8} a quadratic base
change disjoint from $L$ always suffices, so the bound in the
one-position case is sharp under the model hypotheses.
\end{ex}

\subsection{Sharpness for every largest orbit}
The base change in Theorem~\ref{t:disjoint8} must handle several
different stabilizer fields at once. In the examples below this
simultaneous condition forces divisibility of the global degree
by $D$, even for arbitrarily large degrees. The examples use only
elliptic simple factors, though their number can grow.

\begin{thm}[Optimal uniform disjoint degree]\label{t:orbitsharp8}
For each $m\ge1$ let $D$ be the least power of two strictly larger
than $m$. There are a Galois extension $L/\Q$, a finite set of
positions with largest orbit $m$, and a marked extension with
all $d_i=1$ for which the following equivalence holds for every
positive integer $n$. A realization under the model hypotheses
exists over some degree-$n$ extension $K'/\Q$ linearly disjoint
from $L$, with component map given by $LK'/K'$, if and only
if $D\mid n$. In particular $D$ is the least degree that
works uniformly in Theorem~\ref{t:disjoint8} for this $m$.
\end{thm}
\begin{proof}
Fix any odd prime $p$. We first construct a finite list of
extensions $E/\Q_p$ of degree at most $m$ with the following
property. Every finite extension $T/\Q_p$ whose degree is not
divisible by $D$ contains a field on the list with $[T:E]$ odd.
Work inside a fixed algebraic closure of $\Q_p$. Write the
ramification index and residue degree of $T$ as
\[
             e=2^b e',\qquad f=2^c f',\qquad e',f'\text{ odd}.
\]
The maximal unramified subextension has degree $f$ and is cyclic,
so it contains the unramified field $E_0$ of degree $2^c$.
Denote the residue fields by $k_T,k_{E_0}$ and put
$Q=|k_{E_0}|$. The subgroup $k_{E_0}^{\times}$ of $k_T^\times$
has odd index
\[
              \frac{Q^{f'}-1}{Q-1}=\sum_{j=0}^{f'-1}Q^j
\]
because $Q$ and $f'$ are odd. It therefore surjects onto
$k_T^\times/(k_T^\times)^{2^b}$. Indeed the index of its image
divides this odd index and is also a power of two.

Choose a uniformizer $\lambda$ of $T$. The element
$u=\lambda^e/p$ is a unit. By the surjectivity just proved
there is a unit $v$ of $E_0$ such that $X^{2^b}-u/v$ has a
root in the residue field. The residue root is simple
since $p$ is odd, so Hensel's lemma gives a unit $w$ of $T$
with $w^{2^b}=u/v$. Put $\alpha=\lambda^{e'}/w$. Then
\[
                  \alpha^{2^b}=pv,\qquad E=E_0(\alpha)\subset T .
\]
As $p$ is a uniformizer in $E_0$, the polynomial $X^{2^b}-pv$
is Eisenstein. Consequently $[E:\Q_p]=2^{b+c}$ and
$[T:E]=e'f'$ is odd. This also works when wild ramification
occurs in $T/\Q_p$.

If $D\nmid[T:\Q_p]$, we have $2^{b+c}\le D/2\le m$.
There are only finitely many such pairs $(b,c)$ and a unique
unramified field $E_0$ for each $c$. The quotient
$\mathcal O_{E_0}^\times/(\mathcal O_{E_0}^\times)^{2^b}$
is finite since the residue field is finite and the map
$x\mapsto x^{2^b}$ is surjective on principal units by Hensel's
lemma. Replacing $v$ by $v t^{2^b}$ for a unit $t$ of
$E_0$ replaces the roots by their multiples by $t$, leaving
the fields they generate unchanged. Taking all roots for
one representative of each class thus gives the finite list.

For each such $E$ take a number field $P_E$ of degree $[E:\Q_p]$
with completion $E$ at $p$. One can approximate the minimal
polynomial of a primitive element by a monic rational polynomial
of the same degree. A root in $E$ sufficiently close to the
chosen element exists by Hensel lifting, and it generates $E$
by Krasner's lemma \cite[Proposition~7.60]{ANTForms8}. The
approximating polynomial is then irreducible already locally,
as required. On $P_E$ choose a Brauer class of invariant $1/2$
at the place above $p$ and at one further finite place, and
zero elsewhere. The existence and order two of this class
follow from the Albert--Brauer--Hasse--Noether exact sequence
\cite[Theorem~VIII.4.2]{CFTForms8}. By Kummer theory its sign cocycle
factors through some finite Galois extension of $P_E$, since
continuous cochains with values in a finite discrete group
factor through a finite quotient.

Take a common finite Galois extension $L/\Q$ containing all
these fields and their chosen finite extensions. Include also
a field of degree $m$, for instance one defined by an Eisenstein
polynomial, in this normal closure. Put $F=\operatorname{Gal}(L/\Q)$.
Use as positions the disjoint union of the embedding sets of
all the $P_E$ and this extra field. The largest orbit has size
$m$. For each orbit attached to $P_E$ inflate its chosen finite
sign class to $\operatorname{Gal}(L/P_E)$ and take the zero
class on the extra orbit. The finite-group Shapiro isomorphism
assembles these into a single class in $H^2(F,N)$, whose
stabilizer obstructions are exactly those specified above.

Suppose $K'/\Q$ is linearly disjoint from $L$ and has degree
$n$ with $D\nmid n$. Since
\[
                  n=\sum_{w\mid p}[K'_w:\Q_p],
\]
some completion $T=K'_w$ has degree not divisible by $D$.
Choose a field $E\subset T$ on the list with $[T:E]$ odd.
The compositum $K'P_E$ has a completion
equal to $T$ over $E$. Indeed $K'\otimes_\Q P_E$ is a field by
disjointness and the two chosen embeddings into $T$ give a
homomorphism from it with dense image, since the image of $K'$
is already dense. The local invariant of the restricted class
is $[T:E]/2$ modulo one, which is nonzero. Thus the local test
fails at this position. The converse of Theorem~\ref{t:realforms8}
excludes a realization over $K'$. Conversely every positive
multiple of $D$ occurs by Theorem~\ref{t:disjoint8} applied to
the same marked extension and the same $L$.
\end{proof}

\subsection{Elementary abelian components}
We keep one position, write $H=\operatorname{GSp}_{2d}$ and
take $F=(\Z/2)^n$. The extension $\widetilde F$ of $F$ by
$N=\{1,z\}$ is central. For $x\in F$ choose any lift $\tilde x$
and define $q_0(x)\in\mathbb F_2$ by $\tilde x^2=z^{q_0(x)}$.
Here $q_0$ is a quadratic form and is unrelated to the component
map $q$. Indeed the commutators lie in the central kernel, so
they are bilinear in the quotient and the commutator of lifts
of $x,y$ is $z^{B(x,y)}$ for
\[
       B(x,y)=q_0(x+y)+q_0(x)+q_0(y).
\]
Conversely all such forms occur and determine the marked extension.
In an ordered basis choose a triangular bilinear form $b$ with
$b(x,x)=q_0(x)$ by placing the linear coefficients on the diagonal
and the mixed coefficients above it. The factor set $z^{b(x,y)}$
gives the required group. Squares and pairwise commutators of the
chosen lifts determine the product of words in ordered form,
which proves uniqueness.

The algebra obtained by imposing $z=-1$ in the group algebra of
$\widetilde F$ is a special quasi-Clifford algebra. Its tensor
decomposition, simple factors and irreducible dimensions are
classical. See Gastineau-Hills \cite[Theorems~2.7 and~3.7,
Corollary~3.8]{GHForms8} and the description by quadratic forms
in Cuypers \cite[Proposition~5.3 and Table~1]{CuypForms8}.
For the Arf invariant in twisted group algebras see Elduque and
Rodrigo-Escudero \cite{ERForms8}. For the central characters in
faithful representations of $p$-groups compare Bardestani,
Mallahi-Karai and Salmasian \cite[Lemmas~3.4--3.5]{BMSForms8}.

We give the algebra calculation to explain how it enters two
different optimizations. Splitting the algebraic extension allows
algebraically closed coefficients and imposes no projective faithfulness on
the operators correcting the section. Realizing a component
field by multiplicity spaces over $\Q$ imposes both rationality
and projective faithfulness.

\begin{thm}[Splitting and rational multiplicity]\label{t:quadsign8}
Put $\rk B=2a$, $R=\ker B$, $r=\dim_{\mathbb F_2}R=n-2a$.
If $q_0|_R=0$, let $\epsilon$ be the Arf invariant of the
induced nonsingular form on $F/R$, with $\epsilon=0$ for the
zero space. Then
\[
 \sum_{x\in F}(-1)^{q_0(x)}
   =\begin{cases}
      (-1)^\epsilon 2^{a+r}& q_0|_R=0,\\
      0& q_0|_R\ne0 .
     \end{cases}
\]
The underlying extension $J\to F$ has an algebraic group section
over algebraically closed coefficients of characteristic zero
if and only if $2^a$ divides $2d$. Here the section may have
nontrivial multiplier.

The least positive dimension of a rational representation of $\widetilde F$
in which $z$ acts by $-1$ and the induced projective action of
$F$ is faithful equals
\begin{equation}\label{eq:signmin8}
        m_{\min}=
        \begin{cases}
         (r+1)2^{a+\epsilon}& q_0|_R=0,\\
         r\,2^{a+1}&q_0|_R\ne0.
        \end{cases}
\end{equation}
It is the least multiplicity for a realization under the
one-position model hypotheses whenever the prescribed quotient
lifts. In particular the least dimension there is $d m_{\min}$.
When only the ground number field is fixed such a realization
always exists.
\end{thm}
\begin{proof}
Choose a complement of $R$ in $F$. Its alternating form is
nondegenerate, so successively choosing pairs of pairing one and
passing to their orthogonal complements gives $a$ symplectic pairs
$e_j,f_j$. The quadratic form is the sum of its restrictions
to the resulting planes and to $R$, since all cross pairings
vanish. On a plane the sum of signs over the four vectors is
$2(-1)^{q_0(e_j)q_0(f_j)}$ by substitution. On $R$ the sum is
$2^r$ for the zero form and zero otherwise, by cancellation under
translation by an element with value one. Multiplying the sums
proves the displayed formula, with the usual Arf invariant
$\sum_j q_0(e_j)q_0(f_j)$ in $\mathbb F_2$ in the first case.

In a representation with $z$ acting by $-1$, the lifts of each
pair anticommute, their squares being the prescribed signs, and
different pairs commute. Over an algebraically closed field
rescale each generator by a square root of its prescribed sign
to obtain square-one generators. Their algebra on one pair
is $M_2$ via
\[
      X=\begin{pmatrix}1&0\\0&-1\end{pmatrix},
      \qquad Y=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Indeed $1,X,Y,XY$ span by the relations and are linearly
independent in this model. The commuting pairs therefore give
$M_{2^a}$ by tensor product, and every such representation has
dimension divisible by $2^a$.

Since there is only one position, $\widetilde F$ commutes with
$H$ in \eqref{eq:signmodel8}. A section is equivalent to a
homomorphism $U:\widetilde F\to\operatorname{GSp}_{2d}$ with
$U(z)=-1$. Given the latter, send $x$ to $[U(\tilde x),\tilde x]$.
Conversely express a section at the image of $s$ uniquely as
$[U(s),s]$. Multiplication and the value at the identity give
the required properties. Divisibility follows. To see sufficiency
when $a>0$, use the indicated tensor product of $a$ planes with
the generators multiplied by square roots of their prescribed
signs. Let radical generators act by scalar square roots.
Use an alternating form on the first plane and the standard
symmetric forms on all the others, taking their tensor product.
Both $X$ and $Y$ preserve either form up to scalar on their plane.
Thus all generators preserve the resulting alternating form up
to scalar. Repeat the representation and the form in identical
direct summands to reach $2d$. For $a=0$ send all generators to
scalar square roots on a symplectic space of the required size.
These representations give algebraic sections since $F$ is a
finite constant group.

For the rational calculation first use just the $a$ pairs.
When at least one generator of the pair squares to $1$, one
can use $X$ for this generator and $Y$ or $XY$ for the other
according to its square. The algebra is $M_2(\Q)$. If both
squares are negative the pair algebra is Hamilton's quaternion
algebra $\mathbb H_\Q$, a division algebra since its norm is a
sum of four rational squares. These are the full pair algebras
by the same ordered basis argument. Tensoring two quaternion
factors gives $M_4(\Q)$ by the action $u\otimes v:x\mapsto
u x\bar v$ on $\mathbb H_\Q$. To verify the isomorphism,
extend to $\Q(\sqrt{-1})$, where the two generators are modeled
by $\sqrt{-1}X,\sqrt{-1}Y$. Left and right multiplication by
matrix units span the endomorphisms of the matrix space, and
conjugation is a bijective anti-automorphism. Thus the action
is an isomorphism after field extension and hence over $\Q$.

Suppose first $q_0|_R=0$. The pair algebra is $M_{2^a}(\Q)$ if
$\epsilon=0$ and $M_{2^{a-1}}(\mathbb H_\Q)$ otherwise. The
least nonzero rational module dimension is $2^{a+\epsilon}$.
In fact the diagonal matrix units split any module into equal
parts, each a vector space over the underlying division algebra,
and the natural column attains the bound. Choose commuting
involutive lifts of a basis of $R$. They decompose every rational
module into sign eigenspaces, each preserved by the pair algebra.
A lift outside $R$ anticommutes with some generator and cannot
act by a scalar. On $R$, projective faithfulness means that the
differences of occurring characters from one fixed occurring
character span $R^*$. Otherwise a nonzero element annihilating
all differences acts by a common scalar, and conversely.
At least $r+1$ nonzero eigenspaces are necessary. The trivial
character and a basis, each on one minimal column module, suffice.

If $q_0|_R\ne0$, choose a basis of $R_0=\ker(q_0|_R)$ and an
extra generator in $R$ of value one. Its lift squares to $-1$
on every module, so on each sign eigenspace for $R_0$ it makes
the rational space a vector space over $\Q(\sqrt{-1})$.
The commuting pair algebra now splits over that field and
requires dimension at least $2^a$ there. No element of
$R\setminus R_0$ acts as a rational scalar since its lift
squares to $-1$. Thus only the differences of characters on
$R_0$ need to span. Exactly $r$ eigenspaces suffice by the
same construction, of rational dimension $2^{a+1}$ each.
A rational matrix scalar after extension of coefficients
was already scalar over $\Q$, so this also checks geometric
projective faithfulness.

Finally replace the regular module in Theorem~\ref{t:realforms8}
by a minimal rational module in \eqref{eq:signmin8}. A positive
rational symmetric form invariant under the finite group is
obtained by averaging the dot product. It gives the needed
multiplicity polarization up to isogeny. Indeed a positive
rational symmetric matrix is a sum of rational row squares
by diagonalization over $\Q$ and writing a positive rational
$u/v$ as $uv$ copies of $(1/v)^2$. Clearing denominators
realizes the form by pullback of a product polarization under
a map with finite kernel. The twist is effective by
Lemma~12.1~\cite{series5}. The same coset calculation works
because the projective action is faithful.

For the reverse bound, use the lifted Galois operators on the
rational multiplicity space in the converse of
Theorem~\ref{t:realforms8}. Their image in $\widetilde F$ maps
onto $F$. Adjoining the central sign therefore gives the whole
$\widetilde F$, still by rational matrices. Its central sign
acts by $-1$ and any scalar multiplicity operator lies in $H$,
so the projective action is faithful. The proved minimum applies.
The last existence assertion follows from Corollary~\ref{c:freeforms8}
since $F$ is solvable.
\end{proof}

In Example~12.4~\cite{series5} one has $a=2$, $r=0$ and
$\epsilon=0$. Thus multiplicity four is optimal under the model
hypotheses, and the obstruction to a section already holds
without requiring the section to preserve the multiplier.
Changing $q_0$ to have Arf invariant one doubles the minimum
rational multiplicity but leaves the geometric splitting test
unchanged. These dimensions concern a fixed extension with
its sign data. The minimum for the abstract component group
alone can be smaller.

\begin{proof}[Proof of Theorem~\ref{AO}]
Apply Corollary~\ref{c:freeforms8} when the component field
can vary. With the component map specified,
Theorem~\ref{t:realforms8} gives the obstruction and
Theorem~\ref{t:disjoint8} computes it locally. The examples
of Theorem~\ref{t:orbitsharp8} attain the uniform degree.
\end{proof}

\section{One finite extension for integral Tate classes on all products}\label{s:uniformI8}
There is a distinction between controlling components of rational
monodromy and controlling the action on integral classes. We give a
uniform reduction which works even in the presence of torsion.
It will lead to a single rational surface over the ground field
which works for every product of the given letters and every prime.
No semisimplicity or algebraicity hypothesis enters its construction.

Let $X_1,\ldots,X_s$ be smooth projective geometrically connected
varieties over a number field $K\subset\C$. A word $Y$ denotes any
finite product of the $X_i$, with repetitions allowed. Write
$\Gamma_F=\operatorname{Gal}(\bar K/F)$ for any intermediate
number field $F$. For a prime $\ell$ set $R=\Z_\ell$ and
\[
 M^j_\ell(Y)=H^{2j}_{\mathrm{\acute et}}(Y_{\bar K},R(j)),\qquad
 T^j_\ell(Y)=\bigcup_{[F:K]<\infty}M^j_\ell(Y)^{\Gamma_F}.
\]
We keep the torsion in $M^j_\ell$. Every torsion element lies in
$T^j_\ell$ by finiteness and continuity. A cycle with a given fixed
class may require a further extension to be defined. This difference
will be important at primes dividing a field degree.

For rational cohomology, the connectedness field and its independence
of $\ell$ belong to the classical theory of Serre and Larsen--Pink
\cite{LPInt8}. We give a direct congruence argument for use with
integral products. For a different uniformity question, bounding
obstructions in one-dimensional families under variational hypotheses,
see Cadoret and Pirutka \cite{CPInt8}. Here the letters are fixed
and the length is arbitrary. We give no assertion of finiteness for
the integral cokernel.

\subsection{A congruence for complexes}
For a bounded complex $C$ of finite free $R$-modules, write
$C_a=C\otimes_R^{\mathbf L}R/\ell^a$. The next lemma explains why
we use every exponent up to the maximal torsion exponent of a
letter. Knowing the action only on integral cohomology groups
can miss maps between consecutive degrees.

\begin{lem}[Congruence on a perfect complex]\label{l:complexI8}
Suppose multiplication by $\ell^e$, $e\ge1$, kills the torsion
of every $H^i(C)$. Let $v$ be an endomorphism in the derived
category of $R$-modules. If
\[
        H^i(v_a)=0\quad\text{for all }i,\quad 1\le a\le e ,
\]
then $v\in\ell^e\operatorname{End}_{D(R)}(C)$. For a list of such
complexes $C_i$ and endomorphisms $g_i$ satisfying the hypothesis
with $v_i=g_i-1$, the product action on every derived tensor word
reduces to the identity in the derived category modulo $\ell^e$.
\end{lem}
\begin{proof}
Over the discrete valuation ring $R$, decompose $C$ in the derived
category as a finite sum of shifts of $R$ and $R/\ell^b$,
$1\le b\le e$. Diagonalize the first nonzero differential by
elementary divisors. Each nonzero entry on the diagonal splits off
a two-term complex because the next differential vanishes on its
target basis vector by torsion-freeness. The kernel in the first
degree splits off as free summands. Repeat in the remaining degrees,
discarding unit entries which give contractible complexes. We do
not assume equivariance of the chosen splittings.

Consider a matrix entry of $v$ between summands, composing with
their inclusion and projection. Its action after reduction is zero
on cohomology by functoriality. As cyclic modules have free resolutions
of length at most one, the entry is either an ordinary map between
modules in the same degree or an $\operatorname{Ext}^1_R(M,N)$
class from degree $i$ to degree $i-1$, or zero. For an ordinary
map reduction at $e$ tests $M/\ell^e M\to N/\ell^e N$.
If $N$ is torsion this tests the entire map. If $N$ is free, the
source is free or the map is zero. In either case the map is
divisible by $\ell^e$.

For extension entries only $M=R/\ell^b$ needs consideration.
Represent $M$ by $R\xrightarrow{\ell^b}R$ in degrees $i-1,i$.
An extension class is an element $n$ of $N/\ell^bN$. After
reduction at $a=b$ the source has zero differential and its
degree $i-1$ generator maps precisely to $n$ in $N/\ell^bN$.
Indeed lift a representative of $n$ to the top term of a free
resolution of $N$ ending in degree $i-1$ and send the first
basis vector of the source there. A change of lift or a homotopy
changes the image by a boundary or by a multiple of $\ell^b$.
The vanishing hypothesis therefore kills every extension entry.
This proves divisibility in the endomorphism group.

Finally, each $g_i$ becomes the identity after derived change of
coefficients to $R/\ell^e$, since $\ell^e$ acts as zero there.
Derived change of coefficients commutes with tensor products of
perfect complexes, as is seen on free representatives. Tensoring
the identities proves the last claim in every length.
\end{proof}

\subsection{A field independent of the length and the prime}
Let $e_\ell\ge0$ be minimal such that $\ell^{e_\ell}$ kills the
$\ell$-primary torsion of integral singular cohomology of all
letters. Only finitely many $e_\ell$ are positive by finite
triangulation. Artin's comparison gives these exponents also
in \'etale cohomology \cite{MilneInt8}. Let $L/K$ be the finite
Galois extension cut out by the following finite actions together.
\begin{enumerate}
\item Reduce modulo $3$ all torsion-free $3$-adic cohomology
quotients of the letters, including also $\Z_3(1)$ in the list.
\item For every $\ell$ with $e_\ell>0$ take the actions on all
$H^i_{\mathrm{\acute et}}(X_{j,\bar K},\Z/\ell^a)$ for
$1\le a\le e_\ell$, and on the $\ell^{e_\ell}$th roots of unity.
\end{enumerate}

\begin{thm}[Uniform potential invariants, including torsion]\label{t:fieldI8}
For all words $Y$, primes $\ell$, integers $j$ and number fields
$K\subset E\subset\bar K$, one has
\[
 T^j_\ell(Y)=M^j_\ell(Y)^{\Gamma_L},\qquad
 M^j_\ell(Y)^{\Gamma_E}=M^j_\ell(Y)^{\Gamma_{E\cap L}}.
\]
The same field works on the torsion-free quotient and after
tensoring with $\Q_\ell$.
\end{thm}
\begin{proof}
A matrix $g$ equal to the identity modulo $3$ on a free $\Z_3$-lattice
has eigenvalues $1+3\beta$ with $\beta$ integral over $\Z_3$, by
applying the characteristic equation to $(g-1)/3$. The group
generated by these eigenvalues is torsion-free. All its elements
have the same congruence. If $v_3(x)\ge1$ and $x\ne0$, raising
$1+x$ to a power prime to $3$ keeps the valuation of its difference
from $1$, and cubing increases it by precisely one. Both assertions
follow by the binomial expansion and the unique term of least
valuation. No positive power gives $1$.

Take a good place of $L$ away from $3$ and $\ell$, with the
same Frobenius convention at both primes. By smooth proper base
change and independence of the characteristic polynomials in each
degree \cite{DelW,LPInt8}, the lists of eigenvalues, including
the cyclotomic character, agree as algebraic numbers up to choices
of embeddings. In a common splitting field each list consists of
all roots with their multiplicities. Its generated group thus has
no nonidentity torsion by the calculation at $3$. By rational
K\"unneth every eigenvalue in $M^j_\ell(Y)\otimes\Q_\ell$ lies in
that group.

Let a rational class be fixed over a finite extension of $L$.
Some positive power of the chosen Frobenius fixes the class.
On the span of its orbit Frobenius has finite order, hence is
diagonalizable in characteristic zero. Its eigenvalues are
roots of unity and consequently all equal $1$. Thus Frobenius
fixes the class. This applies to every conjugate at every such
place. Chebotarev density \cite{ChebRes} and continuity prove
that $\Gamma_L$ fixes it. This proves rational uniformity without
assuming semisimplicity of the entire cohomology.

For integral coefficients put $C_i=R\Gamma(X_{i,\bar K},\Z_\ell)$.
These are perfect over $R$. Indeed their underlying complexes
are identified by comparison with those of finite cellular
cochains tensored with $R$, first with finite coefficients and
then by derived inverse limit. We work with each automorphism
individually in $D(R)$, without making any equivariant cellular
choices. Reduction to $R/\ell^a$ recovers finite-coefficient
cohomology by the coefficient triangle.

The external product from the derived tensor word of the $C_i$
to the cochain complex of $Y$ is an isomorphism, natural for
Galois action. Indeed modulo $\ell$ it is the finite-coefficient
K\"unneth isomorphism \cite[Lemma~59.97.2(2)]{KunInt8}.
Its perfect cone thus vanishes by Nakayama, by applying the
coefficient sequence to its highest nonzero cohomology group.
For every length the torsion of $M^j_\ell(Y)$ is killed by
$\ell^{e_\ell}$. To check this, use the free and cyclic
decomposition of the preceding lemma. Tensoring two torsion
summands of exponents $a,b$ gives the complex with differential
$\ell^a$ on $R/\ell^b$ in two consecutive degrees. Both cohomology
groups have exponent bounded by $\min(a,b)$ and split in the derived
category by the same decomposition. Tensoring with a free summand
only shifts the degree. Induction gives the claim, including the
case $e_\ell=0$.

Now take $x\in T^j_\ell(Y)$ and $g\in\Gamma_L$. By the rational
argument $gx-x$ is torsion. If $e=e_\ell>0$, apply
Lemma~\ref{l:complexI8} to $g-1$ on the letters. The Tate twist
is also trivial modulo $\ell^e$ by construction. Hence $gx-x$
vanishes after reduction and belongs to $\ell^e M^j_\ell(Y)$ by
the coefficient sequence. This submodule intersects the torsion
trivially since $\ell^e$ kills the torsion and the quotient is
free. Thus $gx=x$, also true if $e=0$. This proves the first
equality. The second follows because $\Gamma_E$ and
$\Gamma_{E\cap L}$ have the same image in $\operatorname{Gal}(L/K)$
by Galois correspondence. The argument over the torsion-free
quotient only needs the rational calculation.
\end{proof}

\section{A rational surface testing all finite ground fields}\label{s:surfaceI8}
Write $G=\operatorname{Gal}(L/K)$, with $L$ as in
Theorem~\ref{t:fieldI8}. For a word $Y$ and a finite extension
$E/K$, measure failure of integral surjectivity by
\[
 D^j_\ell(Y,E)=
 \frac{M^j_\ell(Y)^{\Gamma_E}}
 {\operatorname{cl}(\mathrm{CH}^j(Y_E)\otimes\Z_\ell)} .
\]
The denominator consists of classes of cycles defined over $E$.
Use zero for degrees outside the range. The module is finitely
generated over $\Z_\ell$ and may have positive rank. For an
$R$-module $M$ write $b(M)$ for the least $a\ge0$ such that
$\ell^a M=0$, with value $\infty$ if there is no such $a$.

\subsection{Reduction to prime-power subgroups}
For each prime $\ell$ let $\mathcal P_\ell$ contain one
representative per conjugacy class of $\ell$-subgroups of $G$,
including the identity subgroup. All subgroups of prime-power
order matter in this reduction, since the group attached to an
intermediate field may be smaller than $G$.

\begin{prop}[Exact worst exponent]\label{p:transferI8}
For any $Y,j,\ell$ one has
\[
 \sup_{[E:K]<\infty} b(D^j_\ell(Y,E))
     =\max_{P\in\mathcal P_\ell} b(D^j_\ell(Y,L^P)).
\]
In fact each module on the left is a quotient of a direct
summand of a module on the right.
\end{prop}
\begin{proof}
Put $D=E\cap L$ and $H=\operatorname{Gal}(L/D)$. By
Theorem~\ref{t:fieldI8} restriction from $D$ to $E$ leaves the
numerator unchanged. Its denominator can only increase, giving a
surjection on cokernels. Take a Sylow $\ell$-subgroup $P$ of $H$.
Restriction from $D$ to $L^P$ gives a split injection of cokernels.
Indeed corestriction on geometric invariants sums the translates over
the embeddings over $D$. It preserves algebraic classes by finite
pushforward, by decomposing the field extension over $\bar K$ into
its geometric points. Its composite with restriction is multiplication
by $[H:P]$, which is a unit of $\Z_\ell$. Dividing corestriction by
that unit proves the splitting. Conjugate choices of $P$ give
isomorphic cokernels by transport of cycles. The reverse inequality
holds because every $L^P$ is one of the fields on the left.
\end{proof}

\subsection{Encoding the test fields without changing Hodge surjectivity}
Let $\mathcal P$ be the union of the $\mathcal P_\ell$ with
duplicates removed. This is finite, since at primes not dividing
$|G|$ only the identity occurs. For each $P\in\mathcal P$ choose
a closed point of $\mathbb P^2_K$ with residue field $L^P$.
Use a primitive element for the first affine coordinate and distinct
rational second coordinates. Let $S$ be the blowup of the plane at
these disjoint points. This is a smooth projective $K$-rational
surface. The action on the exceptional divisors is the permutation
action on the embeddings of each test field.

\begin{thm}[A uniform test over the base field]\label{t:surfaceI8}
For every word $Y$ and every $\ell,r$ there is an integral
decomposition
\[
 D^r_\ell(Y\times S,K)\simeq
 \bigoplus_{i=0}^2 D^{r-i}_\ell(Y,K)
 \ \oplus\!
 \bigoplus_{P\in\mathcal P}D^{r-1}_\ell(Y,L^P).
\]
In particular, for each $Y,\ell$, surjectivity in all codimensions
on $Y\times S$ over $K$ is equivalent to surjectivity in all
codimensions on $Y$ over every finite extension of $K$. More precisely,
\[
 \max_r b(D^r_\ell(Y\times S,K))
       =\sup_{[E:K]<\infty}\max_j b(D^j_\ell(Y,E)).
\]
After passage to $\C$, the integral Hodge conjecture for $Y\times S$
is equivalent to that for $Y$. The same equivalences of surjectivity
hold with rational coefficients.
\end{thm}
\begin{proof}
Write $\pi:Y\times S\to Y\times\mathbb P^2$ and denote the
exceptional inclusions by $i_P$ with projections $p_P$ to
$Y_{L^P}$. This is the blowup along the disjoint union of the
$Y_{L^P}$ by flat base change. In Chow groups the maps from
the plane part are pullback times the three powers $1,h,h^2$
of the plane hyperplane class, followed by $\pi^*$. The maps
from the other parts are $i_{P,*}p_P^*$, increasing codimension
by one. These give the integral projective bundle and blowup
decompositions \cite[Chapters~3 and~6]{FultonFive}.

Here are the inverse and generation arguments. Pushforward by
$\pi$ kills the exceptional terms because $p_{P,*}p_P^*=0$ and
recovers the whole plane part. Pairing it with $h^{2-i}$ and
pushing along the plane recovers the coefficient at $h^i$.
The row $-p_{P,*}i_P^*$ kills the plane part by the same
projective bundle calculation and is zero on the other exceptional
terms by disjointness. It inverts its own column since the normal
bundle is $\mathcal O(-1)$ and the positive hyperplane on the
exceptional line has degree one. For generation, subtract the
pullback of the pushforward. The difference is supported on the
exceptional divisors by localization. Their projective bundle
formula also gives terms with one exceptional hyperplane. Such a
term pushed into the blowup is the pullback of the corresponding
class pushed from the center, by excess intersection. Indeed the
rank-one excess bundle is the quotient of the trivial rank-two
normal bundle pulled back from the point by $\mathcal O(-1)$.
Its first Chern class is the positive hyperplane. Thus these terms
are already in the plane part.

The geometric cohomology decomposition uses the same algebraic maps.
Over $\C$ the blowup of a point on a surface replaces a ball by a
disk bundle over $\mathbb P^1$ with boundary $S^3$.
In degrees one and two the Mayer--Vietoris sequence leaves degree
one unchanged and adds a free generator in degree two by restriction
to the new sphere. Its exceptional class restricts to minus the
positive generator. Degree zero is unchanged by connectedness,
degree four by the degree-one map, and degree three is zero here
by duality and simple connectedness. The latter follows by van Kampen
since all the balls, boundaries and disk bundles are simply connected
and the plane is simply connected. Repeating gives the integral
basis $1,h,h^2$ and all geometric exceptional classes. The cohomology
is free, so the product with $Y$ has no additional K\"unneth torsion
terms contributed by the surface. This keeps torsion on $Y$.

Comparison transports the calculation to geometric \'etale cohomology.
All maps use cycle classes, so Galois permutes precisely the exceptional
generators over the embeddings of each $L^P$. The invariants of such
a tuple are identified by evaluation at the chosen embedding with the
$\Gamma_{L^P}$-invariants of $M^{r-1}_\ell(Y)$. Conversely a class
fixed by that subgroup defines the tuple of all its translates.
Under this identification the cycle image of the column from the
center is exactly the image over $L^P$, since the center itself
is $Y_{L^P}$ and the base changed cycle is the tuple of conjugates.
All inverses used above are integral and respect cycle classes.
Taking cokernels gives the asserted decomposition.

Each displayed summand comes from a finite field extension, and the
exceptional ones include every field in Proposition~\ref{p:transferI8}.
Taking the maximum over degrees proves the exponent identity, including
infinite values. Vanishing is equivalent to exponent zero. Over
$\C$ all exceptional points are split. All the surface basis
elements are algebraic of type $(i,i)$ in degree $2i$, and the
inverse rows preserve the corresponding Hodge conditions with the
indicated degree shifts. Consequently the cokernel for integral
Hodge classes, including torsion, is the sum of the three plane
terms and $ \sum_{P\in\mathcal P}[G:P]$ copies in shifted degree
one. This proves the Hodge assertion. Rationalizing preserves the
splittings. For \'etale invariants it commutes with taking fixed
vectors here because one can clear denominators and then kill the
finite torsion in the lattice, uniformly for all group elements.
\end{proof}

When every letter has torsion-free integral cohomology, the first
part of the construction of $L$ suffices. If $\ell\nmid |G|$,
only the trivial subgroup is needed at that prime. With rational
coefficients the single closed point with residue field $L$ suffices
at every prime by the same transfer calculation. In particular,
a finite bound on word length for rational potential classes, as
studied in \cite{Series09}, and a reduction in the number of ground
fields are logically different. The surface construction does not
bound the word length in the integral problem.

\begin{proof}[Proof of Theorem~\ref{AP}]
The field in Theorem~\ref{t:fieldI8} is independent of the
length, prime and twist. Use its subgroup fields as the centers
in Theorem~\ref{t:surfaceI8}. Proposition~\ref{p:transferI8}
allows the same finite set of centers for every prime, giving
both equivalences.
\end{proof}

\section{Symplectic blocks in the presence of K3 surfaces}\label{s:k3bridge8}

A common Lie ideal need not represent a new cycle problem. In low
orthogonal ranks one can first replace part of a surface by a
cohomological summand of an abelian variety. The replacement must
preserve both the degree and the allowed number of occurrences of
the remaining surfaces. This observation connects the separation
argument of Theorem~\ref{t:separateT8} with the work of Pineda
Montoya on real multiplication and on supports
\cite{Series08,Series11}. We use the rank-five argument of
\cite[Corollary~9.9]{Series11}, including its rational quadratic
form, and give the joint argument also for the smaller spin groups.
Related uses of spin representations and Goursat's lemma appear
in \cite{Spin36B8,Spin200B8}. The results below concern realizations
with algebraic maps. They do not assert equalities of Chow projectors.

For a smooth projective complex variety write $\mathrm{HC}$ for
surjectivity of the rational cycle maps onto rational Hodge classes
in every codimension and $\mathrm{GHC}$ for equality of geometric
and Hodge coniveau in every degree and step. For varieties over a
number field $K\subset\C$, $\mathrm{TC}_\ell$ means surjectivity
with $\Q_\ell$ coefficients onto Galois invariants in every twisted
even degree over every finite extension. Equivalently one asks for
algebraicity over $\bar K$ of the fixed spaces of connected
monodromy. Indeed a finite-index subgroup has closure containing
the identity component, by taking finitely many translates, and the
preimage of the component is open. A finite sum of cycle classes is
defined over a finite extension. For a class invariant over a
specified intermediate field take the trace from a common finite
Galois extension divided by its degree. This also explains why
passing to a larger field of definition at intermediate stages
does not change the assertion.

Write $T(S)$ for the orthogonal complement of rational divisor
classes in $H^2(S)$ and $F(S)$ for its Hodge endomorphism field.
For a finite product $Y$ of projective K3 surfaces consider the
following two choices. Positions in a product are counted with
multiplicity.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All $h_a$ of \eqref{eq:SpT8} for $X$ in Betti realization
are at least two. Delete from $Y$ every position with $\dim T=5$.
\item Allow all $h_a\ge1$. Assume $Y$ has no position with
$\dim T=4$ and $F$ imaginary quadratic. Delete every position
with $\dim T\in\{3,4,5\}$ and $F=\Q$.
\end{enumerate}
Call the remaining product $Y_0$. The empty product is a point.
We allow the abelian factor $X$ also to be a point, with empty
list of blocks.

\begin{thm}[Transfer with a fixed product of surfaces]\label{t:k3bridge8}
Let $X$ satisfy \eqref{eq:SpT8} in Betti realization and let $B$
be any abelian variety, possibly a point. Under either choice above,
\[
 \mathcal P(X\times B\times Y)
 \quad\Longleftrightarrow\quad \mathcal P(B\times Y_0)
 \quad\Longleftrightarrow\quad \mathcal P(B\times Y)
\]
for $\mathcal P=\mathrm{HC},\mathrm{GHC}$. Over number fields the
same holds for $\mathcal P=\mathrm{TC}_\ell$ at every prime if the
Mumford--Tate conjecture holds for $X$. No Mumford--Tate hypothesis
on $B$ is needed.
\end{thm}

We give the replacement first. The intermediate abelian varieties
can be large. Their multiplicity spaces are important, since the
individual complex spin representations need not be rational.

\begin{lem}[The small spin representations]\label{l:spinbridge8}
For every deleted surface $S$, $T(S)$ is an algebraic retract in
degree two of $C^2$ for an abelian variety $C$ satisfying
\eqref{eq:SpT8} in Betti realization. The lists of $h_a$ for ranks
three, four and five are respectively $(1)$, $(1,1)$ and $(2)$.
Over a number field the construction exists after finite extension
and $C$ satisfies the Mumford--Tate conjecture.
\end{lem}
\begin{proof}
By polarizability and the single $(2,0)$ line, a decomposition of
$T$ would contain a nonzero summand of type $(1,1)$, contrary to
Lefschetz's theorem. Thus the action of $F$ on the $(2,0)$ line is
injective, since nonzero endomorphisms are invertible. In particular
$F$ is a number field of degree dividing $\dim T$. In ranks three
and five the involution induced by adjunction must be trivial by
odd degree. The lines of types $(2,0)$ and $(0,2)$ pair perfectly,
so their $F$-characters coincide. An $F$-line would have distinct
one-dimensional eigenspaces indexed by the embeddings. Primality
of the rank therefore forces $F=\Q$. In rank four this equality
is imposed in the deletion rule. Zarhin's theorem
\cite[Theorem~2.2.1]{ZarB8} gives $\operatorname{Hg}(T)=\mathrm{SO}(T)$.

Let $U$ be a rational hyperbolic plane with isotropic basis $e,f$
and $(e,f)=1$. In ranks three and four diagonalize, reserving one
negative line. Each remaining entry $a$ is represented in its own
copy of $U$ by $e+(a/2)f$. In rank five the signature is $(2,3)$.
Meyer's theorem \cite[Ch.~IV, p.~43]{SerB8} supplies a rational
isotropic vector, which splits off $U$ by choosing a partner of
pairing one and subtracting half its square times the first vector.
Treat the remaining signature $(1,2)$ as before. Multiplying the
negative generator by an integer clears denominators, giving in
each case an isometric embedding
\[
                     T\hookrightarrow U^{\oplus3}\perp\langle-m\rangle,
                     \qquad m\in\Z_{>0}.
\]
Floccari's theorem \cite[Theorem~5.11(i)]{FlB8} gives the algebraic
Kuga--Satake injection into $H^2(C^2)$, where we may use the
primitive Kuga--Satake variety for a polarization on $S$. Enlarging
the Clifford space by orthogonal rational classes of type $(1,1)$
just repeats the left module on the even algebra of $T$. Indeed
even monomials in those extra vectors have coefficients in $C^+(T)$
and odd monomials have coefficients in $C^-(T)$, which is isomorphic
as a left module to $C^+(T)$ by right multiplication by a nonisotropic
vector. Isogenies and adding copies preserve the injection.

Project onto $T$ on the source by subtracting from the diagonal
the point projectors in degrees zero and four and the divisor
projector given by the inverse intersection matrix. Write $f$
for the resulting map, $D=\dim C^2$ and $L$ for cupping with an
ample class there. The image is primitive since $L^{D-1}f$ on $T$
would land in a Tate line. The Hodge--Riemann relations give a
nondegenerate restriction of the $L^{D-2}$ pairing to the image.
Thus the composite of $f$, $L^{D-2}$ and the transpose correspondence
on $T$ is a nonzero rational scalar, by adjunction and $F=\Q$.
Dividing the return correspondence by this scalar proves the
retraction, including cancellation of the degree shifts.

The lifted Hodge circle acts by left multiplication by
$\cos\theta+\sin\theta\,u_1u_2$ for an oriented orthonormal basis
of the positive period plane with the appropriate sign convention.
It belongs to $\operatorname{Spin}(T)$ and conjugation rotates
the plane through twice the angle \cite[\S6]{VGB8}. Thus the Hodge
group on $H^1(C)$ lies in this spin group and surjects onto
$\mathrm{SO}(T)$ by generation by the circle. The covering has
finite kernel, so connectedness and dimension give equality.
Over $\C$ the even Clifford algebras in these three cases are
\[
                  M_2(\C),\qquad M_2(\C)\oplus M_2(\C),
                     \qquad M_4(\C).
\]
Indeed for orthonormal generators with squares one, the products
$\sqrt{-1}\,u_j u_r$ for $j<r=\dim T$ identify the even algebra
with the Clifford algebra in dimension $r-1$. In even dimension
$2b$ the exterior and contraction operators on the exterior algebra
of a maximal isotropic space generate the matrix units, giving
$M_{2^b}$ by dimension. In dimension three the normalized central
volume element has square one and separates two copies of the
two-generator algebra. Columns are simple and inequivalent for
different matrix summands since the span of spin products contains
every even monomial. In the two-dimensional columns the determinant
is trivial by semisimplicity. In dimension four a polarization
induces a nonzero invariant pairing between two copies, nondegenerate
by irreducibility. Its transpose is proportional to it, and a
symmetric pairing would put a faithful ten-dimensional group inside
a group of dimension six. Thus the pairing is alternating.
The dimensions $3,6,10$ now give the entire products of symplectic
groups in the displayed representations. Schur's lemma gives the
symmetric multiplicity pairings and adjoining homotheties gives
\eqref{eq:SpT8}.

For the arithmetic assertion we use Deligne's construction together
with Andr\'e's isotriviality argument
\cite[\S1.7 and Lemma~5.5.1]{AndreKSB8}, as explained in
\cite[Ch.~4, Proposition~4.3 and Remark~4.4]{HuyB8}.
The isotriviality step ensures that after a finite extension the
model obtained by specialization has complex fiber isomorphic to
the primitive Kuga--Satake variety used above. This identification
allows us to keep both the spin representation and the algebraic
retraction on the same variety.
The correspondences above can be chosen over a finite extension
with the same cohomological action. Spread each cycle in the constant
product over an integral variety over $\bar K$, shrink to a smooth
base with flat fibers and specialize at a $\bar K$-point. Over $\C$
the class is locally constant on this connected base by compatibility
of cycle classes with restriction to fibers. Comparison gives the
same assertion in \'etale cohomology. All data use only finitely
many algebraic coefficients.

The connected group on $H^1(C)$ centralizes its Hodge endomorphisms,
which are abelian endomorphisms up to isogeny and become defined
over a finite extension. Over algebraically closed coefficients
these are the full matrix algebras on the multiplicities. Together
with the polarization this bounds the group by \eqref{eq:SpT8}.
Its derived group maps onto $\mathrm{SO}(T)$ by the algebraic
retraction and the K3 Mumford--Tate theorem of Tankeev and Andr\'e
as recalled in \cite[Remark~10.4]{CommelinT8}. The two derived
dimensions coincide and the multiplier has infinite cyclotomic
image. Reductivity follows from Faltings \cite{FaltingsFive}.
This proves the group equality at every prime.
\end{proof}

We now locate the remaining possible shared ideals. The circle is
essential, since Dynkin types alone would leave arbitrarily large
rational ranks.

\begin{proof}[Proof of Theorem~\ref{t:k3bridge8}]
Adjoin to $X$ two copies of the abelian variety of
Lemma~\ref{l:spinbridge8} for each deleted position. Transfer
to this product every geometric simple isogeny factor of $B$
occurring in it, with its full multiplicity. Write $A$ for the
enlarged product and $B_0$ for the rest. Complete reducibility
gives $\ch(A,B_0)=0$ over an algebraically closed field.
An isogeny induces inverse maps on cohomology by pullback and
normalized pushforward. Over number fields work after a finite
extension.

The Hodge group of $A$ is again a product of symplectic groups
over $\C$. Indeed the subdirect Lie algebra of this product is
reductive by polarization with zero center by the projections.
Each simple target receives exactly one simple ideal mapping
isomorphically to it, since images of distinct ideals commute.
Identifications between targets preserve the standard representation
by the absence of diagram automorphisms of type $C_h$, including
$C_1=A_1$. Thus one merely combines multiplicities. Extra copies
of isogeny factors introduce no new group since they are summands
of powers. In case (i) all resulting $h_a$ still exceed one.
Theorem~\ref{t:separateT8} separates these ideals from $B_0$.

Consider the joint Hodge group on $H^1(A)$ and the transcendental
structures of $Y_0$. For any position put $m=\dim_F T$. By Zarhin
\cite{ZarB8}, in the totally real case the complex derived Lie
algebra on $T$ has orthogonal factors $\mathfrak{so}_m$ indexed
by embeddings of $F$. In the CM case there are factors
$\mathfrak{sl}_m$ indexed by conjugate pairs of embeddings.
The Hodge circle is trivial on all but the factor indexed by the
$(2,0)$ line or its pair, since every other eigenspace has type
$(1,1)$. This assertion applies in particular to the adjoint
actions of the circle.

The only simple constituents isomorphic to $\mathfrak{sp}_{2h}$
arise for $m=3,4,5$ in the orthogonal case and $m=2$ in the unitary
case. Indeed $\mathfrak{so}_3$ and the two factors of
$\mathfrak{so}_4$ have type $A_1$, $\mathfrak{so}_5$ has type
$C_2$, and $\mathfrak{so}_6$ has type $A_3$. Higher orthogonal
types $B_d,D_d$ are distinct from $C_h$ in the remaining ranks.
If a simple ideal were shared, each of its Galois conjugates in
the joint Lie algebra would also project nontrivially to both
sides, by rationality. These ideals can be taken over $\overline\Q$
and conjugation is transitive on the embedding indices, even when
a given orthogonal factor splits. But on each $A$-block the circle
has both exponents $1,-1$ by weight one and the alternating form.
Its adjoint action is nontrivial on every such ideal. A shared
ideal identifies the two adjoint actions, so there can be only one
embedding index. Thus $F=\Q$ or $F$ is imaginary quadratic,
respectively. In case (i) only $\mathfrak{so}_5$ remains possible
and those positions were deleted. In case (ii) the orthogonal
positions were deleted and the unitary possibility was excluded.

Over number fields the Mumford--Tate conjecture for $A$ and for
$A$ together with $Y_0$ follows from the hypothesis on $X$,
Lemma~\ref{l:spinbridge8}, the K3 theorem and Commelin's closure
theorem for abelian motives
\cite[Theorem~10.3 and Remark~10.4]{CommelinT8}. Thus the same
separation from $Y_0$ holds on the connected arithmetic side.
For $A$ and $B_0$ apply the arithmetic part of
Theorem~\ref{t:separateT8} directly. This avoids any comparison
assumption for $B_0$.

Put $R=B_0\times Y_0$. On all three sets of generators the joint
Lie algebra is reductive, since each generator is semisimple by
polarizability, respectively by Faltings and the K3 theorem.
The unique simple ideal projecting to a specified simple factor
of $A$ kills both remaining sets by the two pairwise separations.
Hence the joint group contains the symplectic product acting on
$A$ alone. For Hodge groups this gives the direct product with
the Hodge group on $R$. In the arithmetic calculation we retain
the common Tate character.

The symplectic first fundamental theorem
\cite[Theorem~4.1]{LZB8} gives no invariants in odd degree on
$A$ and spans invariants in degree $2u$ by products of $u$ pairs.
Indeed distribute the block and multiplicity indices, pair within
each standard block and pass from tensor powers to exterior powers
by antisymmetrization. This descends over $\Q$ since invariants
and the image of the product map commute with scalar extension.
Rational pairs are divisors on powers by Lefschetz $(1,1)$, and
exterior multiplication is realized by diagonal pullback.
The same description holds over $\Q_\ell$ by comparison for $A$.
After twisting by $u$ these spaces are trivial on the connected
group since the divisors are defined over finite extensions.
In each K\"unneth summand this reduces ordinary classes on
$A\times R$ to divisor products times the corresponding classes
on $R$. In particular ordinary Hodge surjectivity holds on all
powers of $A$ by the identical argument with no residual factor.

We detail the support argument since rationality of an individual
highest weight space cannot be assumed. Write $N^c$ for classes
supported in codimension at least $c$, and $M^c$ for the largest
rational Hodge substructure with both indices at least $c$, taking
both filtrations to be the whole space for $c\le0$. A correspondence
shifting degrees by $2v$ carries $N^c$ into $N^{c+v}$. Indeed by
Deligne's rational coniveau theorem as recorded in
\cite[Theorem~2.1 and preceding discussion]{BOB8}, $N^c$ for
$c\ge0$ is a sum of pushforwards from smooth projective sources of
dimension at most the target dimension minus $c$. Composing such
a pushforward with the correspondence gives a cycle whose projection
to the new target has codimension at least $c+v$, by dimension.
For $c<0$ use the assertion at zero. The same description gives
$N^c\subseteq M^c$, and external products add support bounds.
See also the transport lemma of \cite{Series11} and the methods of
Hazama and Vial \cite{HazB8,VialB8}.

On a simple complex type in $H^j(A)$ with highest weights
$\sum_i b_{ai}\omega_i$ on the respective blocks put
\[
                L=\sum_{a,i} i b_{ai},\qquad u=(j-L)/2.
\]
The dominant circle has coordinates $(1,\ldots,1)$ on each
symplectic torus. The fundamental weight $\omega_i$ is the sum
of the first $i$ coordinates, so the extreme exponents are $L,-L$,
the latter by the longest Weyl element. Thus $u$ is the least
Hodge index, a nonnegative integer. The type occurs in
$H^L(A^L)$ by taking highest wedges of the first $i$ positive
basis vectors in $i$ separate tensor positions and tensoring these
wedges with multiplicities $b_{ai}$. For $L=0$ use a point.
Every copy in degree $j$ is consequently the image of an equivariant
complex map from this source, by complete reducibility. Such maps
are linear combinations of rational equivariant maps by scalar
extension. Each rational map has Hodge shift $(u,u)$ by the circle,
hence is algebraic by Poincar\'e duality and ordinary Hodge
surjectivity on powers of $A$. Consequently the whole type lies
in $N^u_\C$.

For fixed $j,u$ the sum $D_u$ of these isotypic parts descends
to $\Q$. Galois permutes the simple ideals preserving their ranks
and the fundamental weights, hence preserves $L$. Consider a
constituent $U\otimes V$ in the complexification of
$M^c(H^j(A)\otimes H^k(R))$ with $U$ in $(D_u)_\C$. We use
types over $\overline\Q$, so every conjugate type also occurs.
The least index on this tensor is the sum of the least indices
since the group is a product. Thus every conjugate of $V$ has
both indices at least $c-u$. Taking the sum of their full isotypic
parts in $H^k(R)$ gives a rational substructure by descent. It lies
in $M^{c-u}$ and hence in $N^{c-u}$ if $\mathrm{GHC}(R)$ holds.
It follows by external products that the original constituent is
in $N^c_\C$ when $u\le c$, and already the $A$-support suffices
when $u>c$. Descent proves the desired inclusion in each bidegree.
The K\"unneth projections preserve Hodge coniveau, so this suffices
for the whole cohomology.

Finally $\mathcal P(B\times Y_0)$ implies $\mathcal P(R)$ by the
isogeny and restriction at the origin. Pass from $A\times R$ to
$X\times B\times Y$ using the degree-zero retracts of
Lemma~\ref{l:spinbridge8}. In each surface the remaining summands
are Tate lines split by points and divisors, with inverse maps
given by dual cycles. A total Tate summand $\Q(-v)$ lowers the
required support on the source by $v$ and its return raises the
support by $v$. This follows from the correspondence rule above,
also for $v>c$. No position of $Y_0$ has been repeated. The
converse implications follow by external product with the unit
and restriction at points, over finite extensions if necessary.
\end{proof}

In particular one arbitrary projective K3 surface and any number of
rank-five surfaces may be adjoined to any $X$ in case (i), taking
$B$ to be a point. A single surface satisfies ordinary Hodge
surjectivity by Lefschetz and the Tate assertion by the K3
Mumford--Tate theorem. Its transcendental part has coniveau zero
by simplicity and the $(2,0)$ line. This gives the generalized
assertion as well. The excluded unitary case in (ii) is meaningful.
Its derived type is $A_1$, and adjoining an elliptic block can leave
a CM character after pairing that ideal. A type comparison cannot
discard that character.

\section{Simultaneous mirror specializations and mixed products}\label{s:mixbridge8}

We combine two specialization statements of Pineda Montoya. We
specify the inputs because an arithmetic conclusion at every prime
and a statement about the Hodge group of one rational fiber are
different assertions. Write
\[
 D_t=\left\{\sum_{i=1}^5 x_i^5=5t\prod_{i=1}^5 x_i\right\}
       \subset\mathbb P^4,\qquad V_t=H^3(W_t)
\]
where $W_t$ is the split mirror used in \cite{Series02,Series03}.
Take $t\in\Q\setminus\{0,1\}$. We use the mirror calculation of
those papers, with four one-dimensional Hodge pieces in degree
three, zero other odd degrees and algebraic even degrees. Write
$P_{A,t},P_{B,t}$ for the two genus-two quotient Jacobians of
\cite{Series03}.

Let $L_1,\ldots,L_b$ be nonzero integral linear forms in $s$
variables with nonnegative coefficients, no two proportional.
For each $j$ take a finite nonempty list of distinct functions
$f_{ji}\in\Q(x)$ with
\[
                  f_{ji}(x)\sim a_j x^{d_j}\quad(x\to+\infty),
                  \qquad a_j>0,\quad d_j\ge1.
\]
Within each list require for each pair, in some order, a point of
$\mathbb P^1(\overline\Q)$ where the first function takes a fifth
root of unity and the other has a finite value outside $\mu_5$.
Distinct translates of one affine function of positive slope
satisfy this condition, since the finite set $\mu_5$ cannot be
invariant under a nonzero translation. Put
$t_{ji}=f_{ji}(L_j(n))$ for $n\in[1,N]^s\cap\Z^s$.

\begin{thm}[One set of parameters for both realizations]\label{t:mixbridge8}
Use the specialization results
\cite[Corollary~8.1 and Theorem~8.5]{Series03} and
\cite[Theorem~7.1(iii)]{Series06}. Outside $o(N^s)$ tuples the
labels are distinct and admissible, all indicated surfaces are
geometrically simple with endomorphism algebra $\Q(\sqrt5)$,
and on the direct sum of the $V_t$ one has
\[
 \operatorname{Hg}=\prod_t\mathrm{Sp}(V_t),\qquad
 (G_\ell^\circ)^{\rm der}=\prod_t\mathrm{Sp}(V_{t,\ell})
                  \quad\text{for every prime }\ell .
\]
For the assertion omitting the Hodge group the discarded set has
size $O(N^{s-1/2}\log(2N))$ and only the first source is required.
\end{thm}
\begin{proof}
The first input gives the arithmetic assertions in one variable
for each separated list with $O(\sqrt N\log(2N))$ exceptions
up to a fixed multiple of $N$. It also gives the corresponding
bound $O(N^{s-1/2}\log(2N))$ for dominant rational maps from
$\mathbb A^s$ to the space of independent labels. This is the
all-prime assertion in that paper, whose proof uses in particular
Pan's modularity theorem \cite[Theorem~1.0.4]{PanB8}. There is no
union of infinitely many exceptional sets in our argument.
Each value of $L_j$ has at most $N^{s-1}$ preimages by solving
for one coordinate. For two different directions the pair map
is dominant, since the linear forms are independent and the
subsequent maps are nonconstant on the two coordinates separately.
Apply the dominant statement to each such pair. The finite union
satisfies the stated bound.

For the Hodge calculation we use the shift argument of
\cite[\S7]{Series06} with the equal leading terms hypothesis.
For one function $f$ in the list fix $M\ge2$ and use the second
input on $f(x+h)$ for $0\le h<M$. The functions are distinct
because a nonconstant rational function cannot be periodic.
All have the same leading term. Thus in every sufficiently late
block of $M$ successive arguments at most one Hodge group fails
to be full and the cross Hodge morphisms vanish. In particular
each fixed isomorphism class of full rational Hodge structures
occurs at most once per block. Up to $CN$ both the exceptional
count and the maximum count of a single full class are bounded
by $CN/M+O_{C,f,M}(1)$. Taking the upper limit after division
by $N$ and then letting $M$ grow gives $o(N)$ for both counts,
uniformly in the class.

Discard the individually exceptional arguments with their lifts.
For a fixed direction, apply the second input to the original list.
Outside boundedly many early arguments it gives the full joint
group on the remaining full positions. For two different directions
there are $O(N)$ choices of the first argument, and at most $o(N)$
choices of the second giving an isomorphic full Hodge structure.
Each pair lifts to at most $N^{s-2}$ points by solving for two
coordinates. Thus cross coincidences cost $o(N^s)$.

Finally on either side the joint Lie algebra is reductive since
each projection acts semisimply on its standard module. Each
simple target in the derived group is covered by a unique simple
ideal. On the arithmetic side every pair already has the full
product. On the Hodge side a diagonal between two targets would
identify the standard modules over $\C$ since type $C_2$ has no
diagram automorphism and the Hodge group lies in the symplectic
product. Equivariance descends as a linear system, so there would
be a nonzero rational Hodge map, necessarily an isomorphism by
simplicity. All these possibilities were excluded. The distinct
ideals give the asserted products by connectedness.
\end{proof}

For instance one may use $n_1,n_1+1,n_2,n_1+n_2$ in a positive
square. The four parameters satisfy linear relations, so dominance
of the entire parameter map cannot justify this example. The
Hodge conclusion has no asserted effective rate. We use neither
a period implication for every rational fiber nor a simultaneous
monodromy assertion for every rational tuple.

\begin{thm}[Dwork factors with symplectic and K3 factors]\label{t:daybridge8}
Use the geometric correspondence of \cite[Theorem~A]{Series03}
and the real multiplication transfer \cite[Theorem~A]{Series08}.
Let $X,Y$ be as in Theorem~\ref{t:k3bridge8}, in either case.
For any finite set of distinct admissible rational labels put
\[
                    Z=\prod_t D_t^{m_t}\times W_t^{n_t},
                 \qquad m_t,n_t\ge0,
\]
where the product includes both factors for each $t$. Suppose
the two surfaces for every label used in a $D$ position are
geometrically simple with rational endomorphism algebra $\Q(\sqrt5)$.
Then
\[
              \mathcal P(X\times Y\times Z)
                   \quad\Longleftrightarrow\quad \mathcal P(Y).
\]
For $\mathrm{HC}$ require the product Hodge group of
Theorem~\ref{t:mixbridge8}. For $\mathrm{TC}_\ell$ require the
product derived group at $\ell$ and the Mumford--Tate conjecture
for $X$. In particular both conclusions, for all multiplicities
and primes, hold simultaneously on the density-one set of that
theorem under its inputs and the comparison hypothesis for $X$.
\end{thm}
\begin{proof}
Over a finite extension containing the fifth roots of unity the
cited correspondences give an isomorphism with algebraic inverse
on cohomology
\[
 H^3(D_t)\simeq V_t\oplus
          H^1(P_{A,t})(-1)^{\oplus20}
             \oplus H^1(P_{B,t})(-1)^{\oplus30}.
\]
The ranks are $4,80,120$. Other cohomology of $D_t$ is accounted
for by hyperplane powers by weak Lefschetz and duality. Outside
degree three on $W_t$, choose homogeneous algebraic bases with
dual bases by Poincar\'e duality. Thus even components split by
algebraic projectors and the complementary diagonal projects onto
the middle degree. In a tensor product we may therefore work
one summand at a time. Set $P$ equal to a product of enough copies
of the auxiliary surfaces to give a separate position to each
degree-one occurrence. The projection to degree one on an abelian
variety is algebraic by polynomial interpolation in pullback by
multiplication by two, with distinct eigenvalues $2^j$.

We reproduce the adjoint separation of \cite{Series08} to show
why adjoining $X$ cannot link a new factor to a mirror. On the
joint generators $V_t$, $H^1(X\times P)$ and the $H^2$ of the
surfaces of $Y$, include the Tate line in the arithmetic calculation.
The joint group is reductive by the assumed mirror projections,
polarizability or Faltings and the K3 theorem. Over a field of
connected monodromy each simple ideal projecting onto
$\mathfrak{sp}(V_t)$ is identified with it under conjugation,
since a connected group preserves each simple ideal. On the Betti
side use the joint Mumford--Tate group for the cocharacter with
weights $p$ up to sign. Its derived ideals on the mirrors are
the same as those of the Hodge group, since adjoining the weight
action only adds a central torus. For an extreme vector $v$
the endomorphism
\[
                         x\longmapsto \langle x,v\rangle v
\]
is infinitesimally symplectic and carries the opposite extreme
line onto the line of $v$. Hence the adjoint module has a weight
of absolute value three. On the arithmetic side let $F$ be a
completion at a place over $\ell$ of a field of connected monodromy,
and put $C_\ell=\widehat{\overline F}$. Hodge--Tate comparison
\cite[Corollary~1.8]{SchB8} gives four lines of consecutive
weights on $V_{t,\ell}\otimes C_\ell$. For its local Galois
group $\Gamma_F$, the Tate--Sen theorem
\cite[Theorem~2.2.7]{BrinonConradB8} gives
\[
  \ch_{C_\ell,\Gamma_F}(C_\ell(i),C_\ell(j))
      = C_\ell(j-i)^{\Gamma_F}=0\qquad(i\ne j).
\]
Thus equivariant linear maps preserve the grading, including the
maps obtained by tensor products and duality. The pairing into
$C_\ell(-3)$ pairs the extreme lines perfectly. The same rank-one
endomorphism therefore gives a line of absolute weight three in
the adjoint representation over $C_\ell$.

Any nonzero projection of this simple ideal to the endomorphisms
of a remaining generator is injective and equivariant under
conjugation. This contradicts the bound one on absolute weight
differences in degree one and two in degree two. In the arithmetic
case the ideal projecting to a specified mirror is defined over
$\Q_\ell$ by uniqueness and absolute simplicity. After extension
to $C_\ell$ the injection would kill the extreme line by the
displayed vanishing, contradicting injectivity. The product assumption on
mirrors already separates their distinct labels. Consequently each
symplectic group acts on its own mirror positions alone.

Its fixed tensors are generated by pairings by \cite{LZB8}.
The inverse pairing is the degree-three part of the diagonal up
to the conventional sign, hence algebraic by the projectors above.
For each pair the Tate line absorbed is $\Q(-3)$ or its arithmetic
counterpart. After taking fixed spaces under these independent
groups, the remaining twisted tensors are precisely the corresponding
classes in the selected components of $X\times P\times Y$. Indeed
the pair tensors with their twists are trivial on the full connected
group and the projection onto the residual group is onto. By
Theorem~\ref{t:k3bridge8} with $B=P$ it suffices to prove
$\mathcal P(P\times Y)$. The real multiplication transfer cited
in the statement gives this from $\mathcal P(Y)$, since the
simple surfaces have totally real endomorphism field of degree
two, equal to their dimension. The selected components are cut
out by the algebraic projections already described. Composing the
return maps and taking normalized trace if necessary proves
sufficiency. Restriction at points proves necessity.
\end{proof}

There is a further comparison even when $\mathcal P(Y)$ remains
open. Under both group hypotheses and the Mumford--Tate conjecture
for $X$, the two surjectivity questions on the mixed product are
equivalent. Indeed for $Y$ the joint comparison is Commelin's
theorem \cite{CommelinT8}. Comparison identifies its rational
Hodge space after extension to $\Q_\ell$ with the connected fixed
space, including the codimension twist. The image of cycles also
extends by scalars, by the constant-family specialization argument
of Lemma~\ref{l:spinbridge8}. Faithful scalar extension and the
two transfers prove the assertion.

For example take $X$ to be a power of a principally polarized
abelian surface with geometric endomorphism ring $\Z$ and full
symplectic groups in both realizations, and $Y$ a product of any
number of rank-five K3 surfaces and at most one further arbitrary
projective K3 surface. Both ordinary cycle assertions follow in
the stated range. The generalized result of
Theorem~\ref{t:k3bridge8} applies before adjoining the threefolds.
Pairing invariants in the mirror does not supply supports for its
nontrivial representations. In particular this proof supplies no
support on $W_t^2$ for the primitive kernel of
$\bigwedge^2V_t\to\Q(-3)$ of the sort studied in \cite{Series07}.
Nor does rational projection or division by a trace degree settle
the integral generation questions of \cite{Series02,Series03}.

The gap for generalized Hodge surjectivity can be isolated exactly.
Each repeated label supplies one support question, independent of
the multiplicity beyond two. We use the mirror criterion and the
real multiplication argument of Pineda Montoya
\cite[Theorem~G and the proof of the residual product theorem]{Series07},
with \cite[Theorem~B]{Series08}. We include the support calculation
to make explicit why powers of the new abelian factors require no
additional tests.

\begin{cor}[Exact support criterion for the mixed product]\label{c:supportbridge8}
In either case of Theorem~\ref{t:k3bridge8}, assume the Hodge
hypotheses of Theorem~\ref{t:daybridge8}. Put $r_t=m_t+n_t$ and
\[
 K_t=\ker\left(\bigwedge\nolimits^2 V_t
                    \xrightarrow{\ \cup\ }\Q(-3)\right)
                        \subset H^6(W_t^2,\Q).
\]
Then $\mathrm{GHC}(X\times Y\times Z)$ is equivalent to the conjunction
of $\mathrm{GHC}(Y)$ and
\[
                  K_t\subset N^1H^6(W_t^2,\Q)
                         \qquad\text{for every }t\text{ with }r_t\ge2.
\]
Thus if all $r_t\le1$ only $\mathrm{GHC}(Y)$ remains. The criterion
holds for every power of $X$ with the same fixed $Y$. For the $b$-th
power of the whole product, $b\ge1$, the residual assertion is
$\mathrm{GHC}(Y^b)$ and the multiplicities are $br_t$.
\end{cor}
\begin{proof}
Restriction at points gives the assertion on $Y$. For $r_t\ge2$
choose any two occurrences. On each, $V_t$ is an algebraic
degree-preserving retract, including when the occurrence is $D_t$.
Use the unit and restriction at points in the other positions.
The ordinary alternating tensors in $V_t^{\otimes2}$ have both
Hodge indices at least one since the two extreme lines of $V_t$
are one-dimensional. The geometric swap has the additional minus
sign in odd degree. The image of $K_t$ therefore has Hodge
coniveau at least one. Geometric coniveau at least one follows
from the assumed generalized conjecture and is preserved by the
return correspondences to $W_t^2$.

Conversely first consider $P$ as in the proof of
Theorem~\ref{t:daybridge8}, with any finite multiplicities.
We claim that $\mathrm{GHC}(Y)$ implies
$\mathrm{GHC}(X\times P\times Y)$. By Theorem~\ref{t:k3bridge8}
with $B=P$ it suffices in both cases to prove
$\mathrm{GHC}(P\times Y)$. The Hodge group on $P$ is the product
of the special linear groups on its real multiplication planes
after combining isogenous copies, by Theorem~13.2~\cite{series5}.
For each K3 position sharing a simple ideal with one of the
surfaces $P_i$ in $P$, replace its transcendental summand by
$T(P_i)\subset H^2(P_i)$ using the mutually inverse algebraic maps
of \cite[Theorem~B]{Series08}. The hypothesis of that result
is checked on the pair, since the joint group surjects onto the
pair group. The transcendental projector on $P_i$ is algebraic
by the degree-two projector and the inverse divisor intersection
matrix. Supply a fresh copy of $P_i$ for each replacement.
Divisor and point summands split as before.

The remaining product $Y_1$ satisfies $\mathrm{GHC}$ by restriction.
The enlarged $P$ has unchanged Hodge group, and each of its simple
ideals acts independently of $Y_1$ by the deletion rule and the
unique lift of a simple ideal in a subdirect Lie algebra. The
highest weight and support calculation in the proof of
Theorem~\ref{t:k3bridge8} applies to this independent product,
with every $h_a=1$. That calculation used the restrictions (i)
and (ii) only to establish independence, which here follows
from the replacements. Returning by the algebraic correspondences
proves the claim even in case (i) when $Y$ has a position with
imaginary quadratic multiplication in rank four.

For clarity consider a word of $k\le r_t$ occurrences of one
mirror space $V_t$. The circle on its standard four-dimensional
representation has dominant coordinates $(3,1)$. An irreducible
type $a\omega_1+b\omega_2$ has extreme exponents
$\pm(3a+4b)$, since the fundamental weights have coordinates
$(1,0)$ and $(1,1)$. If it occurs then $k=a+2b+2q$ with
$q\ge0$ integral. Indeed weights of the tensor power are sums
of $k$ signed coordinate vectors, and its highest weight
$(a+b,b)$ has coordinate sum $a+2b$. Its least Hodge index is
\[
                     \frac{3k-3a-4b}{2}=b+3q.
\]
A highest vector is obtained from $a$ highest vectors of $V_t$,
$b$ highest wedges of two distinct positive weight vectors in
$K_t$, and $q$ inverse symplectic pairings. The wedge is primitive
because the two positive lines pair to zero. The generated copy
lies in the tensor product of these subspaces. It is supported
in codimension at least $b+3q$ by the assumed support of $K_t$
when $b>0$, the algebraic diagonal component for each pairing
and external products. The support assertion concerns the whole
subspace, so it does not require choosing algebraic highest vectors.

Every other copy is obtained from this one by equivariant complex
endomorphisms of $V_t^{\otimes k}$ by complete reducibility.
After duality the first fundamental theorem \cite{LZB8} spans these
endomorphisms by pair diagrams. They act by algebraic degree-zero
correspondences with complex coefficients, using the middle diagonal,
cup product and signed permutations. Input contractions and
output insertions occur in equal numbers. Thus support is preserved
on the whole isotypic part. For several labels take external
products. The support bounds add, as do the extreme exponents
by the product hypothesis. The types are rationally indexed
since the symplectic groups are split and the labels are rational.

The mirror group acts independently of $X\times P\times Y$ by
the adjoint argument of Theorem~\ref{t:daybridge8}. Tensoring
each isotypic part with residual cohomology now gives the required
support by the least-index argument of Theorem~\ref{t:k3bridge8},
using the claim just proved. Finally every original K\"unneth
summand is a sum of algebraic retracts of these terms with Tate
shifts, by the decomposition of $H^3(D_t)$. A total shift $(-v)$
requires support $\max(0,c-v)$ before returning to a target of
Hodge coniveau $c$, and the return raises support by $v$. This
proves sufficiency. Repeating a factor repeats its positions and
does not change the joint mirror group or the symplectic blocks
apart from multiplicities. Applying the result to the new lists
proves the power assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{AQ}]
Apply Theorem~\ref{t:k3bridge8} to remove the abelian and
surface positions indicated there. When $B$ is a point,
Theorem~\ref{t:daybridge8} reduces ordinary Hodge or Tate to $Y$.
Apply the first equivalence again to pass to $Y_0$. For supports
use Corollary~\ref{c:supportbridge8} with the desired multiplicities.
\end{proof}

\section{A Frobenius certificate for a fixed list of mirrors}\label{s:witness8}
There are two ways to supply the arithmetic hypothesis in the
preceding section. Pineda Montoya \cite[Theorem~A]{Mon8} states
the full common-multiplier group for \emph{every} finite list of
distinct nonzero smooth rational parameters, over every number
field and at every prime. It includes all the arithmetic lists
below. We give a separate way to check particular lists without
using that theorem. It combines local results from the Dwork
calculation with a single comparison of squared traces. It can
be used when the ramified places have not been chosen successively
to separate the labels.

Write $t=a/b$ in lowest terms with $b>0$. In this section a pole
is a prime $q\ne5$ dividing $b$. A contact is a prime $q\ne5$
dividing $a^5-b^5$. For $p\nmid 5b(a^5-b^5)$ let $A_t(p)$ be the
trace of geometric Frobenius on the rank-four summand, computed
at any coefficient prime different from $p$. This uses the
invariant summand of \cite[Lemma~3.1]{Series03}, so good reduction
of the original at $p$ suffices. The trace is rational and
independent of the coefficient prime. Indeed the projector is
an average of graph correspondences stable as a sum under Galois.
On a smooth reduction the traces of their composites with Frobenius
are intersection numbers by the trace formula. The other degrees
are the even hyperplane lines. This is also the projected
compatibility argument in \cite{Series10}.

\begin{lem}[Individual factors from the denominator]\label{l:pole8}
Suppose $b$ has two distinct pole primes or a prime divisor
greater than five. Then the connected group on $V_{t,\ell}$ has
derived group $\mathrm{Sp}_4$ for every $\ell$. For the second
alternative when it adds cases we use the modularity argument
of \cite[Theorem~8.5, Steps 2--4]{Series03}.
\end{lem}

\begin{proof}
We detail which local and global inputs are used. The local
calculation in the proof of \cite[Corollary~8.2]{Series03} gives a
single unipotent block at a pole away from $\ell$, and a
nonidentity transvection at a contact away from $\ell$. It uses
the characteristic-zero monodromy and the tame comparison on
the strictly henselian parameter surface. Contact of order $d$
multiplies the logarithm by $d$ up to a unit, so the rational
rank does not drop even at coefficients dividing $d$. The
calculation applies to each contact or pole separately, including
coefficients at five.

Here a contact always exists. Put
$H=(a^5-b^5)/(a-b)$, the homogeneous fifth cyclotomic value.
A prime dividing $H$ cannot divide $ab$. Its exponent at five
is at most one, since for $5\nmid ab$ divisibility by five first
forces $a\equiv b\bmod5$ and expansion in $a-b$ gives valuation
one. For positive $a$ we have $H\ge b^4$. For $a<0$ put
$u=-a/b$. Then $H=b^4(1+u^5)/(1+u)\ge b^4/2$, by considering
$u\le1$ and $u\ge1$ separately. Here $b\ge6$, so $H>5$.

Fix a coefficient prime away from at least one pole $q$.
Recall the irreducibility argument of \cite[Corollary~8.1]{Series03}.
Write $N$ for the pole logarithm. Every nonzero proper connected
submodule over algebraically closed coefficients is stable by $N$,
since the integral powers of a unipotent are dense in its algebraic
one-parameter subgroup. In dimension $d$ it must be $\ker N^d$
by the single block. Normality and uniqueness make this a global
submodule defined over $\Q_\ell$. Its determinant is a finite
character times the $h$-th power of the character of $\Q_\ell(-1)$.
Indeed it is Hodge--Tate by the subrepresentation theorem
\cite{SchB8,BrinonConradB8}. The one-dimensional Hodge--Tate
classification over $\Q_\ell$ kills inertia at $\ell$ up to finite
image after this twist. At any other ramified prime, local
reciprocity and the pro-$q$ unit subgroup give finite inertia
image as well. Only finitely many places occur. By
Kronecker--Weber the resulting global image is finite.

At good primes purity \cite{DelW} forces $2h=3d$. At $q$ the
relation $FNF^{-1}=q^{-1}N$ gives eigenvalues $\alpha q^j$ on
the successive lines for $0\le j\le3$. The outer lines pair
perfectly by skew adjointness of $N$, since
$(\ker N)^\perp=\operatorname{im} N=\ker N^3$. Thus
$\alpha^2=1$ by the multiplier $q^3$. On $\ker N^d$ we get
$2h=d(d-1)$, impossible for $1\le d<4$.

Choose now one coefficient prime avoiding a pole and a contact.
By the preceding argument the connected group acts absolutely
irreducibly and it contains a transvection. Its derived group is
symplectic by the following calculation, as in
\cite[Corollary~8.2]{Series03}. The logarithm is a multiple of
$N_v(x)=\langle v,x\rangle v$. Its conjugates give these operators
for $v$ in a spanning irreducible orbit. For each such $v$ the
vectors $w$ in the orbit with nonzero pairing form a dense open
set and still span. Dividing the bracket by the pairing gives
$x\mapsto\langle w,x\rangle v+\langle v,x\rangle w$.
These span the image of the symmetric square, the full symplectic
Lie algebra. The infinite multiplier then gives the full group of
similitudes.

For every other coefficient prime at which we have proved
connected irreducibility, the same group follows by compatibility.
Here are details of this step. Over a common finite extension
making both images connected use the three functions given by
the multiplier, trace and exterior-square trace. They are
algebraically independent on the full group. Indeed with multiplier
$m$ and eigenvalues $z,m/z,w,m/w$, the last two functions are
$s+u,su+2m$ for $s=z+m/z$ and $u=w+m/w$. These take every
pair of values over the algebraic closure for $m\ne0$.
A dependence at the other prime would give a rational dependence
on good Frobenius tuples by linear algebra in the finitely many
monomials, since all entries of those tuples are rational.
Chebotarev \cite{ChebRes} at the first prime rules this out.
The connected image is reductive by irreducibility, so its rank
is at least three, as the three functions are determined by
semisimple parts on a maximal torus. It thus contains an ambient
maximal torus. In type $C_2$ a proper closed symmetric subsystem
of roots cannot connect the four standard weights. Indeed the
long roots alone preserve opposite pairs and one short pair alone
preserves two planes. Two short pairs give both long pairs by
brackets, and a long and a short pair give the other short pair
by reflection. Irreducibility forces the whole group.

This already proves the assertion with two poles. If the only
pole is $q>5$, the missing coefficient is $q$. Fullness at five
has been proved. For clarity we isolate the imported implication
in \cite[Theorem~8.5, Steps 2--4]{Series03}. Those steps use for
a single smooth nonzero rational label only fullness at five
to infer connected irreducibility at a coefficient $q>5$.
A reducible representation would supply two odd planes of
distinct weights by purity and the four Hodge--Tate lines.
Pan's theorem \cite[Theorem~1.0.4]{PanB8} transports their
semisimplification to five via modular forms and finite
characters with Tate twists, contradicting irreducibility there.
For an irreducible representation the isotypic summands on the
connected subgroup have multiplicity one by the distinct weights.
More than one summand would give a derangement in their transitive
permutation action by averaging fixed point counts, and hence
trace zero on a whole coset of an open normal subgroup. By
compatibility and Chebotarev the corresponding coset at five
would have trace zero. It is Zariski dense because the full group
at five is connected. This proves the needed implication, with
the modularity and transport steps as cited. The rank calculation
now applies at $q$ too.
\end{proof}

Squaring the traces removes scalar signs and gives a test for several labels at once.

\begin{thm}[A test by squared traces]\label{t:trace8}
Take a finite list of distinct labels as in Lemma~\ref{l:pole8}.
Full joint derived group at every prime is equivalent to the
following condition. For each pair $s\ne t$ there exists a common
good rational prime $p$ with
\[
                              A_s(p)^2\ne A_t(p)^2.
\]
Under this condition a single prime can witness all pairs at once.
For each fixed common good $p$, separation there certifies every
list with the same reductions and satisfying the denominator
hypothesis.
\end{thm}
\begin{proof}
At a fixed coefficient the joint group is reductive on its
identity component by complete reducibility of the faithful
sum. Each simple projection is covered by a unique simple ideal.
If an ideal is shared by two projections, the corresponding
standard modules are identified on the connected derived group,
since type $C_2$ has no diagram automorphism. Their intertwiner
space is one-dimensional by Schur's lemma. The full Galois group
normalizes the connected derived group, so acts on this line by
a character. Its square is trivial. Indeed any intertwining
isomorphism identifies the alternating forms up to a nonzero
scalar by irreducibility, and the multipliers agree on every
Galois element. Thus the two squared traces agree everywhere
on Galois. The same equality holds at all common good primes
away from the coefficient, and also at the coefficient if it
is good. To see the last assertion take a different coefficient.
Compatibility gives the equality at all but finitely many primes,
so Chebotarev and continuity give it on the whole Galois group
at this other coefficient. This contradicts the witness, wherever
it occurs. Hence every ideal is separate, proving joint fullness.

Conversely for the full product the inequalities of squared
traces define nonempty Zariski open conditions simultaneously,
since the standard traces vary independently on the symplectic
product. The preimage of their intersection in the Galois group
is nonempty and open by density and is stable under conjugacy.
It contains the inverse image of a conjugacy class in some finite
quotient. Chebotarev gives a common good witness there. The
trace on a good reduction depends only on the residual parameter
by the smooth original family and its invariant projector.
\end{proof}

The criterion uses the sign-twist obstruction already present in
\cite{Mon8}. Its purpose here is to exhibit a short witness for
many lists at once. The witnesses can be found by counting points
on the original, with no construction of integral cycles on its
quotient.

\begin{cor}[Thirteen congruence classes]\label{c:seventeen8}
Let
\[
 I=\{0,1,2,3,4,6,7,8,9,11,12,13,14\},\qquad
 t_i=17k_i+i+1/6,\quad k_i\in\Z.
\]
Choose at most one label per $i\in I$. For all choices of the
$k_i$, all products of arbitrary powers of the corresponding split
mirrors satisfy integral Tate surjectivity at every prime over
every number field, using the integral basis of
\cite[Theorem~A]{Series02}. No general simultaneous monodromy
statement or period assertion is required for this application.
\end{cor}
\begin{proof}
Every denominator is six. At $p=17$ the reductions are $i+3$
modulo $17$, all smooth since the fifth power map permutes
$\mathbb F_{17}$ and none of these residues is one. On the
nontrivial character spaces for the diagonal group of order
$125$, Frobenius permutes the labels by multiplication by $17$
or its inverse modulo five. Neither fixes any nonzero label.
The trace on their sum vanishes, also when the residual
parameter is zero. Thus the trace on the invariant space is
the whole middle trace. Weak Lefschetz, duality and the trace
formula \cite{MilneInt8} give
\[
      A_t(17)=1+17+17^2+17^3-\#D_t(\mathbb F_{17}).
\]
The table gives the complete input to the comparison.
\begin{center}\small
\begin{tabular}{r|rrrrrrr}
\toprule
$i$ &0&1&2&3&4&6&7\\
$\#D_t$&5175&5200&5290&5245&5305&5225&5130\\
$A_t$&45&20&$-70$&$-25$&$-85$&$-5$&90\\
\midrule
$i$&8&9&11&12&13&14&\\
$\#D_t$&5145&5340&5275&5080&5235&5220&\\
$A_t$&75&$-120$&$-55$&140&$-15$&0&\\
\bottomrule
\end{tabular}
\end{center}
For verification the exact count in each column is the sum
over $0\le d\le4$ and $(x_1,\ldots,x_d)\in\mathbb F_{17}^d$
of the indicator of
\[
 1+\sum_{j=1}^d x_j^5
    =\mathbf1_{d=4}\,5(i+3)\prod_{j=1}^d x_j .
\]
Indeed normalize the first nonzero coordinate to one, leaving
$d$ arbitrary entries. One may also enter all parameters at
once by adding one in the unique column given by division when
the product on the right is nonzero and adding the common
zero-product count to every column. Both counts are implemented
in \texttt{mirror8.py}. The absolute traces are pairwise distinct.
Theorem~\ref{t:trace8} supplies the hypothesis of the cited
integral basis theorem for every prime. It is unchanged on a
subgroup of finite index. The generators there are defined over
$\Q$, which proves the stated descent.
\end{proof}

\section{Integral exponents and one auxiliary surface}\label{s:exponent8}
An integral basis of invariant cycles on one factor does not
usually have integral algebraic duals. Nevertheless, a single
pair of dual classes in each even degree suffices to retain the
largest obstruction in every codimension. This gives more than
equivalence of simultaneous surjectivity, without determining
every elementary divisor of the mixed cokernel.

\subsection{The degree-by-degree calculation}
Let $M$ be a product of split mirrors with distinct labels and
arbitrary multiplicities, and put $d=\dim M$. Assume joint
symplectic monodromy at $\ell$ on the distinct labels. Write
$P^i_\ell(M)$ for the lattice of \cite[Theorem~A]{Series02}.
Keep the convention on $b$ and $D$ of Section~\ref{s:surfaceI8}.
The field $F$ below is a number field.

\begin{prop}[The largest elementary divisor]\label{p:exponent8}
Suppose $B/F$ is smooth projective with torsion-free geometric
$\Z_\ell$-cohomology. In codimension $r$ assume that the rational
fixed classes of $M\times B$ are spanned by exterior products of
$P^i_\ell(M)$ with rational fixed classes of $B$ in codimension
$r-i$, summed over $i$. Then
\[
 b(D^r_\ell(M\times B,F))
    =\max_{0\le i\le d} b(D^{r-i}_\ell(B,F)).
\]
The direct sum of the modules on the right, one copy per $i$,
is a split summand of the module on the left.
\end{prop}
\begin{proof}
For the upper bound use the surjection of
\cite[Corollary~3.10]{Series02}. To recall its mechanism,
$P^i_\ell(M)$ is saturated in geometric cohomology, being the
entire invariant module by the integral basis theorem. Indeed
if a nonzero multiple is fixed then the original element is
fixed by torsion-freeness. Extend a basis to one of the whole
free module. By integral K\"unneth an integral fixed class has
integral coefficients on $B$ in those coordinates. By rational
decomposition all coordinates complementary to $P$ vanish and
the others are fixed. Each basis class of $P$ is algebraic over
$F$. Modulo products of cycles we obtain the surjection
\[
 \bigoplus_{i=0}^d P^i_\ell(M)\otimes_{\Z_\ell}D^{r-i}_\ell(B,F)
       \longrightarrow D^r_\ell(M\times B,F).
\]
This proves the upper bound, including when some term is infinite.

For the reverse splitting use \cite[Proposition~3.2]{Series02}
on each mirror. In degrees zero and six take the unit and a
boundary intersection of degree one. In degrees two and four
take a boundary divisor and a dual curve using the integral
unimodular minor. These are cycles over $\Q$. Write $i$ as a
sum of integers between zero and three, one per factor, by
filling successive positions. Taking exterior products gives
classes $u_i,v_i$ in complementary codimensions $i,d-i$ on $M$
with $\int_M u_i v_i=1$. Send the $i$-th copy of the cokernel
on $B$ to its product with $u_i$. The $j$-th return map is
multiplication by $v_j$ from $M$ followed by integration along
$M$. Both maps preserve cycle images and fixed classes.
Their composite is zero for $i\ne j$ by degree and is the
identity for $i=j$. This proves both the direct summand statement
and the equality. No pairing on the entire invariant lattice is
inverted.
\end{proof}

\subsection{The arithmetic index of a K3 surface}
For a smooth projective geometrically connected surface $S/F$
write $I_F$ for the gcd of degrees of its closed points. Set
\[
 R_F=\ker\big(\operatorname{Br}(F)\to\operatorname{Br}(S)\big).
\]
The symbol $R_F\{\ell\}$ denotes its $\ell$-primary part. We can
treat at once all surfaces with torsion-free integral cohomology,
$H^1(S_\C,\Q)=0$ and finite
$\operatorname{Br}(S_{\bar F})^{\Gamma_F}\{\ell\}$.
For a K3 surface these conditions hold for every $\ell$ and
every number field of definition by the topology of K3 surfaces
\cite{HuyB8} and Skorobogatov--Zarhin
\cite[Theorem~1.2]{BrK38}. In fact it suffices that the invariant
Tate module of the geometric Brauer group vanish.

\begin{thm}[The obstruction for a surface and mirrors]\label{t:index8}
For such $S$ and $M$ as above, under the stated monodromy
assumption at $\ell$ one has
\[
 b(D^r_\ell(M\times S,F))=
 \begin{cases}
 0&r=0,\\
 b(R_F\{\ell\})&r=1,\\
 v_\ell(I_F)&2\le r\le d+2.
 \end{cases}
\]
In particular integral Tate surjectivity at $\ell$ in all
codimensions holds exactly when $\ell\nmid I_F$. For $S$ a K3
surface this condition over $F$ suffices over every finite extension
too. If the joint Hodge group of the mirror labels is the full
symplectic product, the integral Hodge conjecture holds on the
complex product regardless of $I_F$.
\end{thm}

\begin{proof}
First do the calculation on the surface. The degrees zero and
four give respectively zero cokernel and $\Z_\ell/I_F\Z_\ell$,
by geometric connectedness and the degree map. In degree two
the Kummer sequence gives
\[
 0\longrightarrow\operatorname{Pic}(S_{\bar F})\otimes\Z_\ell
 \xrightarrow{c_1}H^2_{\mathrm{\acute et}}(S_{\bar F},\Z_\ell(1))
 \longrightarrow T_\ell\operatorname{Br}(S_{\bar F})
 \longrightarrow 0 .
\]
Indeed the Picard variety is zero by the assumption on degree
one, so the geometric Picard group is finitely generated by
N\'eron--Severi. Its quotients modulo $\ell^n$ have surjective
transition maps. The finite-level Kummer sequences therefore
remain exact on passage to the inverse limit, with multiplication
by $\ell$ on the Brauer terms. A bounded invariant $\ell$-primary
group has zero inverse limit with these transitions. Thus every
fixed class in degree two lies in the fixed Picard lattice.
The Galois action on the finitely generated Picard group is finite
by choosing fields of definition for finitely many generators.
Taking invariants here commutes with tensoring by $\Z_\ell$ by
flatness applied to the kernel of finitely many differences.

The low-degree Hochschild--Serre sequence
\cite[\S1.3]{HSK38} gives
\[
 0\to\operatorname{Pic}(S)\to\operatorname{Pic}(S_{\bar F})^{\Gamma_F}
 \to\operatorname{Br}(F)\to\operatorname{Br}(S).
\]
Each class of $R_F$ restricts to zero at every closed point.
Restriction and corestriction show that each such degree kills
the class, hence so does $I_F$. Since $R_F$ is also a quotient
of a finitely generated group it is finite. Tensoring the
sequence now identifies $D^1_\ell(S,F)$ with $R_F\{\ell\}$,
whose exponent divides the $\ell$-part of $I_F$.

For the product, apply the adjoint argument of
Theorem~\ref{t:daybridge8} directly to the individual degrees
of $S$. In detail, the kernel of projection to the auxiliary
group, including the Tate line, projects to an ideal in each
mirror $\mathfrak{sp}_4$. If it misses such a factor, that
simple Lie algebra is a quotient of the auxiliary Lie algebra
and hence a Galois subquotient of the direct sum of endomorphisms
of the separate degrees. The kernel ideal in the product really
is a sum of factors, by taking brackets with the individual
ideals. The adjoint action is Galois equivariant since the
auxiliary projection kernel is normal. All auxiliary endomorphisms
have Hodge--Tate weights between $-2$ and $2$ since each degree
has indices between zero and two. The adjoint representation
$\operatorname{Sym}^2 V_{t,\ell}(3)$ has weights $-3$ and $3$
among its weights. Exactness of Hodge--Tate weights excludes this.
Thus the joint kernel contains the entire derived product. Taking
its invariants first gives the rational factorization used in
Proposition~\ref{p:exponent8}, since the twisted mirror generators
are cycles over $\Q$ and odd mirror invariants vanish. In
particular this argument uses the given list only, a local use
of the separation in \cite[Theorem~C]{Mon8} and
\cite[Theorem~C]{Series02}.

For $2\le r\le d+2$ the maximum includes the surface top degree
by choosing $i=r-2$. All other terms are killed by the same
power. For $r=1$ only the Picard obstruction can contribute.
This proves the formula. Under finite extension every closed
point gives a zero-cycle of the original degree by flat pullback,
so the new index divides the original one. For K3 surfaces the
Brauer input persists over the extension.

In the Hodge case apply the same argument to the Hodge
decomposition on endomorphisms, with the same gap of one in
the extreme weights. Symplectic invariant theory gives the
rational mirror pairings. Their integral saturation is the
lattice of boundary and diagonal cycles by
\cite[Theorem~A]{Series02} at the assumed arithmetic prime.
Equivalently, the integral Betti cycle image there is primitive,
and the full Hodge group gives rational surjectivity. For the
surface the integral Hodge conjecture follows from the unit,
the integral Lefschetz $(1,1)$ theorem and a complex point.
The basis-extension argument in Proposition~\ref{p:exponent8}
over $\Z$ now proves the assertion.
\end{proof}

A quartic surface over the rationals illustrates the integral issue at two.

\begin{ex}[A persistent defect at two]\label{e:quartic8}
Over $\Q$ take the quartic surface
\[
               x_0^4+4x_1^4+x_2^4+x_3^4=0 .
\]
The partial derivatives have no common projective zero, and
adjunction and the hypersurface sequence give trivial canonical
bundle and vanishing irregularity. Thus it is a K3 surface.
It has no real point, so a closed point cannot have odd degree,
since a number field of odd degree has a real embedding. The
point $[1+\sqrt{-1}:1:0:0]$ has degree two. Hence $I_\Q=2$.
For every list of Corollary~\ref{c:seventeen8} and every choice of
powers the cokernel at two has exponent exactly two in each
codimension from two through the top. At every odd prime all
cokernels vanish. Over $\Q(\sqrt{-1})$ they all vanish even
at two. With a single mirror occurring once, integral Hodge
holds without any information about its Hodge group. Indeed
the surface has no odd cohomology, and the even integral mirror
cohomology has algebraic bases and duals. This gives integral
Hodge and failure of integral Tate over the ground field on
the same product.
\end{ex}

There is a larger range without a period assumption, subject
to the specialization theorem specified in the next statement.

\begin{cor}[A common translation]\label{c:late8}
Use \cite[Theorem~7.1(iii)]{Series06}. Set every $k_i=n$ in
Corollary~\ref{c:seventeen8} and let $S$ be any projective K3
surface over a number field. For every sufficiently large positive
integer $n$, integral Hodge holds on $M\times S$ whenever each
label with nonfull Hodge group occurs at most once. There is at
most one such label. For a set of $n$ of natural density one
there is no multiplicity restriction. The arithmetic formula
of Theorem~\ref{t:index8} holds for every $n$ and all multiplicities.
\end{cor}
\begin{proof}
The affine functions have identical leading terms, so the cited
result gives joint fullness on the full positions and at most one
exception. In the presence of this exception the full symplectic
factors remain independent of the surface and of that mirror.
Indeed the auxiliary Lie algebra on the surface alone cannot
supply their adjoint representation by the weight argument.
On the exceptional mirror the Hodge group is a proper subgroup
of $\mathrm{Sp}_4$, so has dimension strictly below ten. To see
that the two auxiliaries together cannot supply it, project first
to the surface. The kernel lies in the smaller Lie algebra.
If the joint auxiliary Lie algebra surjected onto a simple ideal
of dimension ten, this kernel would have zero image by simplicity
and dimension, giving the excluded quotient on the surface.
After taking invariants of all full factors, the one exceptional
middle degree cannot occur by parity since the surface has only
even cohomology. Its even degrees have integral algebraic bases.
Apply the integral basis argument just given. Density one follows
from the Hodge part of Theorem~\ref{t:mixbridge8} in one variable.
The arithmetic assertion follows independently from
Corollary~\ref{c:seventeen8} and Theorem~\ref{t:index8}.
\end{proof}

\subsection{Uniform bounds when the auxiliary cohomology has torsion}
For a general product the torsion may occur in odd degrees.
Even if the mirror factor is free, torsion classes in a mixed
summand need not be generated by products of cycles. One can
nonetheless bound their effect independently of the number
of factors.

\begin{thm}[An error bounded by the torsion of the letters]\label{t:torsion8}
Let $B$ range over products of a fixed finite list of smooth
projective geometrically connected curves, surfaces and abelian
varieties over a number field $K$. Let $\ell^e$ be the exponent
of the $\ell$-primary torsion in the integral cohomology of the
list, using one for zero torsion. For every finite extension
$F/K$, every $M$ as in Proposition~\ref{p:exponent8} with full
joint derived group at $\ell$ and every $r$, put
\[
       h_F=\max_{0\le i\le\dim M} b(D^{r-i}_\ell(B,F)).
\]
Then
\[
       h_F\le b(D^r_\ell(M\times B,F))\le h_F+e.
\]
There is no assumption of freeness on $B$ or of semisimplicity
of its full cohomology. At every prime with $e=0$ this gives
equality for every word and all fields. Moreover replacing
$h_F$ by $\max_{P\in\mathcal P_\ell}\max_i b(D^{r-i}_\ell(B,L^P))$
gives the same two bounds for the supremum of the middle term
over all finite extensions. The field $L$ need only be constructed
from the auxiliary list.
\end{thm}
\begin{proof}
For the rational action on the auxiliary side take the separate
degrees of each curve and surface and degree one for each abelian
variety, together with a Tate line. The remaining degrees on
abelian varieties are exterior powers and all products are
obtained by K\"unneth. The Lie algebra on these generators
embeds in the sum of their individual endomorphism spaces.
In particular it is important here to take endomorphisms within
a degree on one generator, since endomorphisms of a long word
need not have the weight bound. Exactly as in
Theorem~\ref{t:index8} the absolute differences of weights are
at most two. The kernel in the mirror Lie algebra contains
every simple factor. Indeed its projection to any missed factor
would be zero, making that adjoint representation a quotient
of the auxiliary Lie algebra, an impossibility by the extreme
weights. The argument uses only subquotients and therefore
allows a unipotent radical. Taking invariants under the independent
mirror groups and then under Galois gives rational factorization
over $F$ for any length.

The lower bound follows from the same algebraic retractions as
in Proposition~\ref{p:exponent8}, which do not require freeness
of the auxiliary cohomology. We can suppose $h_F<\infty$.
In the integral K\"unneth decomposition use a homogeneous basis
on $M$ extending the bases of $P^i_\ell(M)$ on even degrees.
There are no Tor terms because the mirror cohomology is free.
Write a fixed class $z$ as the sum of its basis terms. After
rationalization all complementary coordinates vanish. Before
rationalization each such coordinate is therefore torsion,
annihilated by $\ell^e$ by the product calculation in
Theorem~\ref{t:fieldI8}. Hence
\[
                  \ell^e z=\sum_{i,j} u_{ij}\otimes y_{ij}
\]
with $u_{ij}$ the chosen basis of the twisted invariant lattice
in degree $2i$. These basis elements are fixed separately.
Comparing coefficients now proves that each integral $y_{ij}$
is fixed over $F$, including its torsion. No equivariant choice
of a complementary basis was needed. Multiplication by
$\ell^{h_F}$ makes every $y_{ij}$ a cycle class over $F$.
Their products with the mirror generators prove the upper bound.
Finally there are only finitely many relevant $i$, so the
supremum commutes with their maximum. Apply
Proposition~\ref{p:transferI8} to $B$ alone.
\end{proof}

The same calculation in singular cohomology works for integral
Hodge classes when the joint mirror Hodge group is full and
the integral mirror lattice is saturated as above. For precision,
use the inverse image of rational Hodge classes in integral
cohomology, quotient by integral cycle classes and take the
annihilating exponent after tensoring with $\Z_\ell$. To see
the last assertion, work first over $\Z$ in the same bases.
The complementary coordinates are torsion by the Hodge weight
argument. Their $\ell$-primary exponents are bounded by $\ell^e$.
After tensoring, the retained coordinates are in the integral
Hodge lattices tensored with $\Z_\ell$, since their rational
coordinates had type $(r-i,r-i)$ and all torsion is included.
The same products and return maps prove both bounds.

\begin{proof}[Proof of Theorem~\ref{AR}]
Skorobogatov--Zarhin supplies the invariant Brauer group input to
Theorem~\ref{t:index8} for the K3 surface. By definition of $b$
the additive exponent in the indicated degrees is $\ell^{b}$,
including exponent one for the zero group. The explicit witnesses
are calculated in Corollary~\ref{c:seventeen8}.
\end{proof}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Comparison and propagation}}
{\centering\small\scshape Comparison and propagation\par}\nopagebreak
\section{Comparison with the work on cycle classes}\label{s:series8}
The conclusions depend on which cycle map is being tested.
Here we compare the results with the specific cycle-class
theorems cited below. The distinctions also specify which external
inputs would have to be verified in applying the results.

\subsection{Hodge classes, fixed classes and powers}
In the abelian case Proposition~\ref{p:comparisonT8} uses
Deligne's absolute Hodge theorem. Algebraicity of the potential
Tate classes at one prime implies rational Hodge in the same
codimension. For the converse one needs to control the additional
fixed vectors, for instance by Mumford--Tate. A test over the
ground field alone retains only invariants of the remaining
finite action. Theorem~\ref{AN} describes the quotient itself
on disjoint symplectic products. In particular it applies even
when the residual quotient is unknown. The earlier treatments
by real multiplication and finite lists of correspondences
\cite{Series08,Series11} supply specific algebraic inputs in
the surface applications. Neither a character nor its group of
symmetries constructs the missing classes on an arbitrary
complement.

For the split mirrors the arithmetic input for all rational
labels is \cite[Theorem~A]{Mon8}. The integral basis and the
possible failure of perfect intersection duality belong to
\cite{Series02}. The periods and exceptional flags are treated
in \cite{Series06}. Theorem~\ref{t:trace8} gives an alternative
test with a denominator restriction. Its prime $17$ calculation
does not establish that all the corresponding Hodge groups
are full. Proposition~\ref{p:exponent8} instead uses just one
integral dual pair per degree to recover an exact exponent.
Theorem~\ref{t:index8} computes this exponent for a K3 surface,
even at primes of imperfect mirror duality. In particular the
top-degree obstruction propagates down to degree four.
Theorem~\ref{t:torsion8} bounds the change of exponent even for
products with torsion by a constant independent of length. In a
different direction, the length bounds of \cite{Series09}
and Theorem~\ref{AP} address respectively the number of factors
and the fields used to test cycles. The latter preserves integral
torsion and works with unbounded length.

\subsection{The geometric inputs that remain necessary}
The integral cylinder and Dwork lattices in
\cite{Series01,Series03} require more than the rational direct
sum used in Theorem~\ref{t:daybridge8}. That theorem neither
controls the denominator of a character projector at five nor
decides the existence of a dominant map or derived equivalence
as studied in \cite{Series04}. The individual endomorphism
conditions there are genuine restrictions. The study of
isogenies between auxiliary surfaces in \cite{Series05} is
relevant to verifying them. The product theorem allows common
isogeny factors when the real multiplication input allows them.

The simultaneous specialization argument uses the indicated
theorems of \cite{Series03,Series06}. It separates the two
density estimates and then intersects the resulting sets before
varying the multiplicities. The independent specialization
methods in \cite{Series10} concern a broader class of simple
factors. For supports we rely on \cite{Series07,Series08}.
Even with the full symplectic group a Hodge substructure of
positive coniveau still needs a geometric support. The exact
remaining condition in Corollary~\ref{c:supportbridge8} already
occurs on a square. On taking powers one must also repeat the
residual surface product. These are separate restrictions even
when all rational Hodge classes in the given product are algebraic.

\section{Integral tests of bounded length and uniform denominators}\label{uniform25:sec}
A rational generating set need not generate a saturated lattice.
Zarhin \cite[Theorems~1.10--1.11]{uniform25:zar} studies bounded
generation on powers of abelian varieties. In
\cite[Proposition~7.8 and \S8]{Series09} intersection minors
control individual lattices and the propagation to long words
is rational. We give the integral propagation, including a bound
at the primes of bad reduction of the eigenbasis. We then give
a different test which allows cancellation of reciprocal letters.

\subsection{The finite input}
Let $\mathcal X$ be a finite list of smooth projective geometrically
connected varieties over $k$. In the general result assume that
geometric Frobenius $F$ acts semisimply on rational cohomology
in every degree at every $\ell\ne p$. Work at the primes where
all integral geometric cohomology groups of the factors are
torsion-free. Use the usual characteristic polynomials of $F$,
which have integer coefficients independent of $\ell$. Let
$\delta$ be the least common multiple of the absolute discriminants
of their monic squarefree parts, treating degrees separately
and using one for degrees of rank at most one. We may omit
degrees zero and top.

A letter consists of a factor $Y$, an interior degree
$0<i<2\dim Y$ and a distinct eigenvalue $\alpha$ in that
degree. Give it value $z=\alpha/q^{i/2}$ using a fixed square
root. Let $M$ be a multiple of the order of the torsion subgroup
of the multiplicative group generated by the values. For instance
one may take the number of roots of unity in a common splitting
field containing $\sqrt q$. A multiset is admissible for $d$
if its degree sum is even and the product of its values has
$d$-th power one. This depends only on $a=\gcd(d,M)$.
An atom is a nonempty admissible multiset with no proper
nonempty admissible submultiset. For each $a\mid M$ there are
only finitely many atoms by Dickson's lemma, since they are
the minimal nonzero vectors for the coordinate order. Repeated
subtraction decomposes every admissible multiset. Equivalently one
can compute a Hilbert basis by imposing even degree, vanishing
valuations at the places over $p$ and the residual root of unity
condition. Indeed the normalized eigenvalues are units away from
$p$, and a product with all valuations zero is a unit of absolute
value one at all conjugates, hence a root of unity.

For every atom for $a$, take over $k_a$ the product $Z$ of
its indicated factors, one per letter, with codimension $b$
equal to half its total degree. Put $s=\dim Z$.
Count the rank $t$ of the invariant space of $H^{2b}(\bar
Z,\Q_\ell(b))$ by counting all the corresponding invariant
K\"unneth basis vectors, with multiplicities. This uses the
whole degree, even if the atom occupies just one component.
Choose integral cycles $U_i,V_j$ over $k_a$, $1\le i,j\le t$,
of codimensions $b,s-b$ respectively, with
\[
                     h_Z=\left|\det(\deg(U_i\cdot V_j))\right|>0.
\]
Write $H$ for the least common multiple of these numbers, using
one for an empty list. The existence of the displayed matrices
is the only cycle hypothesis in the next result.

\begin{thm}[Propagation of the intersection indices]\label{uniform25:prop}
Under these assumptions Theorem~\ref{uniform25:main}'s bound
holds for $\mathcal X$ at every prime specified above, with
$B=\delta H$. The matrices exist if the rational cycle maps
for each of the two indicated degrees are onto invariants at
one common coefficient prime per test.
\end{thm}
\begin{proof}
Semisimplicity makes the pairing on complementary rational
invariants perfect. Indeed over a splitting field a fixed vector
pairs trivially with every nonfixed eigenspace, and Poincar\'e
duality is perfect. Surjectivity therefore supplies a nonsingular
minor from actual cycles. The same determinant is a nonzero
integer at all primes. Since $t$ is independent of the prime,
the $U_i$ are a rational basis of the invariant space at every
prime. Pair any integral invariant with the $V_j$ and multiply
the resulting system by the adjugate. This shows that $h_Z$
times the class is algebraic with integral $\ell$-adic coefficients.
The argument persists after any finite extension of coefficient
rings that is flat. It makes no assertion that the invariant
pairing is unimodular.

Fix a coefficient prime and extend scalars to the integers $R$
of a finite splitting extension of $\Q_\ell$ containing
$\lambda=\sqrt\delta$. For the lattice
$T$ in a single degree let $T'$ be the internal sum of its
intersections with the eigenspaces. Then
\[
                          \lambda T\ \subseteq\ T'\ \subseteq\ T.
\]
For a monic squarefree part $f$ the projector onto $\alpha$
is $(f(T_0)/(T_0-\alpha))(F)/f'(\alpha)$, with $T_0$
an indeterminate. The denominator divides the Vandermonde product
of the distinct roots, whose square divides $\delta$ in $R$.
Comparing valuations gives $f'(\alpha)\mid\lambda$.
Thus the projection multiplied by $\lambda$ has integral image
in the required eigenspace.

Now let $X$ be any word of dimension $D$, and $r=\min(c,D-c)$.
Integral K\"unneth is a direct sum of free tensor products by the
torsion assumption. Fix a multidegree of total degree $2c$.
Each interior slot uses at least one degree and at least one
unit of complementary degree. Hence their number $m$ satisfies
$m\le2r$. Degree zero and top slots have integral algebraic
generators. For the latter, the degrees of closed points have
greatest common divisor one by the existence of points over
every sufficiently large finite extension. The case of a point
is immediate.

Multiplication by $\lambda^m$ puts the component of an invariant
class in a tensor product of eigenlattices. Choose a basis in each.
Only admissible basis tensors can occur, since a nonzero difference
of eigenvalues cannot kill a nonzero coefficient over $R$.
After removal of the outer degrees their letters decompose into
atoms for $a=\gcd(d,M)$. Each atom uses at least two units of
degree and of complementary degree, so there are at most $r$
atoms. Its twisted pure tensor is fixed over $k_a$, and $H$
times that tensor is algebraic there by the determinant argument.
Base change to $k_d$, take exterior products of the cycles on
the indicated disjoint sets of factors and permute them into
place. The graded sign is a unit. This proves algebraicity
after multiplication by $\lambda^{2r}H^r=\delta^rH^r$. Summing the components
and using faithful flatness proves the assertion. In particular
no algebraic K\"unneth projector is needed to isolate the initial
components of a cohomology class.
\end{proof}

\begin{proof}[Proof of the uniform bound in Theorem~\ref{uniform25:main}]
The cohomology of an abelian variety is the exterior algebra of
first cohomology and Frobenius is semisimple by Tate
\cite{fer21:tate}. The corresponding properties for curves follow
from their Jacobians and the description in degrees zero and two.
For rational Tate on any of the products one may pass to a finite
extension supplying points on the curves. For a pointed curve $C$
the Abel map $C\to J(C)$ induces an isomorphism on first
cohomology. Every degree-one slot can therefore be supplied by
pullback from its Jacobian. Degree zero and top use the curve
itself and a point. For a fixed multidegree take only the required
first-cohomology slots among the Jacobians, keeping all abelian
factors. The resulting tensor, extended by zero on the other
K\"unneth summands, is a rational Tate class on a product of
abelian varieties. Apply \cite{OAICMT8,fer22:mil}, pull back,
restore the other curve slots and descend by rational trace.
This gives both complementary degrees and the preceding theorem
applies. Trace division here is confined to constructing the
rational input.
\end{proof}

Over a fixed finite field a dimension bound limits the collection of Frobenius actions.

\begin{cor}[Bounded factors over a fixed finite field]\label{uniform25:bounded}
For fixed $q$ and $g$ the same rational input gives a
single $B(q,g)$ for all products of abelian varieties of
dimension at most $g$ and curves of genus at most $g$
defined over $\mathbb F_q$, including all finite extensions
of these products. There is no bound on the dimension of
the product.
\end{cor}
\begin{proof}
Abelian varieties in this range have finitely many isomorphism
classes by \cite[I, Corollary~13.13]{uniform25:mil}. Curves
of genus at least two have their tricanonical embeddings
with Hilbert polynomial and ambient dimension determined by
the genus. The corresponding Hilbert schemes have finitely
many points over the fixed finite field. In genus zero use
the anticanonical embedding. In genus one the Hasse--Weil
bound gives a rational point, so these curves already occur
among elliptic curves. Apply the theorem to the finite list
of representatives.
\end{proof}

\subsection{Signed relations and the exact integral image}
Let $A/k$ be a positive-dimensional abelian variety and suppose
$T=H^1(\bar A,R)$ has an $R$-basis of eigenvectors of $F$.
Here $R$ is again a finite extension of the coefficient discrete
valuation ring. The hypothesis holds away from the discriminant
of the squarefree part in degree one. Write $\Sigma$ for the
distinct eigenvalues, $e_\alpha$ for their multiplicities and
$\alpha^*=q/\alpha$. Put
\[
 P=\Z^\Sigma/\langle [\alpha]+[\alpha^*]:\alpha\in\Sigma\rangle,
 \qquad
 L_d=\ker\left(P\longrightarrow\overline{\Q}_\ell^\times
             \times\Z/2,\quad
 [\alpha]\longmapsto ((\alpha/\sqrt q)^d,1)\right).
\]
The two target coordinates use multiplication and addition
respectively. For a self-reciprocal label retain its multiplicity
modulo two. For every other pair cancel opposite occurrences.
The resulting reduced multiset, with counts $m_\alpha(x)$, is
unique for $x\in P$. A basis wedge of even degree after its Tate
twist is invariant over $k_d$ precisely when its class lies in $L_d$.

For $x\in L_d$ use one copy of $A$ per reduced letter and a
fixed basis vector of the given label on each copy. Let $J_d(x)$
be the ideal in $R$ of scalars for which this twisted tensor times
the scalar belongs to the $R$-linear cycle image over $k_d$.
The empty tensor has ideal $R$. These ideals carry information
that the rank of the rational image loses.

\begin{thm}[Coordinate ideals]\label{uniform25:ideal}
On every power of $A$, in each twisted even degree the $R$-linear
cycle image is the direct sum, over invariant basis wedges $w$,
of $J_d([w])w$. Moreover
\[
                    J_d(x)J_d(y)\subseteq J_d(x+y).
\]
Thus with $v(0)=+\infty$ the valuations of these ideals define
a subadditive function on the signed group $L_d$.
\end{thm}
\begin{proof}
In a cycle class on $A^n$ select one wedge coefficient of total
degree $2c$. Replace the $i$-th coordinate by the sum of $b_i$
distinct variables, where $b_i$ is the number of entries there
in the selected wedge. Use the zero point if $b_i=0$. Pull back
along this map from $A^{2c}$. For every variable subtract the
operation of setting it equal to zero, applying the product of
these differences. This keeps exactly the summands of positive
degree in every variable, hence of degree one in each. All
operations preserve algebraicity. In degree one addition pulls
back to the sum over the variables. The coefficient in a specified
ordering of the selected vectors now occurs once up to sign since
wedge entries within one copy are distinct. There is no factorial.

On any one of these variables a matrix unit between basis
vectors with the same eigenvalue commutes with $F$. By the
integral homomorphism theorem of Tate \cite{fer21:tate} it acts
on first cohomology as an $R$-linear combination of pullbacks
of endomorphisms over $k$. Indeed the centralizer commutes with
flat base change, and dualizing the Tate module reverses the
order of composition without changing this assertion. Applying
one such map independently at every variable kills all other
coefficients and sends the chosen one to a pure tensor with
prescribed vectors of the same labels. Conversely one may
change the vectors within their labels and pull back by a
partial diagonal to realize any allowed packing of the letters
as a wedge.

Insert a reciprocal pair on two fresh copies. Its twisted tensor
is a divisor class with $R$ coefficients by integral Tate for
divisors on abelian varieties, as in Section~4~\cite{series2}.
To delete the pair, on those two copies take the complementary
wedge of the basis vectors. The full list has equal multiplicities
at opposite distinct roots, by the Weil pairing, and even
multiplicities at self-reciprocal roots since there are two copies.
The same holds after the deletion. Thus the complementary wedge
is a product of invariant pairs, each supplied by a divisor.
Multiply by this wedge and push forward along the two copies.
The top integral of a basis volume is a unit by integral duality.
This recovers the scalar times the shortened tensor. This argument
allows the entries to be placed on distinct copies before any
cancellation. It also proves independence of all choices of
vectors and orderings. The two containments in the direct sum
description follow, and external product followed by cancellation
proves the ideal inclusion.
\end{proof}

To extract an exact index from a uniform bound we keep generators in each relevant degree.

\begin{cor}[A single power and codimension]\label{uniform25:exact}
For each $a\mid M$ take a finite generating set of $L_a$ as
a group, include the negatives, and let $2b$ be the maximum
reduced length in all these sets, or zero when they are empty.
Here $M$ uses the degree-one alphabet only. Integral surjectivity
for all powers over all finite extensions in all codimensions
is equivalent to surjectivity in codimension $b$ on $A^{2b}$
over each $k_a$. One can instead test the reduced coefficients
for $x$ on $A^{n(x)}$, with
\[
             n(x)=\max_{\alpha\in\Sigma}
                       \left\lceil m_\alpha(x)/e_\alpha\right\rceil .
\]
In fact put $N=\max_x n(x)$ over all the chosen generators,
with $N=0$ for an empty test, and $g=\dim A$. A test on
$A^N$ in codimension $\lfloor gN/2\rfloor$ over the same
fields also suffices and is necessary.
A further equivalent condition is the existence over each test
field of an intersection minor of full invariant rank that is a
unit at $\ell$ in either single bidegree paired with its complement.
\end{cor}
\begin{proof}
Pad each generating word with reciprocal pairs to length $2b$.
The preceding theorem gives unit ideals for the generators in
both directions, hence everywhere by multiplication. Since
$L_d=L_{\gcd(d,M)}$, base change of the cycles suffices.
For the second test put the occurrences in the available
eigenvectors of each copy. The displayed capacity bound is
necessary and sufficient. To use the smaller common power, a reduced word of length
$m$ leaves $Ne_\alpha-m_\alpha-m_{\alpha^*}$ available
pairs for each distinct reciprocal pair counted once.
For a self-reciprocal root the multiplicity $e_\alpha$ is
even by the nondegenerate alternating pairing on that space
over the fraction field. It therefore leaves
$Ne_\alpha/2-m_\alpha$ pairs. In total there are $gN-m$
available pairs. Hence $m\le gN$ and every even length
from $m$ through $2gN-m$ is attainable, including
$2\lfloor gN/2\rfloor$. The trivial group needs no test.
A unit minor suffices by the adjugate argument. Conversely
surjectivity in all degrees includes both complementary degrees
on the test power. Invariant wedges pair perfectly with their
complements in the split basis. By faithful flatness the fixed
lattices already pair perfectly over $\Z_\ell$, so the cycles
on both sides supply a unit minor by reduction modulo $\ell$.
\end{proof}

This proves the remaining assertion of Theorem~\ref{uniform25:main}.
The tests do not decide in advance which determinants occur.
In particular a nonunit determinant for one choice of cycles
is insufficient to prove a defect. If $\ell\nmid M$ even the
field list reduces to $k_M$: extend a class over $k_d$ to
$k_{\operatorname{lcm}(M,d)}$, use cycles from $k_M$ there
since the invariant lattices agree, and descend by trace of
degree $M/\gcd(M,d)$. More generally it suffices to retain
$a=(M/\ell^{v_\ell(M)})\ell^i$ with $0\le i\le v_\ell(M)$,
using $i=\min(v_\ell(d),v_\ell(M))$ and the same argument.
The valuation statement uses directed local operations.
Neither a spectral characterization of algebraicity nor a
general lifting theorem for Chow correspondences is implicit.

\subsection{A different input for the index of Jacobians}
The one-cycle result announced by Chen \cite[Theorem~1.1]{fer22:chen}
uses the divisor theorem on surfaces discussed there. It has a
consequence even when the integral eigenbasis hypothesis fails.

For an abelian variety $A_L$ let $s_L(A_L)$ be the positive
generator of the ideal of integers $m$ for which the map
$[m]$ on $A_L$ factors over $L$ through a product of Jacobians
of smooth projective geometrically integral curves having
$L$-points. The ideal property follows by taking the product
of the intermediate varieties for a sum of factorizations.
Write $\chi(\mathcal L)$ for the Euler characteristic of a
line bundle and $v_p$ for the valuation normalized by $v_p(p)=1$.

\begin{cor}[Conditional index in arbitrary isogeny type]\label{uniform25:jac}
Assume the arithmetic one-cycle surjectivity of
\cite[Theorem~1.1]{fer22:chen}. For any abelian variety $A/k$
of dimension $g>0$ and every finite $L/k$,
$s_L(A_L)$ divides $p^{v_p((2g-1)!)}$. For a polarization given by a line bundle $\mathcal L$ over
$L$ the index also divides $p^{v_p((g-1)!\chi(\mathcal L))}$.
Thus any polarization of degree prime to $p$ gives the
principal bound.
\end{cor}
\begin{proof}
The edge map from arithmetic cohomology onto invariants in
geometric cohomology is onto by Hochschild--Serre and
cohomological dimension one over a finite field, first with
finite coefficients and then by inverse limits of finite groups.
Apply the assumed theorem over $L$ to $A_L\times\widehat A_L$,
or to $A_L$ in the polarized case. In the argument of
Proposition~9.2~\cite{series2} the divided class $\gamma$
therefore has integral cycle representatives at every $\ell\ne p$
with all $b_\ell=0$. The numerical lattice argument and the
factorization of Scavia and Suzuki \cite{arb24jac:ss} apply
unchanged to give the asserted multiplier. For the refinement
use $X=A_L$, $\theta=c_1(\mathcal L)$ and $f=(g-1)!$ in
the same construction. The divided class has integral
cohomology, so the numerical argument supplies it after
multiplication by $p^{v_p(f)}$. The Matsusaka composite now
has the extra factor $\deg(\theta^g/g!)=\chi(\mathcal L)$.
Taking the greatest common divisor with the first bound
removes the prime-to-$p$ part. The degree of the polarization
is $\chi(\mathcal L)^2$, as required.
\end{proof}

\section{Improved certificates and a K3 factor}\label{k3t30sec}
Two operations on a finite list of cycles are useful here.
One can keep all intersections instead of selecting a single
square minor. One can also treat orbits of divisors before
expanding a product into eigenvectors. In the latter situation
no discriminant need be inverted.

\begin{prop}[An exponent from all intersections]\label{smith30}
In Theorem~\ref{uniform25:prop}, allow any finite lists on each
test $Z$ for which the rectangular integral intersection matrix
$M$ has the required rational rank $t$. Let $\Delta_i$ be the
positive gcd of its $i$-rowed minors and $\Delta_0=1$. One may
replace $h_Z$ by
\[
                         e_Z=\Delta_t/\Delta_{t-1}
\]
when $t>0$, and by one otherwise. Moreover, at a coefficient
prime where the complementary test classes generate the full
dual of the integral invariant lattice, this is the exact
local exponent for the subgroup generated by the first list,
up to a unit.
\end{prop}
\begin{proof}
Evaluation against the complementary list embeds the rational
invariant space because its rank is $t$ and the pairing is
nondegenerate. The evaluations of an integral invariant are
integral and lie in the rational row span of $M$. The exponent
of the saturated row lattice modulo the row lattice is the
largest nonzero Smith invariant, namely $e_Z$. Pull the resulting
linear combination back through the injection. If the list
generates the dual over the local ring, this injection identifies
the integral lattice with the saturated row lattice there, proving
exactness. The proof of Theorem~\ref{uniform25:prop} uses only
annihilation on each test and therefore applies unchanged.
\end{proof}

For example $M=\mathrm{diag}(3,3,9)$ gives nine in place of
eighty-one. There is a further improvement over a power of the
least common multiple. For each admissible eigenword take the
gcd of $\prod_Z e_Z$ over its decompositions into atoms,
with multiplicities, and then the least common multiple over
the words of the chosen multidegree. Indeed each product works
on the corresponding tensor, so their gcd works by B\'ezout.
The projector factor $\lambda^m$ of that proof is paid once
per word. This refinement distinguishes splitting the
eigenlattice from constructing cycles within the split lattice.

\subsection{A complementary factor over a finite field}
The rational relation tests of \cite{LiK30} concern powers
of a K3 surface, and \cite{Series10} treats complementary
simple factors. Here we adjoin a single surface to an arbitrary
variety of a specified Frobenius type. We ask about integral
classes over the actual field of definition.

\begin{thm}[Adding a permutation summand]\label{k3t30}
Let $k$ be finite, $\ell$ invertible in $k$, $R=\mathbb Z_\ell$
and $Y/k$ smooth projective with free geometric $R$-cohomology.
Assume that in every even degree the twisted Frobenius operator
on $H^{2i}(\bar Y,R(i))$ has finite order. Let $X/k$ be a K3
surface for which the rational Tate theorem for divisors holds
over finite extensions. Put $N=\mathrm{NS}(\bar X)\otimes R$.

Suppose that $N$ is a direct summand of a finite permutation
lattice for the absolute Galois group. Then integral cycle
surjectivity to geometric invariants in all degrees over all
finite extensions is equivalent for $Y$ and $Y\times X$.
Without the summand hypothesis, if surjectivity holds on $Y$
over every finite extension, the cokernel for $Y\times X$
over $k$ is killed by the order of Frobenius on $N$.
\end{thm}
\begin{proof}
Write $\Gamma$ for the absolute Galois group. The two exterior
K\"unneth terms for $X$ come from the fundamental class and a
zero-cycle of degree one. The latter exists by taking an integral
combination of points over sufficiently large consecutive
extension degrees. The odd cohomology of a K3 surface vanishes
and its integral cohomology is free. The remaining term has
the form $(M\otimes H^2(\bar X,R(1)))^\Gamma$, with
$M=H^{2i}(\bar Y,R(i))$. Pass to a field where $M$ is fixed.
Expansion in a free basis puts the coefficients in rational
divisor classes by hypothesis. The Kummer sequence makes $N$
primitive in the integral group, since the Tate module of the
Brauer group is torsion free. Hence the term is exactly
$(M\otimes N)^\Gamma$ without a lattice index.

Suppose $N$ is split off a sum of $R[\Gamma/H]$. Lift an
invariant by the equivariant inclusion. On each orbit the
coefficient at $H$ is $x\in M^H$, and all others are its
translates. Under the equivariant retraction the basis element
$H$ becomes a divisor class fixed by $H$. It is realized over
the field of $H$ because the Brauer group of a finite field
vanishes and $\mathrm{Pic}^0$ of a K3 surface is trivial.
For $R$-coefficients use flatness on the kernel of the finite
action minus one. Taking the additive transfer of its external
product with a cycle for $x$ realizes the full contribution.
Permutation summands stay such on restriction. Conversely pull
back along the degree-one zero-cycle. Without a splitting,
base change to the field killing the action on $N$, perform
the construction there and transfer back.
\end{proof}

For supersingular abelian varieties and their powers the finite
order assumption follows from the root-of-unity description
and semisimplicity. The summand condition holds when the order
on $N$ is prime to $\ell$: a surjection from a free module over
the finite cyclic group ring splits by averaging an $R$-linear
section. It holds also for an actual permutation basis of
any orbit lengths, including lengths divisible by $\ell$.
Thus the dimension-four results on a single supersingular
variety give product cases at their allowed primes. For all
powers of the exceptional type at three the same argument
carries along the remaining cube condition. A complementary
surface does not by itself remove that condition.

\section{Limitations and open problems}\label{s:open}
The assertions for mixed products retain their monodromy and
correspondence hypotheses. The uniform exceptional-prime
conclusion for arbitrary lists uses rational Tate.

\paragraph{Question on exact exponents.}
For a given finite list as in Theorem~\ref{uniform25:main},
can one determine the least admissible multiplier at every
prime from a bounded collection of integral tests even when
the Frobenius eigenlattice does not split? An upper bound from
one list of cycles need not be sharp for the full cycle image.

\paragraph{Question on a K3 factor.}
Under the other assumptions of Theorem~\ref{introIX30}, when
does the equivalence survive without the permutation summand
condition on the geometric divisor lattice? Transfer gives
a multiple, and at primes dividing the extension degree it
does not allow cancellation of that multiple.

\section{Code and reproducibility}\label{s:code}
Zenodo hosts the software and reference outputs
\cite{zen32b}. The persistent identifier is
\href{https://doi.org/10.5281/zenodo.25852265}{10.5281/zenodo.25852265}.
The file \path{programs.csv} maps each article to its programs.
For this article the relevant result is the saved point count in \path{origin/checks/mirror8.json}.

The program \path{origin/checks/mirror8.py} counts projective
points in characteristic seventeen for the trace certificate
of Corollary~\ref{c:seventeen8}. It compares a common histogram
with separate counts for each admissible parameter. Run with
\path{--check} to test the saved integer values in
\path{origin/checks/mirror8.json}. The proofs on permutation
summands and Smith exponents do not require this computation.

\section*{Provenance and review}
ChatGPT and Codex assisted with mathematical development, literature searches, computation, writing and editing. The arguments are offered for independent review. No formal verification, complete human certification or assertion of priority is implied.

\end{document}